\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage{booktabs,array,microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage{enumitem,graphicx}
\usepackage[dvipsnames]{xcolor}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdflang={en},
 pdftitle={Analytic transfer matrices for the fifteen sporadic Apéry-like sequences},pdfauthor={Santiago Pineda Montoya}]{hyperref}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\definecolor{mar}{HTML}{125C60}
\definecolor{tinta}{HTML}{132E3C}
\definecolor{ocre}{HTML}{894722}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Q}{\mathbb Q}

\newcommand{\vp}{v_p}

\newcommand{\hito}[1]{\par\smallskip\noindent\textit{#1}\enspace}

\setlist{nosep,leftmargin=6mm}
\definecolor{dpine}{RGB}{0,104,100}
\definecolor{dsea}{RGB}{35,84,154}
\definecolor{dink}{RGB}{20,49,69}
\definecolor{doak}{RGB}{162,85,19}
\makeatletter
\g@addto@macro\@setauthors{%
  \par\nobreak\vskip .45em
  \noindent\hbox to\textwidth{\hfil\normalfont\small\itshape Research Manuscript\hfil}\par\nobreak}
\makeatother
\begin{document}
\title[Analytic transfers for Apéry-like sequences]{Analytic transfer matrices for the fifteen sporadic Apéry-like sequences}
\author{Santiago Pineda Montoya}
\address{Independent researcher, Colombia}
\date{26 December 2026}
\begin{abstract}
A supercongruence bounds the change in a recurrence term when a zero
digit is appended to its index. Can the same operation be described
exactly, for every initial index, by a matrix on two adjacent terms?
For the fifteen sporadic Apéry-like recurrences at primes $p\ge5$
we construct an invertible analytic transfer on the closed unit disc,
with a rational change of the second coordinate in the three Cooper
rows, except for $(\eta)$ at five. The transfer interpolates the shifted
recurrence along the tower, including its holomorphic and logarithmic
coefficients. In the exceptional case the adjacent pairs at distinct
positive integral dilations and arbitrary integral offsets are
algebraically independent over the meromorphic functions on the disc,
even on a residue class. The proof combines digit matrices, elimination
of auxiliary moments, removal of moving poles and a slope argument over
a completed difference field. We give a reconstruction algorithm of
polynomial cost in the numerical prime and precision, and a finite
test for analytic reduction to a constant matrix in arbitrary rank.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\section{Introduction}

Fix a prime $p$ and write the index of a recurrence term in base $p$.
Appending a zero sends $n$ to $pn$. For an Apéry-like sequence $A$,
a supercongruence measures how closely $A(pn)$ follows $A(n)$.
Once the predicted power of $p$ has been removed, the first digit
of the difference may still vanish. Is the extra divisibility a
property of the prime, of the starting index, or of the interaction
between them?

Gessel's congruences for the Apéry numbers \cite{Ges} suggest a useful test for a proposed transfer rule. After one digit is removed, which extra coordinate carries the first correction? For the sporadic family this question draws on the congruences of Straub \cite{Straub} and the constant terms of Gorodetsky \cite{Gor}. Finite schemes for rational diagonals \cite{RY,Beu} and the Cartier constructions of Beukers and Vlasenko \cite{BV} explain why a finite list of coordinates is natural. Here we ask when two recurrence entries suffice analytically, as the precision varies.

There is a reason to ask for an exact formula before looking for
exceptional primes. When the term $A(n)$ is itself highly divisible,
the quotient $A(pn)/A(n)$ can obscure the contribution of the preceding
term. A recurrence of order two already provides both terms. We ask
whether a single analytic matrix, evaluated at $n$, carries them to the
pair at $pn$ for \emph{every} starting index. Iterating such a matrix
would attach the same Taylor coefficients to all the towers
$n,pn,p^2n,\ldots$. One could then distinguish a coefficient that
vanishes modulo $p$ from a particular state on which it vanishes.

We use the labels in \eqref{oo:table}. Throughout $p\ge5$ is prime, $v_p(p)=1$ and $v_p(0)=+\infty$. The scalar supercongruence used below is
\begin{equation}\label{main:scalar}
 A(p^r m)\equiv A(p^{r-1}m)\pmod{p^{\lambda r}}
 \qquad (r,m\ge1).
\end{equation}
Here $\lambda=2$ for $\mathrm B,\mathrm C,\mathrm E,\mathrm F,s_{18}$ and $\lambda=3$ otherwise. We take this law and the specified shifted estimates from \cite{PM}. The characteristic-zero recurrence with $A(-1)=0$, $A(0)=1$ is
\[
 (n+1)^e A(n+1)=Q(n)A(n)-R(n)A(n-1),
\]
with $Q,R$ as in Section~\ref{oo:sec}. Shifting all coefficients by $x$ with the same initial data gives $U_n(x)$. The constant term is $A(n)$ and the first derivative is the logarithmic correction $D(n)$. A congruence of series refers to every coefficient. We write $\mathbb Q_p\langle x\rangle$ for series whose coefficients tend to zero and use the minimum valuation for vectors and matrices.

To see why the shift matters, introduce a formal variable $t$. The
holomorphic series $F(t)$ and the correction $H(t)$ in its logarithmic
companion come from a single expansion. With $F(t)=\sum_{n\ge0}A(n)t^n$ and
$H(t)=\sum_{n\ge0}D(n)t^n$ we have
\[
 t^x\sum_{n\ge0}U_n(x)t^n
   = F(t)+x\big(F(t)\log t+H(t)\big)+O(x^2).
\]
Here $t^x=\exp(x\log t)$ is formal. Since $F(0)=1$ and $H(0)=0$,
exponentiating the quotient of the logarithmic solution by $F$
gives the formal mirror coordinate
\[
 q(t)=t\exp\!\big(H(t)/F(t)\big).
\]
This is one reason to keep the two series
together. Forming $H/F$ mixes many indices, so a digit law for
$F$ alone leaves the behavior of this quotient undetermined.
Our results concern the coefficient data before this last operation.
Integrality of $q$ would require a separate argument.

There are two ways of retaining
a second piece of information. Differentiating in the shift gives
$D(n)$, whereas taking a step backwards in the recurrence gives
$A(n-1)$. The distinction is essential. We construct the transfer
on adjacent terms and use its compatibility with translation to
recover the shifted series. Corollary~\ref{pos:family} makes this
passage explicit at every Taylor order.

\subsection{Main results}
Let $L(x)$ be the companion matrix in Section~\ref{oo:sec} and $M_n(x)=L(x+n-1)\cdots L(x)$. For the twelve rows with $R(x)=cx^e$ put $E(x)=I$. In the other three put
\[
 E(x)=\operatorname{diag}\big(1,(1-\kappa x)/x\big).
\]
Set $X(n)=E(n)(A(n),A(n-1))^{\mathsf t}$ and $\mathcal K_j(x)=E(x+j)M_j(x)E(x)^{-1}$. The apparent singularities are interpreted in the rational function field. The sign $\chi$ is specified after \eqref{oo:block}.

\begin{introtheorem}\label{intro:tf}
Except for $(\eta)$ at five, there is a unique $T\in\operatorname{Mat}_2(\mathbb Q_p\langle x\rangle)$ satisfying $T(n)X(n)=X(pn)$ for all $n\ge1$. It is invertible over that algebra. It satisfies
\begin{align*}
 T(0)&=\operatorname{diag}(1,\chi),&
 T(x+1)\mathcal K_1(x)&=\mathcal K_p(px)T(x),\\
 (1,0)T(x)&=(1,0)+O(x^\lambda).
\end{align*}
The series of $T$ converges on a disc of radius greater than one. Its coefficients can be recovered to absolute precision $p^h$ in bit cost polynomial in $p$ and $h$, without auxiliary period data.
\end{introtheorem}

The construction is in Theorems~\ref{pos:main}, \ref{tr:main}, \ref{hom:main}, \ref{hu:main} and~\ref{mx:main}. Section~\ref{alg:sec} proves the computational assertion, with $p$ measured by its value. The algorithm uses two rational columns and a single unknown coefficient. In the balanced rows we find this coefficient by detecting the first strict drop past a prescribed valuation. The contrast at the remaining prime is particularly strong.

\begin{introtheorem}
For $(\eta)$ at five let $E_0/\mathbb Q_5$ be finite. For distinct positive integers $d_1,\ldots,d_t$ and integers $b_i$, the $2t$ sequences
\[
 A(d_i n+b_i),\quad A(d_i n+b_i-1)\quad(1\le i\le t)
\]
are algebraically independent, as germs at positive integer infinity, over $\operatorname{Frac}(E_0\langle x\rangle)$ acting by evaluation at $n$. This holds also on each progression $n=a+5^k m$ over the corresponding field in $m$.
\end{introtheorem}

Thus even a nonlinear polynomial relation between two distinct heights is impossible in this field. The offsets may be negative because a germ discards finitely many terms. Distinctness of dilations is essential. The recurrence expresses any further shift at a fixed dilation in terms of the same two entries. Section~\ref{ob:sec} proves a linear obstruction by counting digits. Section~\ref{fre:sec} upgrades it to algebraic independence by studying invariant subspaces after Gauss completion and descending the relevant operators.

\begin{introtheorem}
Let $T$ be an analytic invertible matrix of any rank on a disc about zero over a finite extension of $\mathbb Q_p$ and put $D=T(0)$. Let $m$ be the integer part of the spread of the eigenvalue valuations of $D$. A change of basis $G(0)=I$ satisfying $G(px)T(x)=DG(x)$ exists on the same disc exactly when the equations in degrees $1,\ldots,m$ have a simultaneous solution.
\end{introtheorem}
Theorem~\ref{pos:gauge} gives these linear equations and proves convergence. In our positive cases $m=0$. The resulting interpolation in Corollary~\ref{pos:family} treats the height and the shift together.

\subsection{Relation with previous work}
Malik and Straub \cite{MS} give the scalar digit congruences. Gorodetsky \cite{Gor} gives representations for all fifteen rows. For earlier scalar results see \cite{OSS,AO}, and for the first Gessel--Lucas step see \cite{Straub} with the corrected digit range. We distinguish the arithmetic inputs in \cite{PM} from the exact matrix equations proved here. Blanco G\'omez \cite{BG,BG7,BGT} studies analytic interpolation along towers and Frobenius constructions, including the auxiliary moments used below. We retain the adjacent recurrence as the prescribed two-dimensional space, eliminate the other coordinates explicitly and require one analytic matrix for all seeds. These conditions make the exceptional case a question about relations over a specified coefficient field. For $(\eta)$ at $p\ge7$ we also identify the first correction with a conductor-five $L$-value. Theorem~\ref{edge:all} passes from a calculation through degree two in the shift to a congruence at every order, and Corollary~\ref{edge:count} counts the seeds attaining the leading order. Our proofs include the digit estimates needed here and the triangular projection which also enters the study of the fourth transfer coefficient.
\section*{Proof strategy and dependencies}
A digit step is a local calculation. A transfer has to act on the same pair for infinitely many indices, including indices at which the first entry vanishes modulo the prime. This is why we keep two adjacent entries until the last possible step. To recognize a candidate matrix, it suffices to exhibit two independent columns on rays tending to zero. The choice of those rays matters. In B the seeds one and two give proportional columns, whereas one and three have determinant six.

The middle part of the argument is organized by what can go wrong in this passage. A summation can create extra moments, a shift can create poles, and a change of lattice can affect the second coordinate. Each problem has its own reduction. The exceptional prime in the fifths row requires a separate impossibility proof. Its scalar sequence still has a meaningful limiting problem, pursued in \cite{III}. The independent use of the analytic transfer in \cite{VII,VIII,IX} begins only after this distinction has been made.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.94cm,y=-1.86cm,
    box/.style={rounded corners=2.2pt,inner xsep=2pt,inner ysep=3pt,
     text width=4.18cm,minimum height=1.19cm,align=center,font=\footnotesize,
     line width=.6pt,draw=dpine,fill=dpine!6,text=dink},
    I/.style={box,draw=dsea,fill=dsea!5,dashed},
    R/.style={box,draw=dink,line width=1.1pt,fill=dpine!13},
    S/.style={box,draw=doak,fill=doak!9},
    arrow/.style={-{Stealth[length=1.8mm]},draw=dink,line width=.62pt}]
\node[I] (n1) at (0,0) {\textbf{Recurrence data}\\[-1pt]Fifteen rows};
\node[box] (n2) at (1,0) {\textbf{Digit reduction}\\[-1pt]Section~\ref{oo:sec}};
\node[box] (n3) at (2,0) {\textbf{Finite precision}\\[-1pt]Section~\ref{os:sec}};
\node[box] (n4) at (0,1) {\textbf{Moment projection}\\[-1pt]Sections~\ref{pos:sec}, \ref{tr:sec}};
\node[box] (n5) at (1,1) {\textbf{Removal of poles}\\[-1pt]Section~\ref{hom:section}};
\node[box] (n6) at (2,1) {\textbf{Choice of lattice}\\[-1pt]Sections~\ref{hu:sec}, \ref{mx:sec}};
\node[R] (n7) at (1,2) {\textbf{Analytic transfer}\\[-1pt]Theorem~\ref{intro:tf}};
\node[R] (n8) at (0,2) {\textbf{Shifted coefficients}\\[-1pt]Section~\ref{pos:height}};
\node[S] (n9) at (2,2) {\textbf{Fifths at five}\\[-1pt]Section~\ref{ob:sec}};
\draw[arrow] (n1) -- (n2);
\draw[arrow] (n2) -- (n3);
\draw[arrow] (n1) -- (n4);
\draw[arrow] (n1) -- (n5);
\draw[arrow] (n4) -- (n7);
\draw[arrow] (n5) -- (n7);
\draw[arrow] (n6) -- (n7);
\draw[arrow] (n7) -- (n8);
\node[box] (n10) at (0,3) {\textbf{Reduction test}\\[-1pt]Thm.~\ref{pos:gauge}};
\node[box] (n11) at (1,3) {\textbf{Finite recovery}\\[-1pt]Thm.~\ref{alg:main}};
\node[S] (n12) at (2,3) {\textbf{Independence}\\[-1pt]Thm.~\ref{fre:main}};
\draw[arrow] (n7) -- (n11);
\draw[arrow] (n9) -- (n12);
\end{tikzpicture}
\caption{The three middle boxes treat different subfamilies. The lattice construction also enters the analytic assertion. The obstruction at five and the independence argument share the ramified setting. The effective recovery and reduction statements concern the positive cases.}\label{route:I}\end{figure}

\section{Digit matrices for all fifteen recurrences}\label{oo:sec}

We consider every Taylor coefficient of the rational recurrence at the scale determined by the highest digit. Two changes matter for generality. In the three Cooper rows the lower coordinate must be divided by a power of $p$. In the ramified row at five the reduction of a long step has rank one. Both changes can be treated before any division by the expected size of a supercongruence.

\subsection{Conventions and the digit theorem}

Let $p\ge5$ be prime. The recurrence, with a shift $x$, uses
\[
 Q(x)=(2x+1)^{e-2}\big(a x(x+1)+b_0\big),\qquad R(x)=c x^e+d_* x,
\]
\[
 L(x)=
 \begin{pmatrix}
 Q(x)/(x+1)^e & -R(x)/(x+1)^e\\
 1&0
 \end{pmatrix}.
\]
Let $M_n(x)=L(x+n-1)\cdots L(x)$, $M_0=I$. Write the first column as $(U_n(x),U_{n-1}(x))^{\mathsf t}$, with $U_{-1}=0$, $U_0=1$, and put $A(n)=U_n(0)$ and $D(n)=U'_n(0)$. The labels, parameters and scaling data used throughout this section are
\begin{equation}\label{oo:table}
\begin{array}{c|rrrrr|rr}
 &e&a&b_0&c&d_*&\epsilon&\kappa\\\hline
 \mathrm A&2&7&2&-8&0&0&0\\
 \mathrm B&2&9&3&27&0&0&0\\
 \mathrm C&2&10&3&9&0&0&0\\
 \mathrm D&2&11&3&-1&0&0&0\\
 \mathrm E&2&12&4&32&0&0&0\\
 \mathrm F&2&17&6&72&0&0&0\\
 (\gamma)&3&17&5&1&0&0&0\\
 (\alpha)&3&10&4&64&0&0&0\\
 (\delta)&3&7&3&81&0&0&0\\
 (\varepsilon)&3&12&4&16&0&0&0\\
 (\eta)&3&11&5&125&0&0&0\\
 (\zeta)&3&9&3&-27&0&0&0\\
 s_7&3&13&4&-27&3&1&3\\
 s_{10}&3&6&2&-64&4&1&4\\
 s_{18}&3&14&6&192&-12&1&4
\end{array}
\end{equation}
We call the rows with $d_*=0$ homogeneous, referring to $R$. In the remaining three rows $R(x)=d_* x(1-\kappa^2x^2)$. For $i\ge0$ and $0\le d<p$ set
\begin{equation}\label{oo:block}
 J_i=\operatorname{diag}(1,p^{-i\epsilon}),\quad C=\operatorname{diag}(1,p^\epsilon),
 \qquad B_{i,d}(x)=J_iM_{p^id}(p^ix)J_i^{-1}.
\end{equation}
In particular $B_{0,d}=M_d$. Define a sign $\chi$ in the following cases. For a homogeneous row with $p\nmid c$ let $\chi=\pm1$ be congruent to $A(p-1)$ modulo $p$. In the three Cooper rows take respectively $1,1,(\frac{-3}p)$. Write
\[
 f_i(x)=1-\kappa p^ix,\qquad
 D_i(x)=\operatorname{diag}\left(1,\chi^i\frac{f_0(x)}{f_i(x)}\right).
\]
The quotient is taken as $1$ when $i=0$. No sign is needed for $(\eta)$ at five.

Write $v_{\rm G}$ for the Gauss valuation, defined as the minimum coefficient valuation on polynomials and extended to rational functions by subtraction. Translation by an element of $\Zp$ is an isometry since both the translation and its inverse preserve integral polynomials. Inversion of a rational function of valuation zero is allowed in this field regardless of its pointwise zeros. If a denominator is integral with unit constant term, a Gauss congruence implies the same congruence of Taylor series. Conversely a Taylor congruence for two rational expressions with such denominators implies a Gauss congruence by clearing them.

We state the arithmetic inputs precisely. Besides the scalar law \eqref{main:scalar}, we use \cite[Theorem~1.1, Corollary~11.3 at offset zero, Theorem~17.1]{PM}. Put $\ell(m)=\lfloor\log_p m\rfloor$ for $m\ge1$, $\ell(0)=0$. First, for $w=p^i$, $0\le l<w$ and $0\le d<p$,
\begin{align}
 v_p([x^j]U_m(x))&\ge-j\ell(m),\qquad j\ge0,\label{oo:scale}\\
 U_{wd+l}(wx)&\equiv A(l)U_d(x)\pmod p .\label{oo:input}
\end{align}
In particular at $x=0$ this gives the Lucas reduction. Second, for $r,m\ge1$ and $0\le j<e$,
\begin{equation}\label{oo:lowjets}
 v_p\left([y^j]\big(U_{p^rm}(p^r y)-U_{p^{r-1}m}(p^{r-1}y)\big)\right)
 \ge\lambda r-\theta_j-j\ell(b_jm).
\end{equation}
Here $\lambda=2$ in $\mathrm B,\mathrm C,\mathrm E,\mathrm F,s_{18}$ and $3$ otherwise. For $j=0,1$ put $\theta_j=0$, $b_j=1$. For $j=2$ take $b_2=2$ for $(\delta)$, $3$ for $(\eta)$ and $1$ elsewhere. The loss $\theta_2$ is $1$ at $((\eta),5),(s_{10},5),(s_7,7)$ and zero elsewhere. These are exactly the bounds used from \cite[eqs.~(1.7), (11.3)--(11.4), (17.1) and (17.3)]{PM}. The coefficient indexed by $j$ is a Hasse coefficient with the factorial already divided out. The scalar and logarithmic bounds in \eqref{oo:lowjets} use their individual precisions. We also use the three scalar Cooper sums identified below. No prior bound on a normalized Cooper lower entry will be required.

\begin{theorem}[Reduction of a complete digit matrix]\label{oo:reduction}
The entries of $B_{i,d}(x)$ lie in $\Zp[[x]]$. Whenever the sign is defined,
\begin{equation}\label{oo:conj}
 B_{i,d}(x)\equiv D_i(x+d)M_d(x)D_i(x)^{-1}\pmod p .
\end{equation}
For $(\eta)$ at $p=5$, $i\ge1$ and $1\le d<5$ the reduction is $\operatorname{diag}(U_d(x),0)$. In every case $B_{i,0}=I$. These formulas hold both in the residue field of the rational Gauss valuation and coefficientwise at the origin.
\end{theorem}

\subsection{Scalar signs at the Cooper boundary}

The lower coordinate of a Cooper block must first be divided by a power of $p$. The scalar sums at the boundary determine the sign that survives this division.

\begin{lemma}\label{oo:coopersign}
For the three Cooper rows, $w=p^i$, $i\ge1$, one has
\[
             w^{-1}A(w-1)\equiv(1-\kappa)\chi^i\pmod p .
\]
\end{lemma}
\begin{proof}
We compute this value by ordinary finite sums. In $s_{10}$ use
$A(n)=\sum_{h=0}^n\binom nh^4$ from \cite[Theorem~6.5 at $z=0$]{PM}.
Put $b_h=\binom{w-1}{h}^4=\prod_{j=1}^h(1-w/j)^4$. Then $b_h\equiv1\bmod p$ and
\[
 \frac{A(w-1)}w
 =b_{w-1}-\sum_{h=1}^{w-1}\frac hw(b_h-b_{h-1})
 \equiv1+4(w-1)\equiv-3\pmod p,
\]
since $v_p(w/h)>0$ in this range.

For $s_7$ reverse the index in \cite[Theorem~6.5 at $z=0$]{PM} and use the brackets
\[
 [P]_n=\sum_{0\le h\le n/2}P(h)
   \binom nh^2\binom{2n-h}{n-h}\binom{2n-2h}{n},
 \qquad Y_j=[h^j]_n,\qquad Y_0=A(n).
\]
The required relation, valid for $n\ge5$, is
\begin{equation}\label{oo:sevenedge}
 28Y_2=n\big((3-27n^2)A(n-1)+(8n^2-2n)Y_0+(7-35n)Y_1\big).
\end{equation}
For a direct verification put
\[
 a_n(h)=(n-h)^2(n-2h)(n-2h-1),\qquad
 b_n(h)=2h^2(2n-h+1)(2n-2h+1).
\]
The consecutive quotient gives $[\Delta_nP]_n=0$ for
$\Delta_nP=a_n(h)P(h+1)-b_n(h)P(h)$, since the boundary factors vanish for either parity. With $G_j=[h^j]_{n-1}$ use the three equations
\[
 [(2n-1-h)(n-1-2h)h^j]_{n-1}=[h^2(h-1)^j]_n,\qquad 0\le j\le2.
\]
These follow by increasing the left summation index by one to match the right. To spell out the elimination, at parameter $v=n$ or $n-1$ replace $h^4$ first by $h^4-\Delta_v h/12$, then replace $h^3$ by
\[
 -\big((5v^2-13v-2)h^2+(-6v^3+4v^2)h+v^4-v^3\big)/8
    = h^3-\Delta_v1/8 .
\]
The left sides are now linear in $(G_0,G_1,G_2)$ and the right sides in $(Y_0,Y_1,Y_2)$. Eliminating $G_1,G_2$ gives
$3n(3n-1)(3n+1)G_0=(8n^3-2n^2)Y_0-(35n^2-7n)Y_1-28Y_2$, which is \eqref{oo:sevenedge}. For example, multiply the three reduced equations in order by
\[
 \frac{38n^4-69n^3+60n^2-11n+6}{n^2(n-1)},\;
 -\frac{65n^4-271n^3+183n^2-41n+16}{n^2(n-1)^2},\;
 -\frac{12(13n^2-2n+1)}{n^2(n-1)^2}
\]
and add. This is an identity over $\Q$ before any reduction modulo $p$.

Take $n=w$. For $1\le h\le(w-1)/2$,
$\binom wh=(w/h)(-1)^{h-1}(1+O(p))$ by the same product as above. The other two binomials each reduce to one by Lucas, since the upper argument is between $w$ and $2w-1$ and one may take $w$ as the lower argument in both. Thus $Y_1/w\equiv0$ and $Y_2/w^2\equiv(w-1)/2$. Since $A(w)\equiv4\bmod p$, division of \eqref{oo:sevenedge} by $w^2$ gives $A(w-1)/w\equiv-2\bmod p$, also at seven.

For $s_{18}$ put $u=n-2h$ and redefine the bracket by
\[
 [P]_n=\sum_{0\le h\le n/3}
 \frac{(-1)^h P(h)}{2n-3h}
 \binom{2h}h\binom{2n-2h}{n-h}\binom nh\binom{2n-3h}n.
\]
Then $A(n)=[3u]_n$ for $n>0$. Indeed in \cite[eq.~(6.27), Theorem~6.6]{PM} at shift zero the positive-argument and reflected negative-argument contributions have multipliers
$\sum_a w_a(2-3a)=11/27$ and $\sum_a w_a(1-3a)=16/27$, respectively, with $(w_0,w_1,w_2)=(5,-16,1)/54$. The reflected index is $n-h$ and the two adjacent labels interchange. Their sum of binomial factors is
$\binom{2n-3h}n+\binom{2n-3h-1}n=3u\binom{2n-3h}n/(2n-3h)$.
All intermediate terms vanish.

With $Z(n)=(1-4n)A(n-1)/n$ one has for $n\ge5$
\begin{equation}\label{oo:eighteenedge}
 27[u^3]_n=-8n^2(4n+1)Z(n)-n^2(8n+3)A(n).
\end{equation}
Here is a telescoping check. Put
\begin{align*}
 a(h)&=-(2h+1)(n-h)^2\prod_{j=0}^2(n-3h-j),\qquad b(h)=a(n-h),\\
 B(h)&=(2n-2h-1)(2n-3h-1)(2n-3h-2),\\
 P(h+1)&=\frac{3(-6h+8n-3)}{2n(4n-1)(4n+1)B(h)} .
\end{align*}
The bracket weight at $n-1$ divided by that at $n$ is $(n-h)^2(n-3h)/(2B(h))$, with zero allowed at the extra endpoint. Clear denominators to check
\[
 \frac{3(u-1)(n-h)^2(n-3h)}{2B(h)}
 =\frac{27u^3+3un^2(8n+3)}{8n(4n-1)(4n+1)}
    + a(h)P(h+1)-b(h)P(h).
\]
The consecutive weight ratio is $a(h)/b(h+1)$, so the last two terms sum to zero. Indeed $b(0)=0$ and $a(\lfloor n/3\rfloor)=0$, with $B(h),B(h-1)$ nonzero throughout the interval. Multiplication by $8n(4n-1)(4n+1)$ gives \eqref{oo:eighteenedge}.

At $n=w$, $h=0$ contributes $\binom{2w}w^2/2\equiv2$ to $[u^3]_w/w^2$. For $1\le h\le w/3$ use
\[
 \binom{2h}h\binom{2w-2h}{w-h}
 =\binom{2w}w\binom wh^2\bigg/\binom{2w}{2h}
 =\frac{-2w}{h}(1+O(p)).
\]
Indeed $\binom{2w}{2h}=-(w/h)\prod_{j=1}^{2h-1}(1-2w/j)$ and $2h<w$. Also
$(-1)^h\binom wh=-(w/h)(1+O(p))$,
$\binom{2w-3h}w\equiv1$, and $u^3/(2w-3h)=(8h^2/3)(1+O(p))$. Hence
\[
 [u^3]_w/w^2\equiv 2+\tfrac{16}3\lfloor w/3\rfloor
 \equiv\begin{cases}2/9&w\equiv1\bmod3,\\ -14/9&w\equiv2\bmod3.\end{cases}
\]
Use $A(w)\equiv6$ in \eqref{oo:eighteenedge}. The two answers for $A(w-1)/w$ are $-3$ and $3$, respectively. Quadratic reciprocity gives $(-3/p)=(p/3)$, as required.
\end{proof}

\subsection{Reflection and recovery of the complete matrix}

Reversing the interval exchanges the endpoint data. This gives a second relation for the entries that the scalar digit congruence leaves undetermined.

\begin{proof}[Proof of Theorem~\ref{oo:reduction}]
Write $w=p^i$ and use $(F_i,G_i)^{\mathsf t}$ for the first column of $B_{i,1}$. Also write $F_{i,d}=U_{wd}(wx)$, so $F_{i,1}=F_i$. For $h_n(z)=z^{-e}U_n(z)$ the local identity is
\begin{equation}\label{oo:pole}
 h_n(-k+y)=y^{-e}U_k(-y)U_{n-k}(y)+O(y),\qquad 0\le k\le n.
\end{equation}
Indeed after clearing $\prod_{j=1}^n(z+j)^e$, the numerator is a continuant with link products $(z+j)^eR(z+j)$. Cutting the link at $j=k$ costs order at least $e+1$ before division by $y^e$. Reversing the first block uses $Q(-1-z)=(-1)^eQ(z)$ and $R(-z)=(-1)^eR(z)$ and cancels the denominator signs. The same reversal gives $h_n(-n-z)=(-1)^eh_n(z)$. The numerator has degree at most $en$, so $h_n$ is proper.

To see the endpoint signs explicitly, write $U_n(z)=T_n(z)/\prod_{j=1}^n(z+j)^e$.
Here $T_n$ is the determinant with diagonal $Q(z),\ldots,Q(z+n-1)$, unit superdiagonal and subdiagonal $(z+j)^eR(z+j)$, $1\le j<n$. Reversing at $-k+y$ sends the left determinant to $(-1)^{ek}T_k(-y)$ since the link products are even. The first $k$ denominator factors of $h_n$, indexed from $0$ through $k-1$, give the same sign times $\prod_{j=1}^k(j-y)^e$. The remaining factors start with $y^e$. A term crossing the cut has the factor $y^eR(y)$, hence contributes only $O(y)$ to $h_n$. For $k=0,n$ there is no crossing term.

By \eqref{oo:input}, $F_{i,d}\equiv U_d$ for $d<p$.
This holds in Gauss valuation as well, since the possible denominators have factors $1+wx/j$ with $1\le j\le wd<pw$, all integral with unit constant. In particular $F_i$ is a Gauss unit, as $Q$ has nonzero reduction in every row. We may take $i>0$ since the assertion at $i=0$ follows by definition.

In a homogeneous row, \eqref{oo:scale} gives $v_p([x^j]G_i)\ge j$. Its constant reduces to $A(p-1)^i$ by the scalar Lucas property. When $p\nmid c$ the sign follows directly by reversing the scalar recurrence modulo $p$. Put $b_n=A(p-1-n)$. Then $c^n b_n$ satisfies the original recurrence up to index $p-1$, with starting value $b_0$ and zero initial backward term after multiplication by the coefficient $R(0)$. Hence $c^{p-1}=A(p-1)^2$ modulo $p$. In the ramified case $A(1),\ldots,A(4)$ all vanish modulo five by the recurrence, giving $G_i\equiv0$.

The upper right entry follows by taking the first recurrence step separately and using reflection,
\begin{equation}\label{oo:upper}
 (B_{i,1})_{12}(x)=-\frac{w^{2\epsilon-e} R(wx)}{(x+1)^e}G_i(-1-x).
\end{equation}
For the homogeneous rows the determinant is $c^w x^e/(x+1)^e$. For the Cooper rows put
\[
 \widehat\Delta_i(x)=\frac{f_i(x+1)}{f_i(x)}\det B_{i,1}(x).
\]
The extra ratio replaces the progression with offset $-1$ by one with offset $\kappa-1$. Hence
\begin{equation}\label{oo:det}
 \widehat\Delta_i(x)=(-d_*)^w\prod_{j=0}^{w-1}
 \frac{(wx+j)(\kappa(wx+j)+1)(\kappa(wx+j)+\kappa-1)}
 {(wx+j+1)^3}.
\end{equation}
Removing unit constant terms in each progression and dividing the remaining terms by $p$ gives the same progressions for $w/p$. Indeed the offsets $1,\kappa-1$ are permuted upon division, since $p$ is invertible modulo $\kappa=3,4$. The unit products cancel modulo $p$ since each contains every nonzero residue equally often. Thus $\widehat\Delta_i\equiv\widehat\Delta_0$. 

We recover the lower coordinate in the Cooper case by using two more scalar intervals. Multiply the second row by $f_i(x+1)$ and divide the second column by $f_i(x)$, calling the resulting matrix
$\left(\begin{smallmatrix}F_i&H_i\\S_i&V_i\end{smallmatrix}\right)$. Its determinant is $\widehat\Delta_i$. By \eqref{oo:upper},
\[
 S_i(x)=f_i(x+1)G_i(x),\qquad
 H_i(x)=-d_*x(1+x)^{-3} S_i(-1-x).
\]
These operations preserve scalar entries of products at consecutive arguments, by cancellation at each interior endpoint. Direct multiplication gives
\begin{align*}
 H_i(x+1)S_i(x)&=F_{i,2}(x)-F_i(x+1)F_i(x),\\
 H_i(x+1)\widehat\Delta_i(x)S_i(x-1)
 &=F_i(x)F_{i,3}(x-1)-F_{i,2}(x)F_{i,2}(x-1).
\end{align*}
Indeed in the second line one subtracts the product of the two shorter intervals to replace $F_i V_i$ by $F_iV_i-H_iS_i$ at the common step. The right sides reduce to the same expressions at height zero since $3<p$. Both have valuation zero by the left sides at height zero, where $S_0=f_0(x+1)$. The first line and reflection show that $2v_{\rm G}(S_i)=0$.

Every possible denominator factor of $G_i$ has the form $1+wx/j$ for $1\le j<w$, so $S_i$ reduces to a polynomial. The first line and reflection imply that $S_i(x)S_i(-2-x)$ reduces to $S_0(x)S_0(-2-x)$, of degree two. Thus the reduced polynomial has degree one. Dividing the second line by the first and using the determinant congruence gives
\[
 \frac{S_i(x-1)}{S_0(x-1)}\equiv
 \frac{S_i(x)}{S_0(x)}\pmod p .
\]
A quotient of linear polynomials invariant under translation by one is constant, as is seen by cross multiplication. Evaluate $S_i$ at zero. This is permitted by the denominator description, and $f_i(1)\equiv1$, $S_0(0)=1-\kappa$ is a unit. Lemma~\ref{oo:coopersign} gives
\begin{equation}\label{oo:short}
 w^{-1}U_{w-1}(wx)=G_i(x)\equiv S_i(x)
 \equiv\chi^i(1-\kappa(1+x))\pmod p .
\end{equation}
This calculation proves the lower reduction in every degree. Reflection gives the matching upper right entry. Undoing the normalization yields the two off-diagonal entries in \eqref{oo:conj}.

The entries already found and this determinant give \eqref{oo:conj} for $d=1$, including the lower right entry by division by the Gauss unit $F_i$. In the ramified case both off-diagonal entries and the determinant vanish after reduction, so the lower right entry vanishes too.

Multiplication at the arguments $x,x+1,\ldots,x+d-1$ now proves the Gauss assertion. The factors $D_i$ telescope in the rational function field. At five in $(\eta)$, the reduction of $U_d$ equals $\prod_{j=0}^{d-1}U_1(x+j)$ since $R\equiv0$. For coefficientwise reduction note that the only possible poles in the closed unit disc for $B_{i,d}$ are $-1,\ldots,-d$. These are units. The other denominator factors can be normalized to have constant term one and all nonconstant coefficients in $p\Zp$. Thus Gauss integrality, and likewise congruence, passes to the Taylor expansion. Possible zeros of $f_0(x+j)$ at intermediate arguments in the Cooper calculation cause no difficulty since the cancellation precedes the expansion.
\end{proof}

\subsection{Products read from the highest digit}

Let $m\ge1$, $b=v_p(m)$ and $s=\lfloor\log_p m\rfloor$. Write $m=\sum_{i=b}^s d_ip^i$ with $d_b d_s\ne0$. For $b\le i\le s$ and any height $r\ge0$ put
\[
 x_i=p^{s-i}X+\sum_{j=i+1}^s p^{j-i}d_j,\qquad
 \mathcal M_{r,m}(X)=J_{r+b}M_{p^rm}(p^{r+s}X)J_{r+s}^{-1}.
\]
In particular $x_s=X$ and $x_i=p(d_{i+1}+x_{i+1})$ below it. The exact factorization is
\begin{equation}\label{oo:product}
 \mathcal M_{r,m}(X)=
 B_{r+b,d_b}(x_b)C B_{r+b+1,d_{b+1}}(x_{b+1})C
 \cdots C B_{r+s,d_s}(X)
\end{equation}
with a single factor for $b=s$. Indeed each interval of $p^{r+i}d_i$ steps starts at $p^{r+i}x_i$ in the shifted recurrence. At consecutive positions $J_{r+i}J_{r+i+1}^{-1}=C$. This identity also explains why retaining the zero digits between $b$ and $s$ is necessary.

\begin{corollary}[All columns and the lower coordinate]\label{oo:digits}
The matrix $\mathcal M_{r,m}$ is integral in every Taylor degree. The upper left entry satisfies
\begin{equation}\label{oo:lucas}
 U_{p^rm}(p^{r+s}X)\equiv U_{d_s}(X)\prod_{i=b}^{s-1}A(d_i)\pmod p .
\end{equation}
Define $\theta_j(y)=1$ if $j=0$. For $j\ge1$ take $\theta_j(y)=\chi^j f_0(y)$ where there is a sign and $\theta_j(y)=0$ in the ramified case. Then
\[
 p^{-(r+b)\epsilon}U_{p^rm-1}(p^{r+s}X)\equiv
 \begin{cases}
 \theta_{r+s}(d_s+X)\, U_{d_s-1}(X),& b=s,\\[2pt]
 \theta_{r+b}(d_b)\, A(d_b-1)\,
 \displaystyle\prod_{i=b+1}^{s-1}A(d_i)\,U_{d_s}(X),& b<s
 \end{cases}
 \pmod p .
\]
In addition, for every $j\ge0$, $0\le d<p$, and $x\in p\Zp[[X]]$,
\begin{equation}\label{oo:interior}
 (B_{j,d}(x)C)_{11}\equiv A(d)+xD(d)\pmod {p^2},
 \qquad (B_{j,d}(x)C)_{12}\equiv0\pmod {p^2}.
\end{equation}
\end{corollary}
\begin{proof}
Apply Theorem~\ref{oo:reduction} to \eqref{oo:product}. At each digit below the top the argument reduces to zero. For $d>0$ the second column of $M_d(0)$ is zero since $R(0)=0$. The connectors preserve the top coordinate. The top coordinate is therefore multiplied by $A(d)$ at every lower digit, including $d=0$. The last digit $d_b$ gives the lower entry as displayed.

For the first assertion in \eqref{oo:interior} the scalar and logarithmic bounds in \eqref{oo:lowjets} at $d<p$ give
\[
 A(p^jd)\equiv A(d),\qquad p^j D(p^jd)\equiv D(d)\pmod {p^2}
\]
by telescoping. Taylor integrality gives the claim. For the upper right entry and $d>0$ the first step supplies a factor of $R(p^jx)$, so its Taylor expansion starts in degree at least $e$ when $\epsilon=0$ and at least one otherwise. In the latter case $C$ supplies one further power of $p$. The digit zero satisfies both statements directly.
\end{proof}

The same argument handles every fixed offset at the right end of a step. For instance, in \eqref{oo:lucas} appending a digit $d$ at height zero multiplies the reduction by $A(d)$. The lower coordinate at a new nonzero digit is obtained by replacing that last multiplier by $A(d-1)$. For a string of zeros one must use the power of $p$ and the factor $\theta_j$ in the corollary before testing the lower coordinate. This distinction affects all three Cooper rows.

\subsection{The size of the edge coefficients}

In the Cooper rows, taking $r=0$, $m=n$ in Corollary~\ref{oo:digits} and increasing the argument scale if needed gives
\begin{equation}\label{oo:edgeall}
 v_p([X^j]U_{n-1}(p^lX))\ge v_p(n)
 \qquad (n\ge1,\ l\ge\ell(n),\ j\ge0).
\end{equation}
At $i>0$ recall $w=p^i$, $G_i=w^{-1}U_{w-1}(wx)$. We record a bound used again below,
\begin{equation}\label{oo:slope}
 v_p([x^j]G_i)\ge j-1\quad(j\ge1),\qquad G_i\equiv\chi^if_0(x+1)\pmod p .
\end{equation}
For $j<3$ use \eqref{oo:short}. For $j\ge3$ use the partial fractions of $x^{-3}G_i$. Only centers $-k/w$ with $1\le k<w$ contribute to degree $j$ of $G_i$. Write $h=v_p(k)<i$, so $v_p(w-k)=h$. The coefficient of degree $t<3$ in $U_k(-wy)U_{w-k-1}(wy)$ has order at least $h+t$. In fact for $h>0$ use \eqref{oo:edgeall} at $v=i-1$ and then the extra digit of scaling. For $h=0$ use \eqref{oo:scale}. The other factor always has the bound from \eqref{oo:scale}. Expanding the pole of order $3-t$ yields a lower bound
\[
 h+t-i+(j-t)(i-h)=j-1+(j-t-1)(i-h-1)\ge j-1.
\]
All poles of $G_i$ lie outside the closed unit disc. Its convergent Taylor expansion therefore also gives its Gauss reduction.

\section{Uniform stabilization and finite precision in the fifteen rows}\label{os:sec}

At a fixed precision it is possible to replace almost all the matrices in the digit product by a finite list depending only on the prime, the row and the precision. The difficulty lies in the lower coordinate. Three scalar interval lengths, the determinant and a shift relation suffice to reconstruct its change to the required precision.

\subsection{The matrices and the convergence statement}

Use the notation of Section~\ref{oo:sec}. Define
\[
 E_i(x)=\operatorname{diag}(1,f_i(x)),\qquad
 \widehat B_{i,d}(x)=E_i(x+d) B_{i,d}(x) E_i(x)^{-1}.
\]
Only the Cooper rows require these factors. The normalization ensures that the determinant has the same two nonzero progression offsets at every height. Where a sign was defined write $K=\operatorname{diag}(1,\chi)$.

\begin{theorem}[Stabilization of complete blocks]\label{os:stable}
For every signed case in Theorem~\ref{oo:reduction}, every $0\le d<p$ and every $i\ge0$,
\begin{equation}\label{os:block}
 \widehat B_{i+1,d}(x)\equiv K\widehat B_{i,d}(x)K\pmod {p^{i+1}} .
\end{equation}
The congruence holds in Gauss valuation and coefficientwise at zero. In the ramified case $(\eta)$ at five one has
\begin{equation}\label{os:ram}
 B_{i+1,d}(x)\equiv B_{i,d}(x)\pmod{5^{2i}}\qquad(i\ge1).
\end{equation}
For $d>0$ the off-diagonal entries and the bottom right entry in that case have order at least $2i$ at height $i\ge1$.
\end{theorem}

\subsection{The three scalar observations}

Write $F_{i,d}(x)=U_{p^id}(p^ix)$ and $F_i=F_{i,1}$. Set $N=i+1$ and $M=2N-1$. For the signed cases we need the estimate
\begin{equation}\label{os:scalar}
 F_{N,d}-F_{N-1,d}\equiv0\pmod {p^M}\quad(1\le d\le3)
 \qquad\text{in Gauss valuation}.
\end{equation}
For $e=3$ we give a direct argument from the three initial coefficients. Put $w=p^N$, $n=wd$ and consider $x^{-3}(F_{N,d}-F_{N-1,d})$. In \eqref{oo:pole} a common center $-k/w$ with $p\mid k$, $0\le k\le n$, uses the difference of
\[
 U_k(-wy)U_{n-k}(wy)
 \quad\hbox{and}\quad U_{k/p}(-wy/p)U_{(n-k)/p}(wy/p)
\]
through degree two. Put $h=\min(N,v_p(k))$, using $v_p(0)=+\infty$. Both factors have integral scaled coefficients by \eqref{oo:scale}. Each positive index $l$ among $k,n-k$ has $l=p^h u$, with $\lfloor\log_p u\rfloor\le N-h$. The vertical comparison \eqref{oo:lowjets} gives a bound through degree $j<3$ at scale $p^h$ of
\[
 \lambda h-v_p(\mu_0)-j\lfloor\log_p(Bu)\rfloor ,
\]
where $\lambda=2$ for $s_{18}$ and $3$ otherwise, $\mu_0=5$ for $(\eta),s_{10}$, $7$ for $s_7$, and $1$ otherwise. Here $B=2$ for $(\delta)$, $3$ for $(\eta)$ and $1$ otherwise. Passing to scale $w$ adds $j(N-h)$. In the signed cases we obtain at least $2h-1$ for $h\ge1$. Indeed the possible losses are two in $(\delta),(\eta)$, one in $s_7,s_{10}$, and none for $s_{18}$, using $p\ne5$ in $(\eta)$. The index zero contributes no difference. A product difference is handled a factor at a time. At $h=0$ only the first product occurs and its coefficients are integral.

All integral centers, those with $w\mid k$, now have principal coefficients of order at least $M$. At any other center a pole of order $a\ge1$ contributes to the coefficient of $x^j$ in its expansion at zero with order at least
\[
 \max(0,2h-1)+(j+a)(N-h).
\]
For $j\ge1$ this is at least $M$. Hence the rational difference after division by $x^3$ agrees in Gauss valuation with a constant modulo $p^M$. Its reflection under $x\mapsto-d-x$ changes sign and preserves that valuation. The constant vanishes modulo $p^M$ since $p$ is odd. Properness in \eqref{oo:pole} excludes an additional polynomial. This proves \eqref{os:scalar}.

\subsection{The quadratic case via interval determinants}

Suppose $e=2$. Reflection is now even and cannot eliminate the constant term left by the distant poles. We use five interval lengths. Throughout this argument $F_{i,d}$ also denotes $U_{p^id}(p^ix)$ for arbitrary integers $d\ge0$, so $F_{i,0}=1$. By multiplying $d$ consecutive one-step blocks in Theorem~\ref{oo:reduction}, these functions are Gauss integral for every $d$, with reduction $U_d$.

We first prove that there exist $k_d\in p^N\Zp$ such that
\begin{equation}\label{os:qconstants}
 x^{-2}(F_{N,d}-F_{N-1,d})\equiv k_d\pmod{p^{2N}}
 \quad\text{in Gauss valuation},\qquad 0\le d\le5,
\end{equation}
taking $k_0=0$. Use the same common-pole argument as for $e=3$, now with the first two coefficients only. For $wd<p^{N+1}$, both positive indices are $p^h u$ with $\ell(u)\le N-h$ at a common center. Equations \eqref{oo:scale} and \eqref{oo:lowjets} give integral factors and differences of order at least $2h$. At centers present only in the finer expression the factors are integral and $h=0$. If $d=p=5$ the only new issue is the index $p^{N+1}$ at one of the endpoints. The other index is zero and contributes exactly one as a factor. The comparison at height $N+1$, seed one, rescaled down one power of $p$, has precision at least $2(N+1)-j$ for $j=0,1$. Thus every integral center costs no precision modulo $p^{2N}$. At a center with $h<N$ the contribution of a pole of order $a\ge1$ in degree $j\ge0$ has order at least
\[
 2h+(j+a)(N-h)\ \ge\
 \begin{cases}N&j=0,\\2N&j\ge1.\end{cases}
\]
The expansions of these poles converge on the closed unit disc. Taking their constant terms for $k_d$ proves \eqref{os:qconstants}.

For $x_l=x+l$ consider the arrays over the Gauss field
\[
 \mathcal H_i(l,t)=x_l^{-2}F_{i,t-l}(x_l),\qquad 0\le l\le t .
\]
On any rectangle with largest row index at most the smallest column index their rank is at most two. At a cut between the two sets, transport the column $x_l^{-2}e_1$ forward to the cut and the row $e_1^{\mathsf t}$ backward from $t$ to it by right multiplication, using the intervening matrices $B_{i,1}$. Each entry is the resulting pairing. Adjacent two-by-two minors are units. Indeed modulo $p$ all scalar intervals agree with height zero. At that height the initial vectors $L(x_l)e_1/x_l^2,e_1/x_{l+1}^2$ are independent, as are the final rows $e_1^{\mathsf t},e_1^{\mathsf t}L(x_t)$ because $c$ is a unit. Every intervening step has unit determinant. Here $e_1,e_2$ are the two standard columns.

Take rows $0,1,2$ and columns $m,m+1,m+2$ for $m=2,3$. At height zero the cofactor matrix of the resulting three-by-three array is a Gauss unit times $l\,w^{\mathsf t}$, where
\begin{align*}
 l&=(x^2,-Q(x),c(x+1)^2)^{\mathsf t},\\
 w&=(c(x+m+1)^2,-Q(x+m+1),(x+m+2)^2)^{\mathsf t}.
\end{align*}
In fact $l$ is the left null vector since at position two its combination of the three initial vectors is
\[
 L(x+1)\big(L(x)e_1-Q(x)e_1/(x+1)^2\big)
     +c(x+1)^2 e_1/(x+2)^2=0 .
\]
The bracket equals $e_2$. The recurrence at the final three positions gives the right null vector $w$. The adjugate formula gives the asserted outer product, whose multiplier is a unit by any corner cofactor.

If $v=\min_{1\le d\le5}v_p(k_d)<2N$, put $z_d=p^{-v}k_d$, including $z_0=0$. Subtract the two zero determinants at heights $N$ and $N-1$, divide by $p^v$ and reduce modulo $p$. Higher products of differences disappear since $v\ge N\ge1$. By \eqref{os:qconstants} the linear terms use $z_{m+j-i}$, unaffected by translation. The cofactors reduce to the height-zero ones. Cancelling their common unit gives
\[
 \sum_{i,j=0}^2 l_iw_j z_{m+j-i}\equiv0\pmod p,\qquad m=2,3 ,
\]
where components start at index zero. This is a polynomial congruence of degree at most four. Its ten coefficients give the matrix
\[
 \mathcal B_{5(m-2)+h,d}=[x^h]\!
  \sum_{\substack{0\le i,j\le2\\m+j-i=d}}\!l_iw_j ,
 \qquad 0\le h\le4,\quad 1\le d\le5.
\]
For row sets $I=(0,2,4,5,9)$ and $J=(0,2,4,6,7)$ the determinants with all columns and their positive greatest common divisor are
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Row & $\det \mathcal B_I$ & $\det \mathcal B_J$ & $\gcd$\\ \midrule
A & $-1529856$ & $-191808000$ & $2^9 3^2$\\
B & $-13436928$ & $-856210500$ & $2^2 3^8$\\
C & $4449168$ & $470880000$ & $2^4 3^3$\\
D & $-1496640$ & $-169567500$ & $2^2 3\cdot5$\\
E & $-10551296$ & $-327680000$ & $2^{16}$\\
F & $-257707008$ & $-13956192000$ & $2^8 3^3$\\
\bottomrule
\end{tabular}
\end{center}
For an integer verification take coefficient triples $(j^2,2j,1)$ for $(x+j)^2$ and $(-aj(j+1)-b_0,-a(2j+1),-a)$ for $-Q(x+j)$. Convolve each pair of triples with its indicated scalar multipliers and add the resulting five coefficients in column $m+j-i$ of the appropriate block, omitting column zero. These two minors force $z_d\equiv0\bmod p$ for all $d$ except possibly in row $\mathrm D$ at five, contradicting the minimality of $v$ in all other cases.

In row $\mathrm D$ at five we first show that the five comparisons have precision $25$ when $N=1$. Put $u_{n,j}=[x^j]U_n(x)$, with negative subscripts giving zero. A short exact calculation gives
\[
 (25u_{5d,2}-u_{d,2})_{d=1}^5
 \equiv(375,375,125,500,0)\pmod{625}.
\]
For reproducibility start with $(u_{0,0},u_{0,1},u_{0,2})=(1,0,0)$ and for $n=0,\ldots,24$, $j=0,1,2$ in increasing order use
\begin{align*}
 (n+1)^2u_{n+1,j}
 &= (11n(n+1)+3)u_{n,j}+11(2n+1)u_{n,j-1}+11u_{n,j-2}\\
 &\quad+n^2u_{n-1,j}+2nu_{n-1,j-1}+u_{n-1,j-2}\\
 &\quad-2(n+1)u_{n+1,j-1}-u_{n+1,j-2}.
\end{align*}
Perform division in $\Q$ before reducing. These numbers agree with $k_d$ modulo $25$. Indeed the constant Laurent coefficient at zero receives no contribution from the principal part at zero, and those at $-1,\ldots,-4$ contribute zero modulo $25$. The possible double and simple terms at $-5$ have orders at least four and three, respectively, by the endpoint estimate above. Division by $5^2$ and $5$ still preserves two digits. It follows that $F_{1,d}\equiv F_{0,d}$ modulo $25$ in Gauss valuation. For every higher comparison \eqref{os:qconstants} already gives order at least $N\ge2$, so the arrays in these rectangles agree with height zero modulo $25$ at every height.

If $N\ge2$ and $v\le 2N-2$, repeat the determinant subtraction modulo $25$ after division by $5^v$. All errors from \eqref{os:qconstants} then have order at least two, as do the higher products since $v\ge2$. The height-zero cofactor calculation now gives $\mathcal B z\equiv0\bmod25$. The first minor has five-adic valuation one. Multiplication by its adjugate forces every $z_d$ to vanish modulo five, again a contradiction. This proves \eqref{os:scalar} in all quadratic cases, with the stronger bound $2N$ except possibly for $(\mathrm D,5)$.

\subsection{Recovering an edge up to its sign}

In the signed cases put
\[
 \widehat B_{i,1}(x)=
 \begin{pmatrix}F_i(x)& H_i(x)\\ S_i(x)& V_i(x)\end{pmatrix},
 \qquad \Delta_i(x)=\det\widehat B_{i,1}(x).
\]
Both $S_i$ and $H_i$ are Gauss units by Theorem~\ref{oo:reduction}. By \eqref{oo:upper},
\begin{equation}\label{os:reflection}
 S_i=f_i(x+1)G_i,\qquad
 H_i(x)=-\frac{P(x)}{(1+x)^e}S_i(-1-x),
 \qquad
 P(x)=\begin{cases}c x^e&\epsilon=0,\\d_* x&\epsilon=1.\end{cases}
\end{equation}
The formula also holds at $i=0$. We have $S_i\equiv\chi^i f_0(x+1)\bmod p$ and
\begin{equation}\label{os:slope}
 v_p([x^j]S_i)\ge j-\epsilon\qquad(j\ge0).
\end{equation}
This follows from \eqref{oo:slope} in the Cooper case and \eqref{oo:scale} in the homogeneous case, together with $S_0=f_0(x+1)$.

For the determinant ratio $J(x)=\Delta_N(x)/\Delta_{N-1}(x)$ there exist $\alpha,\beta\in p^N\Zp$ such that
\begin{equation}\label{os:det}
 J(x)\equiv1+\alpha+\beta x\pmod {p^M}.
\end{equation}
In a homogeneous signed row the ratio is $c^{p^N-p^{N-1}}\equiv1\bmod p^N$ by Euler's theorem. In \eqref{oo:det}, cancel the factors with nonunit constant terms after dividing them by $p$, exactly as in the reduction proof. What remains is $(-d_*)^{p^N-p^{N-1}}$ times a quotient of unit progressions. At $x=0$ the quotient is one modulo $p^N$ since each progression traverses the complete unit set modulo $p^N$. A factor divided by its constant is $1+p^N ux$ with $u\in\Zp$. Products and inverses have order at least $jN$ in degree $j$, proving \eqref{os:det}.

Let $R_i(x)=S_{i+1}(x)/S_i(x)$ temporarily. Products of two and three consecutive matrices give
\begin{align}
 H_i(x+1)S_i(x)&=F_{i,2}(x)-F_i(x+1)F_i(x),\label{os:two}\\
 H_i(x+1)\Delta_i(x)S_i(x-1)
 &= F_i(x)F_{i,3}(x-1)-F_{i,2}(x)F_{i,2}(x-1).\label{os:three}
\end{align}
For the latter identity the contribution through the first output of the middle matrix cancels, leaving $F_iV_i-H_i S_i$. The endpoint normalizations cancel between consecutive intervals. Each left side is a Gauss unit. Compare heights $i+1$ and $i$ using \eqref{os:scalar} and \eqref{os:reflection}. From \eqref{os:two} alone, and then by dividing \eqref{os:three} by \eqref{os:two}, we obtain
\begin{equation}\label{os:shift}
 R_i(-x-2) R_i(x)\equiv1,\qquad
 R_i(x)\equiv J(x)R_i(x-1) \pmod{p^M}.
\end{equation}
The products and the congruences here use the Gauss valuation. A quotient by a Gauss unit need not be regular everywhere on the closed unit disc. We next remove precisely this issue.

\begin{lemma}\label{os:polynomial}
Modulo $p^M$ the quotient $R_i$ agrees in Gauss valuation with a polynomial of degree at most $M-1$ whose coefficient of $x^j$ has order at least $j$.
\end{lemma}
\begin{proof}
In the homogeneous case $S_i$ has unit constant term and \eqref{os:slope} with $\epsilon=0$, so its inverse has the same bound by the coefficient recursion. This proves the claim. In a Cooper row the reduction of $S_i$ has one simple root. Hensel lifting in $\Zp$ gives a root $z$ of the convergent series $S_i$. Its translate $S_i(z-1)$ is a unit. Cross-multiply the second congruence of \eqref{os:shift} using the polynomial approximation \eqref{os:det}. The resulting difference is a restricted series of Gauss order at least $M$. Evaluation at $z$ gives $S_{i+1}(z)\equiv0\bmod p^M$. For $j=i,i+1$ put
\[
 V_j^*(x)=\frac{S_j(x)-S_j(z)}{x-z}.
\]
The coefficient of degree $n$ is a sum of $[x^l]S_j$ times $z^{l-1-n}$ for $l\ge n+1$, so has order at least $n$. Both constant coefficients are units by the linear reduction. In Gauss valuation $x-z$ is a unit. Consequently $R_i\equiv V_{i+1}^*/V_i^*\bmod p^M$ and we are back to the homogeneous argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{os:stable}]
Let
\[
 W(x)=1+\alpha x+\tfrac12\beta x(x+1).
\]
Then $W(x)\equiv J(x)W(x-1)\bmod p^M$ and $W\equiv1\bmod p^N$. The quotient $R_i/W$ is invariant under translation by one modulo $p^M$. By Lemma~\ref{os:polynomial} and $W^{-1}\equiv 2-W\bmod p^M$, it is represented by a polynomial of degree at most $M+1$. Expand in the integral monic basis $x^{\underline j}=x(x-1)\cdots(x-j+1)$ including $1$. The forward difference of the $j$th basis polynomial is $j x^{\underline{j-1}}$. Both changes of basis are integral. Thus every nonconstant coefficient in this basis has valuation at least
\[
 M-\lfloor\log_p(M+1)\rfloor\ge N,
\]
since $2N<p^N$ for $p\ge5$. It follows that $R_i$ is constant modulo $p^N$. Its reflection in \eqref{os:shift} forces the square of this constant to be one. Its reduction is $\chi$, so $R_i\equiv\chi\bmod p^N$. This proves the required congruence for $S_i$ and by reflection also for $H_i$. Equation \eqref{os:scalar} gives it for $F_i$. The last entry is determined by $F_i V_i=\Delta_i+H_i S_i$ and $F_i$ is a Gauss unit. The congruence at $d=1$ is proved. Multiplication gives the other digits because the middle signs cancel. The denominators normalized at zero have unit constant terms, as in Theorem~\ref{oo:reduction}.

\smallskip\noindent\emph{The edge at the ramified prime.}
Take $(\eta)$ at $p=5$, $Q(x)=(2x+1)(11x(x+1)+5)$ and $R(x)=125x^3$. For this argument index by the interval size, so that $\widetilde F_{5^a}=F_a$ and $\widetilde E_{5^a}=G_a$. Write
\[
 \widetilde F_w(x)=U_w(wx),\qquad \widetilde E_w(x)=U_{w-1}(wx),\qquad w=5^a.
\]
We first prove
\begin{equation}\label{os:etaedge}
 v_{\rm G}(\widetilde E_w)\ge 2a.
\end{equation}
Both functions are Gauss integral by \eqref{oo:scale} and their denominators. Indeed the poles of $\widetilde E_w$ lie strictly outside the closed unit disc, and multiplying $\widetilde F_w$ by $(1+x)^3$ has the same effect. Put $d=w/5$ when $a\ge1$. The last $d$ steps of the recurrence start at $d x'$ with $x'=5(x+1)-1$. Their first column consists of $\widetilde F_d(x'),\widetilde E_d(x')$. We have
\[
 v_{\rm G}(\widetilde F_d(x'))=-2.
\]
By reflection $\widetilde F_d(-1-y)=((1+y)/y)^3 \widetilde F_d(y)$, and $y=-5(x+1)$. The scalar $\widetilde F_d(0)$ equals $5$ modulo $25$ by \eqref{main:scalar} at seed one. Its higher Taylor coefficients are integral by \eqref{oo:scale}. Thus $\widetilde F_d(y)$ has Gauss order exactly one, since $x+1$ can be used as Gauss variable. This proves the equality.

The determinant of the last $d$ steps is $125^d(x'/(x'+1))^3$ of order $3d-3$. Eliminate the first input from the two output coordinates to obtain
\[
 \widetilde E_w(x)=\frac{\widetilde E_d(x')}{\widetilde F_d(x')}\widetilde F_w(x)
 +\frac{125^d(x'/(x'+1))^3}{\widetilde F_d(x')}U_{w-d-1}(wx).
\]
The last input is integral by the same denominator argument. Starting with $\widetilde E_1=1$, the induction bound for $\widetilde E_d$ remains valid under the substitution $x'$ since its poles are outside the closed unit disc. The two terms have orders at least $2(a-1)+2$ and $3d-1$, both at least $2a$. This proves \eqref{os:etaedge}.

In the single-interval transfer matrix $B_{a,1}=M_w(wx)$, the upper right entry is
\[
 -125\,\frac{x^3}{(x+1)^3} \widetilde E_w(-1-x).
\]
Its order is at least $2a+3$. The upper left entry is a Gauss unit. Indeed its linear coefficient at zero is congruent to $\widetilde F_1'(0)=6$ modulo five by \eqref{oo:lowjets}, and its normalized denominator has unit constant coefficient. The determinant has valuation $3w$, so the lower right entry is integral. In the product for any number of intervals, a contribution to the upper left entry which uses the second coordinate must use both off-diagonal entries. Consequently
\begin{equation}\label{os:etarank}
 U_{wm}(wu)\equiv\prod_{i=0}^{m-1} \widetilde F_w(u+i)
                        \pmod {5^{4a+3}}\qquad\text{in Gauss order}.
\end{equation}

\smallskip\noindent\emph{Recovery from the linear coefficient at seed two.}
Fix $r\ge1$, $q=5^r$, $P=q/5$ and put $B=3r-1$. The first three coefficients of $\widetilde F_q-\widetilde F_P$ have order at least $B$ by \eqref{oo:lowjets}. Apply the pole calculation to $u^{-3}(\widetilde F_q-\widetilde F_P)$. At $0,-1$ the principal coefficients have order at least $B$. At any remaining center with $s=v_5(k)<r$, they have order at least $3s-1$ because the two seeds $M=k/5^s,(q-k)/5^s$ satisfy $\lfloor\log_5(3M)\rfloor\le r-s$. For $s=0$ use \eqref{oo:scale}. In degrees $h\ge2$ the nonintegral centers therefore supply at least $3s-1+3(r-s)=B$ digits. Thus $u^{-3}(\widetilde F_q-\widetilde F_P)$ is affine modulo $5^B$ in Gauss order. Reflection sends this affine polynomial to its negative under $u\mapsto-1-u$, so it is a multiple of $2u+1$. Consequently
\[
 \widetilde F_q(u)-\widetilde F_P(u)\equiv c\,u^3(2u+1)\pmod {5^B}
\]
in Gauss order for some $c\in\mathbb Z_5$. This congruence is valid on Taylor expansion both at $0$ and at $1$, since the only possible integral pole is $-1$.

Use \eqref{os:etarank} at $m=2$ for $w=q,P$, where $4(r-1)+3\ge B$. These congruences also hold as Taylor series at zero since $-1,-2$ are units. The coefficient of $u$ in $U_{2q}(qu)-U_{2P}(Pu)$ is divisible by $5^B$ by \eqref{oo:lowjets} at $j=1$ and seed two, which has $\lfloor\log_5 2\rfloor=0$. The first factor in the product has zero difference through degree one modulo $5^B$. Thus
\[
 c\,[u]\left(\widetilde F_P(u)(u+1)^3(2u+3)\right)\equiv0\bmod 5^B.
\]
The bracketed coefficient is a unit since $\widetilde F_P(0)\equiv0$ and $\widetilde F_P'(0)\equiv1\bmod5$. This forces $c\equiv0\bmod5^B$. In the original height notation this proves
\begin{equation}\label{os:etagauss}
 v_{\rm G}(F_{i+1}-F_i)\ge3(i+1)-1\qquad(i\ge0).
\end{equation}
The upper right entry has valuation at least $2i+3$ by \eqref{oo:upper}. The determinant has valuation $3\cdot 5^i$. As $F_i$ is a Gauss unit the remaining entry has order at least $\min(3\cdot 5^i,4i+3)$. Thus $B_{i,1}$ agrees with $\operatorname{diag}(F_i,0)$ modulo $5^{2i}$ for $i\ge1$. Multiplication proves the assertion for every positive digit, and the case $d=0$ is immediate.
\end{proof}

\begin{corollary}[Scalar comparisons for intervals of arbitrary length]\label{os:long}
For $N\ge1$ and every integer $d\ge1$,
\[
 v_{\rm G}\big(U_{p^Nd}(p^Nx)-U_{p^{N-1}d}(p^{N-1}x)\big)\ge 2N-1.
\]
One may replace $2N-1$ by $2N$ for $e=2$ except at $(\mathrm D,5)$, and by $3N-1$ for $(\eta)$ at five.
\end{corollary}
\begin{proof}
In the ramified case apply \eqref{os:etarank} at the two heights. The errors have orders at least $4(N-1)+3\ge3N-1$, and \eqref{os:etagauss} applies to each factor. In the signed cases the proof of \eqref{os:scalar} gives the stated precision for lengths one through three. Length zero is exact. Use the arrays with entries $F_{i,t-l}(x+l)$ without the initial scaling. The same factorization at a cut gives rank at most two. Adjacent minors have unit determinant since the height-zero matrix has lower left entry one and upper right entry $-R(x)/(x+1)^e$, a Gauss unit for every signed row. At all other heights the scalar reductions are identical by multiplication of \eqref{oo:conj}.

Induct on $d\ge4$ in the rectangle with rows $0,1,2$ and columns $d-2,d-1,d$. All entries except the top right already agree to the stated precision by translation and induction. Replace that one entry in the lower-height rectangle by the corresponding higher-height entry. The new determinant is zero to the required precision by comparison with the higher-height rectangle. It equals the entry difference times a unit cofactor since the unmodified determinant is exactly zero. This proves the induction. For $d\ge p$ the Gauss conclusion alone does not give a Taylor comparison at zero, since a denominator may have a pole in $p\Zp$.
\end{proof}

\subsection{Stronger comparisons at the scalar exponent}

The same five short intervals recover most of the precision lost in the initial argument. The following estimate uses the same arithmetic inputs, including the losses in the quadratic Hasse coefficient.

\begin{theorem}[Propagation of scalar precision]\label{os:full}
For every $N,d\ge1$ the left side in Corollary~\ref{os:long} is at least $\lambda N-\tau$. The loss $\tau$ is given by the following table and is zero for all omitted pairs.
\[
\begin{array}{c|l}
 \tau &(\text{row},p)\\\hline
 1&(\mathrm D,5),\ ((\eta),5),\ (s_7,7),\ (s_{10},5)\\
 2&((\delta),5),\ ((\delta),7),\ ((\eta),7),\ ((\eta),11),\ ((\eta),13).
\end{array}
\]
The same precision holds coefficientwise at zero when $d<p$.
\end{theorem}
\begin{proof}
The ramified pair is covered by Corollary~\ref{os:long}. For every other row it suffices to establish the precision at $1\le d\le5$, by the last induction in that corollary. In the pole comparison for these lengths put
\[
  T=\lambda N-\sigma,\qquad
  \sigma=\begin{cases}0&e=2,\\ \tau&e=3.\end{cases}
\]
Every common center of height $h$ has principal coefficients of order at least $\lambda h-\sigma$. Indeed the positive factor indices $p^hu<p^{N+1}$ have $\ell(u)\le N-h$. In the cubic rows with $b_2>1$, we have $\ell(b_2u)\le N-h$ when $5b_2<p$ by $u\le5p^{N-h}$, and at most $N-h+1$ otherwise. This costs at most two digits and accounts for exactly the second line of the table among the signed rows. For $p=d=5$ and the endpoint index $p^{N+1}$ use \eqref{oo:lowjets} at height $N+1$ and seed one. The scale correction costs at most $e-1\le\lambda$ and the other factor is identically one. At $h=0$ individual integrality suffices.

Therefore
\[
 x^{-e}(F_{N,d}-F_{N-1,d})
 \quad\text{is a polynomial of degree at most }\lambda-2
 \quad\text{modulo }p^T
\]
in Gauss valuation. This follows because the nonintegral centers in degree $j\ge\lambda-1$ give order at least $\lambda h-\sigma+(j+1)(N-h)\ge T$. Reflection under $x\mapsto-d-x$ has sign $(-1)^e$, so we can take the polynomial to have that parity by averaging. For $e=3,\lambda=2$ it vanishes, proving the assertion for $s_{18}$. For $e=2$ the polynomial is constant even when $\lambda=3$. We may use exactly the quadratic determinant argument with $2N$ replaced throughout the target precision by $T$. The nonintegral constant contributions still have order at least $N$. At $(\mathrm D,5)$ for $N=1$ order two has already been proved. For $N\ge2$ the arrays already agree with height zero modulo $25$, so if $v<T-1$ the same determinant subtraction modulo $25$ after division by $5^v$ is valid and gives the same contradiction. This proves the claimed quadratic precision.

It remains to treat signed cubic rows with $\lambda=3$. Write the affine polynomial as $k_d(2x+d)$ and set $k_0=0$. Each $k_d$ is divisible by $p$ since $T\ge1$ and both intervals have the same reduction. Consider the arrays $x_l^{-3}F_{i,t-l}(x_l)$, again with $x_l=x+l$. The rank and adjacent-minor argument is unchanged. At height zero the two null vectors are
\[
 l=(x^3,-Q(x),R(x+1))^{\mathsf t},\qquad
 w=(R(x+m+1),-Q(x+m+1),(x+m+2)^3)^{\mathsf t}.
\]
Indeed $L(x+1)e_2=-R(x+1)e_1/(x+2)^3$ gives the first identity and the terminal recurrence gives the second. If $v=\min_d v_p(k_d)<T$, subtraction of determinants and division by $p^v$ as before would give a nonzero kernel modulo $p$ for the integer matrix
\[
 \mathcal C_{8(m-2)+h,d}
 =[x^h]\!\!\!\sum_{\substack{0\le i,j\le2\\m+j-i=d}}\!\!
 l_iw_j(2x+i+m+j)
 \quad (m=2,3,\ 0\le h\le7,\ 1\le d\le5).
\]
The last factor is $2(x+i)+(m+j-i)$ from translating the affine polynomial to its interval start. The positive Smith factors are
\[
\begin{array}{c|rrrrr@{\qquad}c|rrrrr}
(\gamma)&1&2&2&2&48 &(\alpha)&1&2&4&8&768\\
(\delta)&1&2&2&2&1296 &(\varepsilon)&1&2&8&32&1536\\
(\eta)&1&2&2&2&500 &(\zeta)&1&2&6&18&972\\
s_7&1&2&2&2&6&s_{10}&1&2&4&8&48
\end{array}
\]
For a direct reproducible calculation start with the zero $16$ by $5$ matrix. For $m=2,3$ and each $i,j=0,1,2$ put $d=m+j-i$ and skip $d=0$. Multiply the two displayed polynomial components and the linear factor by ordinary convolution, and add all eight coefficients in order to column $d$ beginning at row $8(m-2)$. To check the table without Smith reduction put $g_0=1$, and for $k=1,\ldots,5$ set $g_k$ equal to the gcd of
\[
 \left|\sum_{\pi\in S_k}\operatorname{sgn}(\pi)
             \prod_{a=1}^{k}\mathcal C_{I_a,J_{\pi(a)}}\right|
\]
over all increasing $k$-tuples $I$ from $0,\ldots,15$ and $J$ from $1,\ldots,5$. The five entries are $g_k/g_{k-1}$. For a check on the indexing, the total number of minors of positive size in one row of the table is
$\sum_{k=1}^5\binom{16}k\binom5k=\binom{21}5-1=20\,348$.
In the order read across each line the eight values of $g_5$ are
$384,49\,152,10\,368,786\,432,4\,000,209\,952,48,3\,072$.
Only the fifth value has a prime divisor above three. It belongs to $(\eta)$ at five, precisely the ramified case already treated separately. Thus $g_5$ is prime to $p$ in every signed case. Hence a five-row minor is a unit, giving the contradiction. The Taylor statement follows by clearing the normalized denominators for $d<p$.
\end{proof}

\subsection{Arbitrary seeds and all heights}

To apply the one-digit comparison to a seed with several digits, we must first check that the changes of basis agree where successive blocks meet.

\begin{corollary}\label{os:all}
For $m,b,s,x_i$ as in \eqref{oo:product} let
\[
 \widehat{\mathcal M}_{r,m}(X)=
 E_{r+b}(x_b+d_b)\mathcal M_{r,m}(X)E_{r+s}(X)^{-1}.
\]
In every signed case, coefficientwise in $\Zp[[X]]$,
\begin{equation}\label{os:heights}
 \widehat{\mathcal M}_{r+1,m}\equiv
 K\widehat{\mathcal M}_{r,m}K\pmod{p^{r+b+1}}\qquad(r\ge0).
\end{equation}
In particular $K^r\widehat{\mathcal M}_{r,m}K^r$ has a limit, with error of order at least $r+b+1$ in the coefficient supremum norm. In the ramified case $\mathcal M_{r,m}$ has a limit with only the top left entry possibly nonzero, with error of order at least $2(r+b)$ when $r+b\ge1$.
\end{corollary}
\begin{proof}
In \eqref{oo:product} the endpoint factors telescope because $x_i=p(x_{i+1}+d_{i+1})$ and the connectors are diagonal. Thus the normalized product replaces every factor by $\widehat B$. Substitution of $x_i$ is legitimate for the top digit by the Taylor statement, and for every other digit since $x_i\in p\Zp[[X]]$. Apply Theorem~\ref{os:stable} using the minimum precision, attained at the lowest nonzero digit. The connectors commute with $K$ and $K^2=I$. In the ramified case the positive top digit forces the limiting matrix to have the stated shape. Completeness for the supremum norm follows by taking the coefficient limits since all the estimates are uniform in the Taylor order.
\end{proof}

The hats leave the scalar entry unchanged. Without them the Cooper rows still satisfy the signed congruence to precision $p^{r+b}$ by $f_j\equiv1\bmod p^j$ for $j\ge1$. Convergence and a rate do not by themselves give analytic interpolation in the height variable.

\subsection{A uniform finite test for the whole matrix}

The length of a rational product grows with the seed. The pole estimates give a way to test its reduction using a number of Taylor coefficients independent of that length.

\begin{theorem}[A Taylor window independent of the length]\label{os:window}
Let $h\ge1$, $a_*=d_s$ and
\[
 \mathcal D_{a_*}(X)=\prod_{l=1}^{a_*}(1+X/l)^e.
\]
Modulo $p^h$, every entry of $\mathcal D_{a_*}\mathcal M_{r,m}$ is a polynomial. In positions $11,12,21,22$, respectively, its degree is at most
\[
 e(a_*+1)+h-2,\quad e(a_*+1)+h-1,\quad
 e(a_*+1)+h-1,\quad e(a_*+1)+h .
\]
Testing the entire scalar series for vanishing modulo $p^h$ requires only the coefficients of orders zero through $e(a_*+1)+h-2$.
\end{theorem}
\begin{proof}
Set $l=r+s$, $u=r+b$, $W=p^l$, $n=p^r m$, $z=WX$. For $n=1$ the claim follows by inspection. For $n\ge2$ the four entries of $\mathcal M_{r,m}$ are
\[
 \begin{pmatrix}
 z^e h_n(z)&-p^{l\epsilon}R(z)h_{n-1}(1+z)\\
 p^{-u\epsilon}z^e h_{n-1}(z)&
 -p^{(l-u)\epsilon}R(z)h_{n-2}(1+z)
 \end{pmatrix}.
\]
Here $h_j$ is the proper function in \eqref{oo:pole}. In each entry take out the displayed polynomial multiplier divided by $W^e$, using the principal parts of the remaining $W^e h_j$ in the variable $X$. For entries $11,12,21,22$ the multipliers have minimum valuations at least $0,-l\epsilon,-u\epsilon,-(l+u)\epsilon$ respectively. Each has degree at most $e$.

At center $-k/W$ the two local factors for those entries have index pairs
\[
 (k,n-k),\quad(k-1,n-k),\quad(k,n-k-1),\quad(k-1,n-k-1)
\]
respectively, using only centers for which both indices are nonnegative. Their arguments are $-Wy,Wy$. All such factors are integral by \eqref{oo:scale}. In a Cooper row, through degree two, an index $k-1$ gives order at least $\min(l,v_p(k))$ and an index $n-k-1$ gives at least $\min(u,v_p(k))$. Indeed $v_p(n)=u$, and for each positive index before decrement one can apply \eqref{oo:edgeall} at its actual valuation, since $n<p^{l+1}$. Thus every integral center fully compensates the negative valuations of the multipliers. Center zero, where present, cancels with $X^e$. All other integral centers are among $-1,\ldots,-a_*$. After multiplication by $\mathcal D_{a_*}$ these contributions have degree at most $ea_*+e-1$.

At a nonintegral center put $t=l-v_p(k)>0$. The possible loss after including both local factors is at most $ct$, where $c$ in this paragraph is $0,1,1,2$ respectively. In the expansion of a pole of order $j\ge1$ the coefficient of degree $v$ gains $(v+j)t$ digits. Thus we may discard $v\ge h+c-1$ before multiplying by the polynomial factors of total degree at most $ea_*+e$. This gives exactly the four bounds, since the denominator used to clear the integral centers has unit constant.
\end{proof}

\begin{theorem}[Finite states with values in a series ring]\label{os:auto}
Fix $p$, a row, $h\ge1$ and $r\ge0$. The map from positive seeds $m$ to $\mathcal M_{r,m}(X)\bmod p^h$, including all Taylor orders at once, can be evaluated by a finite automaton on the canonical base-$p$ expansion of $m$. The set of possible outputs is finite. The height may also be supplied by appending $r$ zeros to the word for $m$ and using the height-zero machine.
\end{theorem}
\begin{proof}
By Theorem~\ref{os:window} the output is determined by four coefficient lists through $ep+h$, together with the highest digit for the denominator. To recover the series multiply the truncated lists by $\mathcal D_{a_*}$, discard coefficients above the respective bounds and divide by $\mathcal D_{a_*}$. Thus arithmetic for reading the word can take place in the finite ring
\[
 \mathcal R=(\Z/p^h\Z)[X]/(X^{ep+h+1}).
\]
It suffices to handle height zero because $\mathcal M_{r,m}=\mathcal M_{0,p^r m}$ as an exact identity.

The matrices $B_{i,d}$ modulo $p^h$ require only the position data
\[
 \pi(i)=
 \begin{cases}
 i,& i<h,\\
 h+((i-h)\bmod 2),&i\ge h.
 \end{cases}
\]
This follows by applying \eqref{os:block} twice, removing the hats at positions at least $h$, or by \eqref{os:ram}. For a position of type $\pi(i)$ one may tabulate the actual rational matrices at that representative position. At the first step use $x_s=X$. Subsequently use $x_{i-1}=p(d_i+x_i)$. All these substitutions have either zero or nilpotent constant term. In fact all powers of a subsequent argument of exponent at least $h$ vanish modulo $p^h$. The indicated coefficient precision thus suffices for substitution and multiplication.

Read the digits from the top. At the first step the current product is $B_{s,d_s}(X)$. At every later digit left multiply the product by $B_{i,d_i}(x_i)C$. Save the current product whenever $d_i\ne0$. The most recently saved product is precisely \eqref{oo:product} after the last digit has been read. Trailing zeros have been counted in the positions yet do not force an extraneous connector into the answer.

The positions need not be supplied. Guess the finitely many types $\pi(i)$ as the word is read. Check that the preceding type is the successor of the new one and the last type is zero. The successor on the displayed list increments up to $h+1$ and sends $h+1$ to $h$. Backward induction from the end gives exactly one valid type assignment. Storing the set of all currently possible states makes this procedure deterministic. At the end retain the one with final type zero. All registers take values in finite sets, giving the assertion.
\end{proof}

For example one can count the seeds of each length whose scalar, logarithmic or entire normalized series vanishes modulo $p^h$ by the corresponding terminal-state test. The generating function in the length is rational. Indeed after the initial nonzero digit, let $T$ count transitions between states over all $p$ possible digits and let $\mathbf v,\mathbf w$ be the initial count row and accepting column. The count at length $j\ge1$ is $\mathbf v T^{j-1}\mathbf w$. The construction may have a large number of states. It gives uniform finiteness and exactness without any estimate of minimal state complexity.

\section{Seven transfers by elimination of auxiliary moments}\label{pos:sec}
The digit estimates give control at each precision. We now ask whether
the same two coordinates suffice as the precision increases. For a
binomial sum the natural digit calculation also keeps track of moments
of the summation index. Eliminating those moments is the step that
turns a formula for a chosen sum into an identity on the original
recurrence state.

We start with the rows admitting a three-moment calculation with no moving
poles. The moment method and the use of symmetric digits in row E are due to
R.~Blanco G\'omez, see
\cite{BG7,BGbal}.
Here we derive the descent to two coordinates directly from the shift in
the upper argument. This also gives a criterion for elimination with
arbitrarily many auxiliary coordinates.

\begin{theorem}\label{pos:main}
Take $\mathrm A,\mathrm C,\mathrm E,(\gamma),(\alpha),(\delta)$ or
$(\varepsilon)$, and let $p\ge5$. Set
\[
 \begin{array}{c|cccc}
 &\mathrm A&\mathrm C&\mathrm E&(\gamma),(\alpha),(\delta),(\varepsilon)\\\hline
 \lambda&3&2&2&3\\
 \chi&1&(-3/p)&(-1/p)&1
 \end{array}
\]
where the symbols in the second row are Legendre symbols. There is a unique
$T(y)\in\operatorname{Mat}_2(\Q_p\langle y\rangle)$ with
$T(n)X(n)=X(pn)$ for all $n\ge1$. Put
\[
 L_p(y)=M_p(py),\qquad J_c=\begin{pmatrix}0&1\\1/c&0\end{pmatrix},
 \qquad a_c(y)=\exp(y\log(c^{p-1})).
\]
Then
\begin{align}
 T(y+1)L(y)&=L_p(y)T(y),& T(0)&=\operatorname{diag}(1,\chi),\label{pos:inter}\\
 T(y)&=\chi a_c(y)J_cT(-y)J_c^{-1},&\det T(y)&=\chi a_c(y).\label{pos:reflection}
\end{align}
The first row is $(1,0)+O(y^\lambda)$. For every $i\ge0$ one has
\[
 v_p([y^i]T),\quad v_p([y^i]T^{-1})\ \ge\
 B_p(i)=\min_{j\ge i}(j-v_p(j!)).
\]
Both matrices therefore converge on $|y|_p<p^{(p-2)/(p-1)}$.
\end{theorem}

\subsection{A general elimination criterion}

Use $X(0)=(1,0)^{\mathsf t}$ and the homogeneous step
$L(y)$ with $p\nmid c$ and $R(y)=cy^e$. Call a collection of $d$
sequences independent over the meromorphic field if no nonzero row over
$\operatorname{Frac}(\Q_p\langle y\rangle)$ annihilates the observation
column at all sufficiently large positive integers. A useful sufficient
condition is that the $d$ observations at $p^r m_i$, for fixed positive
$m_i$, form square matrices with uniformly bounded entries and inverses
as $r$ tends to infinity. Indeed, clear denominators in a putative
relation and divide the row by its first power of $y$ with nonzero
coefficient. The constant row then gives products tending to zero with
these matrices, which forces it to vanish upon multiplication by their
bounded inverses. Replacing individual observation coordinates by
nonzero rational multiples preserves independence.

\begin{lemma}[Elimination in arbitrary auxiliary rank]\label{pos:remove}
Suppose $Y(n)=(X(n)^{\mathsf t},W(n)^{\mathsf t})^{\mathsf t}$ has
independent coordinates over the meromorphic field, with $W$ of length
$d\ge0$. Suppose
\[
 Y(n+1)=
 \begin{pmatrix}L(n)&0\\ C(n)&D(n)\end{pmatrix}Y(n)
 \qquad(n\ge1)
\]
with meromorphic blocks, where $D$ is regular and invertible at $-1$
and every nonnegative integer. Assume that two observations $X(p^r m_i)$
satisfy the boundedness criterion above. Suppose
\[
 X(pn)=S(n)Y(n),\qquad S=(T,H),\qquad n\ge1,
\]
where $S$ is meromorphic on the closed disc, its first row is regular,
and its second row has no possible pole except at zero. Then $H=0$,
$T$ is regular, and $T(y+1)L(y)=L_p(y)T(y)$.
\end{lemma}
\begin{proof}
Compare the two ways of computing $X(p(n+1))$ and use independence.
In the last $d$ columns the result is
\[
 H(y+1)D(y)=L_p(y)H(y).
\]
The second row of $L_p(y)$ is regular at $-1$ because only the
leftmost step in its product has a denominator vanishing there.
More explicitly, in the product for $L_p(y)$ the last step to act has argument $py+p-1$ and second row $(1,0)$. Every earlier denominator is nonzero at $y=-1$. Multiplying the second row of the displayed equation by $D(y)^{-1}$ near $-1$ therefore gives a regular germ for the second row of $H$ at zero. This argument uses regularity of both rows of $H$ at $-1$, and does not assume invertibility of $L_p(-1)$.
If $D_n=D(n-1)\cdots D(0)$, iteration gives
\[
 H(n)D_n=M_{pn}(0)H(0)
         =X(pn)e_1^{\mathsf t}H(0),\qquad n\ge1.
\]
Each column of $H(n)$ is therefore collinear with $X(pn)$.
For any such column, its value at zero has determinant tending to
zero with each of the two columns $X(p^{r+1}m_i)$, since the column is
continuous and the observations are bounded. The uniformly bounded
inverses force this value to be zero. Thus $H(0)=0$, and the identity
above gives $H(n)=0$ for every $n\ge1$. The identity principle proves
$H=0$. The first two columns now give the asserted intertwining, also
when $d=0$. The second row in
$T(y)=L_p(y-1)T(y-1)L(y-1)^{-1}$ is regular at zero because
$L(y-1)^{-1}$ is regular there. This removes the last possible pole.
\end{proof}

\subsection{The summands and recurrence certificates}

Write $w(y,k)$ for the summands in the following table on $0\le jk\le y$
with $y,k$ nonnegative integers, and extend them by zero outside the
support. The integer $j$ is fixed in each row.
\[
\begin{array}{c|r|l}
 &j&w(y,k)\\\hline
 \mathrm A&1&\binom yk^3\\
 \mathrm C&1&\binom yk^2\binom{2k}k\\
 \mathrm E&1&\binom yk\binom{2k}k\binom{2y-2k}{y-k}\\
 (\gamma)&1&\binom yk^2\binom{y+k}k^2\\
 (\alpha)&2&4^{y-2k}\binom y{2k}\binom{2k}k^2\binom{y+k}k\\
 (\delta)&3&(-1)^k3^{y-3k}\binom y{3k}\binom{3k}k
                  \binom{2k}k\binom{y+k}k\\
 (\varepsilon)&2&4^{y-2k}\binom y{2k}\binom{2k}k^2\binom{y+2k}{2k}
\end{array}
\]
Put $u_i(y)=\sum_k k^i w(y,k)$, with $0^0=1$. To check $u_0(y)=A(y)$
and obtain all the moment identities, use the operator
\[
 \mathcal D_y f(k)=K(y,k)f(k-1)-N(y,k)f(k).
\]
Here $K=k^3$ for $\mathrm A,\mathrm C$, $K=k^2(2y-2k+1)$ for
$\mathrm E$ and $K=k^4$ for the four cubics. The next table gives also
$q=w(y-1,k)/w(y,k)$ on the support, for $y\ge1$.
\begin{equation}\label{pos:table}
\begin{array}{c|l|l}
 &N(y,k)&q(y,k)\\\hline
 \mathrm A&(y-k)^3&(y-k)^3/y^3\\
 \mathrm C&2(2k+1)(y-k)^2&(y-k)^2/y^2\\
 \mathrm E&(2k+1)(y-k)^2&(y-k)^2/(2y(2y-2k-1))\\
 (\gamma)&(k-y)^2(k+y+1)^2&(y-k)^2/(y+k)^2\\
 (\alpha)&(2k+1)(k+y+1)(2k-y)(2k-y+1)/8&(y-2k)/(4(y+k))\\
 (\delta)&(3k-y)(3k-y+1)(3k-y+2)(k+y+1)/27&(y-3k)/(3(y+k))\\
 (\varepsilon)&(2k-y)(2k-y+1)(2k+y+1)(2k+y+2)/16&(y-2k)/(4(y+2k))
\end{array}
\end{equation}
Factorial cancellation gives the relation
\[
 K(y,k+1)w(y,k+1)=N(y,k)w(y,k).
\]
Thus $\sum_k w(y,k)\mathcal D_y f(k)=0$ whenever $f$ is regular at
all the arguments involved. The boundary terms vanish because
$K(y,0)=N(y,\lfloor y/j\rfloor)=0$.

The following certificates are rational identities,
so they can be checked by clearing denominators. Put $d_a=2y-2k-a$,
$h_a=y+k+a$, $b_a=y+2k+a$. For $y\ge2$ one has
\[
 y^e-Q(y-1)q(y,k)+c(y-1)^e q(y,k)q(y-1,k)=\mathcal D_y f(k)
\]
with
\[
\begin{array}{c|l}
 &f(k)\\\hline
 \mathrm A&
 \dfrac{-4k^3+18(y-1)k^2-3(y-1)(9y-8)k+
                  (y-1)(14y^2-23y+10)}{y^3(y-1)}\\[6pt]
 \mathrm C&(4y-3-3k)/y^2\\
 \mathrm E&\big(2(1-y)k+2y^2-5y+2\big)/(yd_1d_3)\\
 (\gamma)&4(2y-1)\big((2y-1)^2-2k^2-k\big)/(h_0h_1)^2\\
 (\alpha)&12(3y-2)/(h_0 h_1)\\
 (\delta)&36(4y-3)/(h_0 h_1)\\
 (\varepsilon)&32(2y-1)/(b_1 b_2)
\end{array}
\]
The $d_a$ that occur are odd integers and the remaining denominators
do not vanish on the required arguments. If $jk>y-1$, the first
quotient $q(y,k)$ is already zero. The product of the two quotients
therefore implements the twice shifted summand even at this boundary.
Summation gives the recurrence, while the values at $0,1$ are
$1,b_0$ in the notation of the recurrence. This proves the claim.

\subsection{Contiguous coordinates and the auxiliary shift}

For $\mathrm A,\mathrm C,\mathrm E$ the first moment is respectively
$yu_0/2,2yu_0/3,yu_0/2$. The first and third statements are symmetry.
In $\mathrm C$ use
\[
 w(y,k)=\sum_{a+b=k}\binom{y}{a,b,y-k}^2.
\]
All three indices in the resulting sum are symmetric, and $k$ is the
sum of two of them. For $y\ge1$ the respective expressions for
$y^2A(y-1)$ are
\[
 \tfrac32u_2-\tfrac14y^2u_0,\qquad
 y^2u_0-2yu_1+u_2,\qquad \tfrac12u_2.
\]
For A use $y^2A(y-1)=u_3/y$ by reflection and
$\sum_k(k-y/2)^3w(y,k)=0$. For C use the quotient $q$.
For E one has $k^2w(y,k)=2y(2k-1)w(y-1,k-1)$ for $k\ge1$, and the
sum uses the first moment at $y-1$.

For the cubic rows define $\rho,R_*,h_*$ by
\[
\begin{array}{c|c|r|l}
 &\rho(y)&h_*&R_*(y)\\\hline
 (\gamma)&2y^2+2y&12&17y^3+12y^2\\
 (\alpha)&(3y^2+3y-1)/4&3/4&y^3/4+3(y^2-y)/32\\
 (\delta)&(6y^2+6y-2)/9&4/3&(23y^3+12y^2-8y)/81\\
 (\varepsilon)&(2y^2+2y-1)/4&4&3y^3/4-y/2
\end{array}
\]
Then
\begin{equation}\label{pos:bridge}
 y^3 A(y-1)=R_*(y)u_0(y)+h_*(u_2(y)-\rho(y)u_1(y)).
\end{equation}
Indeed $y^3q-\mathcal D_y f=R_*+h_*(k^2-\rho k)$ with $f$ equal in
order to
\[
   \frac{4y}{h_1^2}+\frac{12}{h_1},\qquad
   \frac{3}{4h_1},\qquad\frac4{3h_1},\qquad\frac8{b_2}.
\]
For the first moment at $y-1$ write
\[
 kq-\mathcal D_y g=P_0+P_1 k+P_2 k^2,\qquad
 \mu=P_1+\rho P_2.
\]
The identities follow by multiplication from the following data.
\[
\begin{array}{c|l|l|l|r}
 &g&P_0&P_2&\mu\\\hline
 (\gamma)&-4(2k+3y+2)/(y^2 h_1^2)&-4(3y+2)&-8/y^2&1\\
 (\alpha)&-3/(4y^2h_1)&-3(y-1)/(32y)&-3/(4y^2)&-1/2\\
 (\delta)&-4/(3y^2h_1)&4(y-2)(y-1)/(81y)&-4/(3y^2)&-1\\
 (\varepsilon)&-4/(y^2b_2)&-(y^2-1)/(4y)&-2/y^2&-1/4
\end{array}
\]
All these certificates are regular at the needed indices for $y\ge1$.
Combining the two identities gives
\[
 u_1(y-1)=\mu u_1(y)+P_0 A(y)+
             \frac{P_2}{h_*}\big(y^3A(y-1)-R_* A(y)\big).
\]
Upon replacing $y$ by $n+1$ and using the scalar recurrence, the column
$Y(n)=(X(n)^{\mathsf t},u_1(n))^{\mathsf t}$ has the shift of
Lemma~\ref{pos:remove}, with $D=\mu^{-1}$. The fact that this block
is constant and nonzero will remove the third coordinate.

\subsection{Independence at shrinking arguments}

By \eqref{main:scalar}, $A(pn)\equiv A(n)\bmod p$. Starting the recurrence
at $pn$ and using the unit denominators for the subsequent $p-1$ steps
gives $A(pn+i)\equiv A(n)A(i)\bmod p$ for $0\le i<p$.
In our rows $A(p-1)\equiv\chi$. For A sum $(-1)^k$. In C,
with $m=(p-1)/2$, use
$\binom{2k}k\equiv(-4)^k\binom mk\bmod p$ for $0\le k<p$,
so the sum is $(-3)^m$. In E only $k=m$ contributes and gives
$(-1)^m$. In the four cubic rows only $k=0$ contributes, since a positive
$k$ in the support includes $\binom{p-1+l}l$ with $0<l<p$. Thus
\begin{equation}\label{pos:digit}
 X(pn)\equiv\operatorname{diag}(1,\chi)X(n)\pmod p\qquad(n>0).
\end{equation}
The determinants of the column pairs $X(1),X(a)$, taking $a=3$ for
$(\delta)$ and $a=2$ otherwise, are
\[
             -6,\ -6,\ -4,\ -48,\ -12,\ 24,\ -24
\]
in the order of \eqref{pos:table}. They remain units at all heights.

For the four cubic rows put $Z(n)=u_1(n)/n$ for $n>0$. These numbers
are $p$-integral by the identity
\[
 \frac{k}{n}\binom n{jk}=\frac1j\binom{n-1}{jk-1}
 \qquad(k\ge1).
\]
Here $j$ is the support parameter of the row. We claim
\begin{equation}\label{pos:third}
 Z(pn)\equiv a_* Z(n)+(1-a_*)A(n)/j\pmod p,
\end{equation}
where $a_*=1,(-1/p),(-3/p),(-1/p)$ in the order of the four cubics.

Write the summation index as $pl+t$, $0\le t<p$. For $t=0$ the
original ratio $(pl)/(pn)=l/n$ may not be integral separately.
Apply the displayed binomial identity before Lucas's congruence.
For $l\ge1$,
$\binom{pn-1}{pjl-1}\equiv\binom{n-1}{jl-1}$, and all other factors
reduce to the corresponding factors at $n,l$. This gives $Z(n)$.
For $t>0$ in $(\gamma)$ the second factor $\binom{pn}{pl+t}$ kills
the term. In the other three cases the central or trinomial coefficient
is divisible by $p$ whenever $jt\ge p$, by a carry in the units digit.
Thus only $0<t\le\lfloor(p-1)/j\rfloor$ needs consideration. Here
\[
 \binom{pn-1}{pjl+jt-1}\equiv
 \binom{n-1}{jl}(-1)^{jt-1}\pmod p .
\]
The additional upper binomial involving $pn$ and $pl+t$ has unit-digit
factor one. The power of the base contributes the extra factor
$4^{-2t}$ or $3^{-3t}$, and the sign in $(\delta)$ contributes
$(-1)^t$. Consequently the terms at this $t$ sum to
$-b_t(A(n)-jZ(n))/j$, using
$\binom{n-1}{jl}=(1-jl/n)\binom n{jl}$. Explicitly,
\[
 b_t=
 \begin{cases}
  16^{-t}\binom{2t}t^2,&(\alpha),(\varepsilon),\\[2pt]
  27^{-t}(3t)!/(t!)^3,&(\delta).
 \end{cases}
\]
This also gives zero from the missing last term if $jl=n$.
Including $b_0=1$, the first sum of the $b_t$ reduces to
$\sum_t\binom mt^2=\binom{p-1}m$. For the second use
$b_t=\binom{-1/3}t\binom{-2/3}t$. The least residues of the two
upper arguments are $\lfloor p/3\rfloor$ and $p-1-\lfloor p/3\rfloor$
in some order, so the sum is $\binom{p-1}{\lfloor p/3\rfloor}$ modulo $p$.
The two values are $(-1/p)$ and $(-3/p)$, respectively, by Euler's
criterion and quadratic reciprocity. This proves \eqref{pos:third}.

The three columns $(A(n),A(n-1),Z(n))^{\mathsf t}$ at $n=1,2,3$,
replacing $1,2,3$ by $1,3,4$ in $(\delta)$, have determinants
$432,96,144,768$ respectively. For example the rows indexed by $n$
in the two less immediate cases are
\[
 (\delta):\quad
 \begin{pmatrix}3&1&0\\3&9&-8\\-279&3&-90\end{pmatrix},
 \qquad
 (\varepsilon):\quad
 \begin{pmatrix}4&1&0\\40&4&12\\544&40&160\end{pmatrix}.
\]
By \eqref{pos:digit} and \eqref{pos:third} each scaling multiplies
these determinants by a unit modulo $p$. This proves the required
independence, including for the unnormalized last coordinate $u_1(n)$.

\subsection{An estimate for balanced factorial quotients}

We give the coefficient estimate in a form that allows additional
summation variables. Define
\[
 L_*(i)=i-v_p(i!),\qquad B_p(i)=\min_{j\ge i}L_*(j).
\]
Then $B_p$ is nondecreasing, has increments at most one, and is
subadditive. For the increment use $L_*(i+1)\le L_*(i)+1$ if $i$
realizes the minimum and otherwise keep the minimizing index. For
subadditivity use $L_*(a+b)\le L_*(a)+L_*(b)$ on minimizing indices,
by integrality of $\binom{a+b}a$. Legendre's formula gives
$B_p(i)\ge i-i/(p-1)$. Products and sums of series satisfying a
$B_p(i)$ bound in total degree $i$ preserve this bound. Translations
by integral vectors also preserve it by monotonicity and convergence.

\begin{lemma}\label{pos:factorial}
For $F_i=\sum_{a=1}^{p-1}a^{-i}$ and $S_i(v)=\sum_{t=0}^{v-1}t^i$
interpreted as a polynomial, put
\[
 g(v)=\sum_{i\ge1}\frac{(-1)^{i-1}p^i}{i}F_i S_i(v).
\]
It is a restricted series. For integers $v\ge0$,
\[
 (pv)!=p^v v!\,((p-1)!)^v\exp g(v).
\]
Let $\ell_b$ be finitely many integral homogeneous linear forms in
any number of variables and $m_b$ integers with $\sum_b m_b\ell_b=0$.
If $P$ is a homogeneous linear form over $p\Zp$, then each of
$\mathcal H=P+\sum_b m_b g(\ell_b)$ and $\exp(\mathcal H)$ has all
coefficients of total degree $s$ of valuation at least $L_*(s)$.
\end{lemma}
\begin{proof}
The factorial identity follows by isolating multiples of $p$ and
expanding $\log(1+pt/a)$ in each complete block. Expansion of $t^i$
in falling factorials has integral coefficients and summing a falling
factorial of degree $j$ divides by $j+1$. Thus the series for $g$
converges in the restricted norm. Moreover
\[
 g(v+1)-g(v)=\log\prod_{a=1}^{p-1}(1+pv/a)
\]
is invariant under $v\mapsto-v-1$ by replacing $a$ by $p-a$ and using
the even number of factors. Hence $g(-v)=-g(v)$ by induction on integer
arguments and the identity principle.

For the Bernoulli numbers $\mathcal B_i$ in the convention
$\mathcal B_1=-1/2$, one has $v_p(\mathcal B_i)\ge-1$. Indeed the
sums of the $i$th powers on $0,\ldots,p^r-1$ are divisible by $p^{r-1}$
by induction, reducing the $p$ lifts modulo $p^{r-1}$. Dividing by
$p^r$ and taking the limit gives the linear coefficient of the power
sum polynomial, namely $\mathcal B_i$. For odd $s\ge3$, the usual
power sum identity gives the particularly useful cancellation
\[
 [v^s]g(v)=\frac1{s(s-1)}
  \sum_{i\ge s-1}(-1)^{i-1}p^i F_i
                 \binom{i-1}{s-2}\mathcal B_{i+1-s}.
\]
Here $\binom{i}{s-1}/i=\binom{i-1}{s-2}/(s-1)$.
The terms in the sum with $i\ge s$ have valuation at least $s$,
using $\mathcal B_1$ at equality. The first has valuation at least
$s-1+\mathbf1_{(p-1)\nmid(s-1)}$ by the sum in the finite field.
When $s<p$ the bound is $s$ after division. At $s=p$ the form
$\sum_b m_b\ell_b^p$ vanishes modulo $p$ by balance, giving at least
$p-1$. For $s\ge p+2$ use $v_p((s-2)!)\ge1$, which gives
$s-1-v_p(s(s-1))\ge L_*(s)$. The linear term of $g$ cancels by
balance. This proves the logarithmic bound. For multiplicities
$r_s$ of the homogeneous terms in the exponential, $\sum s r_s=N$,
the loss from $\prod (s!)^{r_s}r_s!$ is at most $v_p(N!)$ by counting
partitions of a labelled set into unordered blocks of the indicated
sizes. This proves the exponential bound as well.
\end{proof}

\subsection{Digit splitting and reduction with a convergent quotient}

For the factorial table above define $\mathcal H(y,k)$ by adding
$m g(\ell)$ for each factorial $\ell!$ with signed multiplicity $m$
in $w(y,k)$, after expansion of all binomials. If the summand includes
$\beta^{y-jk}$ add $(y-jk)\log(\beta^{p-1})$. In $(\delta)$ the sign
cancels at aligned indices since $p$ is odd. Each binomial is balanced.
The quotient $w(py,pk)/w(y,k)$ on the support is therefore
$\exp\mathcal H(y,k)$ by Lemma~\ref{pos:factorial}.

Put $Y=py$, $K_0=pk$, and take digits $0\le t<p$ except that
in E we take $-(p-1)/2\le t\le(p-1)/2$. Set $P_0=1$ locally, and
for positive digits define
\[
 P_t(Y,K_0)=
 \prod_{a=0}^{t-1}\frac{N(Y,K_0+a)}{K(Y,K_0+a+1)} .
\]
In all rows except E the denominators have unit constant terms since
$a+1<p$. In E the extra factors $2(Y-K_0)-2a-1$ also have unit
constant terms for the chosen range. Put
$P_{-t}(Y,K_0)=P_t(Y,Y-K_0)$ in E by symmetry. This is why the
symmetric set of digits is used. At $y=n\ge0$ these expressions give
the exact quotient for the shift from $pk$ to $pk+t$ of the upper
index $pn$. In the cubic rows an index leaving the support has a zero
in the numerator by \eqref{pos:table}. In E the positive digits vanish
at $k=n$ and the negative digits at $k=0$. Thus no boundary term is
missing or counted twice. For $i=0,1,2$ put
\begin{align}
 G_i(y,k)&=\exp\mathcal H(y,k)\sum_t(K_0+t)^iP_t(Y,K_0),\label{pos:weights}\\
 u_i(pn)&=\sum_k w(n,k)G_i(n,k).\notag
\end{align}
The coefficient of every monomial of total degree $N_0$ in $G_i$
has valuation at least $B_p(N_0)$ since the factor after the exponential
is integral in $py,pk$.

In each row reduce every $G_i$ to
\begin{equation}\label{pos:red}
 G_i=H_i+\mathcal D_y\phi_i,\qquad
 H_i=h_{i0}(y)+h_{i1}(y)k+h_{i2}(y)k^2
\end{equation}
in $\Zp\langle y,k\rangle$. To justify this step, first reduce $k^b$
for $b\ge3$ using $\mathcal D_y(k^{b-3})$. In the three quadratic rows
its coefficient of $k^b$ is respectively $2,-3,-4$, and its total
degree is at most $b$. Thus each pivot is integral and the total
degree never increases. In the four cubic rows the expansion
$N(y,k)=k^4+2k^3+\cdots$ gives the pivot $-(b-1)$.
All remaining powers of $k$ are smaller. Both quotient and remainder
of $k^b$ then have denominators dividing $(b-1)!$ over $\Zp$ by
induction, since each descending path uses each pivot at most once.
Thus for an input monomial of positive total degree $N_0$ the resulting
coefficients have valuation at least
\[
 B_p(N_0)-v_p(N_0!)\ge N_0\left(1-\frac2{p-1}\right).
\]
This proves convergence of both sums, including the quotient.
Substitution of $k-1$ preserves the restricted norm bound, so
\eqref{pos:red} follows from the polynomial identities. Summing gives
$u_i(pn)=\sum_{l=0}^2 h_{il}(n)u_l(n)$ because the difference terms
telescope. In the quadratic cases we have already proved
\begin{equation}\label{pos:quadbound}
 v_p([y^a]h_{il})\ge B_p(a+l)
\end{equation}
by the total degree bound. In the cubic cases one must recover the
precision apparently lost to the pivots.

\subsection{Passage to two coordinates with the full degree bound}

Eliminating an auxiliary moment could in principle introduce denominators into the first row. The dependence among its coefficients will instead impose a degree bound before we divide.

\begin{proof}[Proof of Theorem~\ref{pos:main}]
In the quadratic rows the expressions for $u_1,u_2$ in terms of $X(n)$
have polynomial coefficients of degrees at most one and two,
respectively. Using them at $n$ and the formulas for $(pn)^2A(pn-1)$
at the output gives a meromorphic transfer $T$ whose first row is
analytic and whose second row has at most a pole at zero. The first
row has the required coefficient bound by \eqref{pos:quadbound},
since degree $l$ in the input column comes with at least $l$ units
of allowed degree in that estimate. Apply Lemma~\ref{pos:remove}
with no auxiliary coordinates.

For each cubic row use \eqref{pos:bridge} to write
\[
 u_2(n)=\rho(n)u_1(n)+\frac{n^3A(n-1)-R_*(n)A(n)}{h_*}.
\]
At the output use the same identity at $pn$ to recover $A(pn-1)$
from the three output moments. The result is a two-by-three matrix
as in Lemma~\ref{pos:remove}, with auxiliary coordinate $u_1(n)$ and
only a possible second-row pole at zero from division by $(py)^3$.
The lemma applies by the shift and independence proved above. In
particular the coefficient of $u_1$ in the first output is identically
zero, giving the exact identity
\begin{equation}\label{pos:syzygy}
 h_{01}+\rho h_{02}=0.
\end{equation}

We now prove the bounds for the cubic first row without further
division by any pivot. Fix $a\ge1$ and work modulo $p^{B_p(a)}$.
All series in \eqref{pos:red} reduce to polynomials, and $G_0$
has total degree at most $a-1$ by its original coefficient estimate.
Suppose $H_0$ has total degree $M\ge a$. Then $\phi_0\ne0$ in the
reduced ring. Write $\Phi$ for its top homogeneous part.
In each cubic row
\[
 N^{[4]}(y,k)-k^4=y^2 Q_2(y,k)
\]
where $N^{[4]}$ is the part of total degree four and $Q_2$ is
homogeneous of degree two with coefficient of $k^2$ respectively
$-2,-3/4,-2/3,-1/2$. This follows by multiplication in
\eqref{pos:table}. Since these leading coefficients are units, even
in the reduced ring the top term of $-\mathcal D_y\phi_0$ is
$y^2Q_2\Phi$, and its degree in $k$ is exactly $2+\deg_k\Phi$.
Indeed $\phi_0(y,k-1)-\phi_0(y,k)$ has smaller total degree than
$\phi_0$. As $\deg G_0<M$ and $\deg_k H_0\le2$, the term just computed
must be the top term of $H_0$ and $\Phi$ must be a nonzero multiple
of $y^{M-4}$. Thus $[y^{M-2}]h_{02}\ne0$. But $\rho$ has a unit
quadratic coefficient in every row, and $\deg h_{01}\le M-1$,
contradicting \eqref{pos:syzygy} at degree $M$.

Consequently $\deg H_0\le a-1$ in this ring. The identity
\eqref{pos:syzygy} further gives $\deg h_{02}\le a-4$ from
$\deg h_{01}\le a-2$, with negative bounds denoting zero.
Varying $a$ yields
\[
 v_p([y^i]h_{00})\ge B_p(i),\qquad
 v_p([y^i]h_{02})\ge B_p(i+3).
\]
The first row is $(h_{00}-R_*h_{02}/h_*,y^3h_{02}/h_*)$.
It has the stated bound since $h_*$ is a unit and $\deg R_*\le3$.

In all seven rows $T$ is now regular and satisfies the intertwining.
Uniqueness follows from the two-column criterion. To determine the
order of the upper correction, take the two positive seeds $m_i$
used in \eqref{pos:digit}. At $y=p^r m_i$ the scalar congruence
\eqref{main:scalar} gives
\[
 \big(e_1^{\mathsf t}T(y)-e_1^{\mathsf t}\big)X(y)
      \in p^{\lambda(r+1)}\Zp .
\]
If the row on the left had a first nonzero coefficient at a degree
$l<\lambda$, division by $y^l$ would show that the products of
this coefficient with both observations tend to zero. The inverses
of the observation matrices are bounded, a contradiction.

Multiplying the intertwining by $(y+1)^e$ and evaluating its second
row at $-1$ gives $T_{21}(0)=0$ because $(-1)^e c\ne0$ and the second
row of $L_p$ is regular there. Write $T(0)=\operatorname{diag}(1,d_0)$.
By \eqref{pos:digit} the lower entries of $X(p^r)$ are units and
the ratios of consecutive such entries reduce to $\chi$. As
$T_{21}(p^r)\to0$, $T_{22}(p^r)\to d_0$, it follows that $d_0$
is a unit with residue $\chi$. The determinants of $L,L_p$ are
$c y^e/(1+y)^e$ and $c^p y^e/(1+y)^e$ respectively. Thus
$\det T(y+1)=c^{p-1}\det T(y)$ and $\det T=d_0a_c$ by integer
iteration and continuity.

Finally $Q(-1-y)=(-1)^eQ(y)$ gives
$J_cL(-1-y)J_c^{-1}=cL(y)^{-1}$ and, reversing the factors,
$J_cL_p(-1-y)J_c^{-1}=c^pL_p(y)^{-1}$. Therefore
\[
 T^*(y)=d_0^{-1}a_c(y)J_cT(-y)J_c^{-1}
\]
satisfies the same intertwining and $T^*(0)e_1=e_1$. Iteration on
nonnegative integers shows $T^*(n)X(n)=X(pn)$, hence $T^*=T$.
The second diagonal entry at zero gives $d_0=d_0^{-1}$, so
$d_0=\chi$. In particular the second row is
\[
     \chi a_c(y)\big(T_{12}(-y)/c,\ T_{11}(-y)\big).
\]
Both $a_c$ and $a_c^{-1}$ have degree-$i$ coefficient valuation at
least $i-v_p(i!)$. Subadditivity now proves the same $B_p$ bound
for the lower row as for the upper row, and the adjugate formula
proves it for the inverse. This finishes the proof.
\end{proof}

\begin{corollary}\label{pos:edge}
At every $n\ge1$ in these rows,
\[
 A(pn-1)\equiv\chi c^{(p-1)n} A(n-1)\pmod{(pn)^\lambda\Zp}.
\]
Moreover the matrix identity
\[
 M_{pn+j}(py)=M_j(p(y+n))\,T(y+n)M_n(y)T(y)^{-1}
\]
holds meromorphically for every $n,j\ge0$.
\end{corollary}
\begin{proof}
The correction in each entry of the reflected lower row, after removal
of $\chi a_c$, has order at least $\lambda$ in $y$ and coefficient
valuation at least $B_p(\lambda)=\lambda$ by $p\ge5$ and $\lambda\le3$.
This proves the congruence. For the matrix identity multiply
\eqref{pos:inter} at $y,\ldots,y+n-1$ in order, then append the
remaining $j$ factors on the left.
\end{proof}

\section{An exact two-dimensional transfer for the triangular sum}\label{tr:sec}

Fix a prime $p\ge5$ and write $v=\vp$, $v(p)=1$. In this section
\[
 c=-27,\quad Q(y)=(2y+1)(9y(y+1)+3),\quad
 L(y)=\begin{pmatrix}Q(y)/(y+1)^3&-cy^3/(y+1)^3\\1&0\end{pmatrix}.
\]
Let $U_{-1}=0$, $U_0=1$ and put
\[
 X_n(z)=\binom{U_n(z)}{U_{n-1}(z)},\qquad
 X_{n+1}(z)=L(n+z)X_n(z),\qquad A(n)=U_n(0).
\]
This is the row $(\zeta)$, with $A(0),\ldots,A(4)=1,3,27,309,4059$.
Define $L_p(y)=L(py+p-1)\cdots L(py)$,
$\chi=\left(\frac p3\right)$ (Legendre symbol),
$a_c(y)=\exp(y\log(c^{p-1}))$, and
$J_c=\left(\begin{smallmatrix}0&1\\1/c&0\end{smallmatrix}\right)$.
The notation $\Zp\langle y\rangle$ means the series with integral coefficients tending to zero.

\begin{theorem}[Exact projection]\label{tr:main}
There is a unique restricted analytic matrix $T$ over $\Q_p$ with
$X_{pn}(0)=T(n)X_n(0)$ for every positive integer $n$. In fact,
\begin{equation}\label{tr:form}
 T(y)=
 \begin{pmatrix}
 1+(py)^3 A_*(y)&(py)^3 B_*(y)\\
 -\chi a_c(y)(py)^3 B_*(-y)/c&
 \chi a_c(y)(1-(py)^3 A_*(-y))
 \end{pmatrix}
\end{equation}
where $A_*,B_*\in\Zp\langle y\rangle$.
It satisfies
\begin{align}
 T(y+1)L(y)&=L_p(y)T(y), \label{tr:shift}\\
 \det T(y)&=\chi a_c(y),&
 T(y)&=\chi a_c(y)J_cT(-y)J_c^{-1}.\label{tr:det}
\end{align}
The coefficient bound for both matrices is
\begin{equation}\label{tri:rad}
 v([y^n]T),\ v([y^n]T^{-1})\ \ge B_p(n)
 =\min_{j\ge n}\big(j-v_p(j!)\big)\ge (p-2)n/(p-1).
\end{equation}
\end{theorem}

The proof has three parts. First we reduce polynomial moments of a triangular sum by two exact differences, with a loss controlled in terms of the degree. Next we prove that the digit operators have only two surviving coordinates, using translations of the lower and upper indices. Finally two local functionals give the stronger estimate \eqref{tri:rad} without the loss in the polynomial reduction. For the identification of the shifted column in \cite{PM} we supply a direct certificate below.

\subsection{The triangular sum and its boundary}

Fix $n\ge1$. Write $X=n+z$ in $\Q_p[z]/(z^2)$. Here $X$ without a subscript denotes the entire translated upper argument. Define
\begin{align*}
 V(X;a,l)&=\binom Xa^2\binom Xl\binom{X-a}l
                         \binom{X+l-a}{l-a},\\
 J&=\frac{X}{X+l-a},\qquad K=1-J,\qquad
 [G]_n=\sum_{0\le a\le l\le n}V(X;a,l)G(X;a,l),\\
 \mathcal Z_n(X)&=[1]_n.
\end{align*}
All binomial coefficients with variable upper entry are polynomials. Rational multipliers are taken in their germs at $n$. Put $\mathcal Z_0(z)=1$, and retain all terms with $a+l>n$ until the first derivative has been taken. Such terms can contribute to that derivative.
The calculation requires a reduction valid in every degree, including degrees exceeding $p$. Define
\[
 \begin{aligned}
 \mathcal D_a R&=(X-a)(X-a-l)K R(a+1,l)-a^2R(a,l),\\
 \mathcal D_l R&=(X-l)(X-a-l) R(a,l+1)-l^2 K R(a,l).
 \end{aligned}
\]
Other arguments of $R$ stay fixed. For polynomial inputs,
$[\mathcal D_a R]_n=[\mathcal D_l R]_n=0$. Indeed the ratios for increasing $a$ and $l$ are
\[
 \frac{(X-a)(X-a-l)K}{(a+1)^2},\qquad
 \frac{(X-l)(X-a-l)(X+l-a+1)}{(l+1)^2(l-a+1)} .
\]
These give telescoping sums with zero flux on $a=0$ and $a=l$ in the first direction and at $l=a$ in the second. The remaining flux at $l=n$ contains $(X-n)(X-a-n)V(X;a,n)$, which vanishes to order at least two. At $a=0$ this follows from the displayed factors, and at $a>0$ the binomial $\binom{X-a}n$ vanishes.

The first identity needed below is
\begin{align}
 2[a^2]_n=X^3\big([1]_n-4[a/X]_n-3\mathcal Z_{n-1}(X-1)\big).
 \label{tr:change}
\end{align}
Indeed the following equality follows upon clearing the denominator $X+l-a$ and expanding both sides.
\begin{align*}
 &-X^3+4a X^2+2a^2+3(X-a)(X-l)(X-a-l)J\\
 &\hspace{15mm}=\mathcal D_a(-5X+2a-2)+\mathcal D_l(2X-2a).
\end{align*}
The ratio $V(X-1;a,l)/V(X;a,l)$ is
$(X-a)(X-l)(X-a-l)J/X^3$. In taking the bracket of this ratio the extra terms $l=n$ vanish to second order. For $a<n$ the two binomials with lower entry $n$ vanish at $X=n$ and for $a=n$ the squared binomial does. This proves \eqref{tr:change}.

\begin{lemma}[Translation of the binomial sum]\label{tr:binom}
For every $n\ge1$ one has $\mathcal Z_n(n+z)=U_n(z)\bmod z^2$.
\end{lemma}
\begin{proof}
For $n=1$ direct substitution gives $3+6z$, equal to $Q(z)/(1+z)^3$ through degree one. Write $y=X$ and
\[
 \Phi=\frac{(y-a)(y-l)(y-a-l)}{y^3}J.
\]
This is the quotient $V(y-1;a,l)/V(y;a,l)$ above. For $n\ge2$ the same vanishing of the upper boundary gives
\[
 [P(y-1,a,l)\Phi]_n=[P(y-1,a,l)]_{n-1}
\]
for polynomial $P$, with the bracket on the right evaluated at the translated upper argument $y-1$. Apply \eqref{tr:change} there. It suffices for the recurrence to prove
\[
 [y^3-C(y,a)\Phi]_n=0,\qquad
 C(y,a)=Q(y-1)+9(y-1)^3-36a(y-1)^2-18a^2.
\]
The following certificate does so. Take
\begin{align*}
 f={}&-12a^2(y-l)-6ay(-4ly+7l+y^2-5y)\\
 &-6ly^2(4y-5)+y^3(5y-18),\\
 g={}&6a^2(-2l+5y-2)+6a(-4ly^2+7ly-2l+7y^3-12y^2+4y)\\
 &+6ly(4y^2-5y+2)-2y^2(13y^2-15y+6).
\end{align*}
Multiplication by $y+l-a$ and expansion gives
\[
 \mathcal D_a f+\mathcal D_l g=y^3(y^3-C(y,a)\Phi).
\]
Both brackets on the left vanish. By the translated identity,
\[
 [C(y,a)\Phi]_n=Q(y-1)\mathcal Z_{n-1}(y-1)
                  +27(y-1)^3\mathcal Z_{n-2}(y-2).
\]
The initial values and the recurrence prove the lemma.
\end{proof}

\subsection{Six coordinates and the cost of polynomial reduction}

Use the following column of six functions, with the last coordinate distinguished,
\begin{equation}\label{z3:vec}
 W_n(X)=\left(
 [1]_n,\ [J]_n,\ [a/X]_n,\ [l/X]_n,\ \mathcal Z_{n-1}(X-1),\
 [(l+(a-X)J)/X]_n
 \right)^{\mathsf t}.
\end{equation}
\begin{lemma}\label{z3:red}
Let $G=G_0+JG_1$ where $G_0,G_1\in\Zp[X,a,l]$ have total degree at most $d$, counting $J$ as degree zero. The bracket $[G]_n$ is a polynomial row in $X$ applied to $W_n(X)$ by a rule independent of $n$. The row has degree at most $2d+1$ and incurs a loss of at most $v_p((\max(0,d-1))!)$ digits, meaning that multiplication by this factorial makes the row integral.
\end{lemma}

\begin{proof}
Since $J(l-a)=X(1-J)$, the $J$ part can be reduced to a polynomial in $X,a$ without increasing the total degree or introducing denominators. Order the terms first by their degree in $a,l$, leaving $X$ in the coefficient ring. In this grading the highest part of $J l$ is $Ja$.

For a homogeneous monomial $R$ in $a,l$ of degree $t-2$, $t\ge2$, the leading parts of $\mathcal D_a R,\mathcal D_l R$ in degree $t$ are
\[
 al R-2a^2 J R(a,a),\qquad al R+a^2 J R(a,a).
\]
The difference eliminates $a^t J$ with a pivot $3$. Then the second expression eliminates every mixed monomial of degree $t$. All lower terms have total degree at most $t$, counting powers of $X$ as well.

To treat pure powers of degree $t$ use $(\mathcal D_a-\mathcal D_l)R$ with
\[
 R=(a-l)a^{t-2}\quad\text{or}\quad R=(l-a)l^{t-2}.
\]
The terms of degree $t+1$ vanish by the preceding formulas. After elimination of the mixed and $J$ terms of degree $t$, the coefficients of $a^t,l^t$ are respectively $(t-1,0)$ for the first choice and $(0,1-t)$ for the second when $t\ge3$. To verify the coefficients, note that the pure terms can be read on the axes. On $l=0$ substitute $K=a/(a-X)$. The expression is
\[
 a(a-X)R(a+1,0)-a^2 R(a,0)-X(X-a)R(a,1).
\]
The degree-$t$ contributions with a factor $X$ cancel. The ordinary shift in the first term contributes $(t-1)$ times the leading coefficient of $R(a,0)$. The discarded $J$ terms evaluated on this axis have degree at most $t-1$ at infinity. On $a=0$ substitute $K=l/(X+l)$. The expression is
\[
 X(X-l)K R(1,l)-(X-l)^2 R(0,l+1)+l^2 K R(0,l).
\]
Again the terms involving $X$ cancel in degree $t$, and the shift contributes the negative of $(t-1)$ times the leading coefficient of $R(0,l)$. For $t=2$ the choice $R=a-l$ gives the pair $(1,1)$, so we keep $a^2$ and eliminate $l^2$.

In the pure-power operation the total degree can increase by at most one, since the chosen $R$ has degree $t-1$. The terms left over after eliminating its other terms of degree $t$ all have smaller degree in $a,l$. Thus along any path the total degree increases at most $d$ times and one divides at most once by each integer $t-1$ with $2\le t\le d$. Divisions by three are harmless. This gives the bound $2d$ and the claimed factorial before the final change of basis.

The six remaining monomials are $1,J,a,l,aJ,a^2$. The first five have immediate expressions in \eqref{z3:vec}, using $aJ=X((l+(a-X)J)/X)+XJ-l$. For the last one use
\eqref{tr:change}. The replacement of $a^2$ by a row of degree three costs at most one further degree.
\end{proof}

The sixth entry is
\begin{equation}\label{z3:hidden}
 W_{n,6}(X)=(-1)^{n-1}(X-n)/n.
\end{equation}
The hidden coordinate is also a consequence of the telescoping relations, but needs a boundary calculation before summing over $a$. In fact
\[
 \mathcal D_l 1=-(X-a)(l+(a-X)J).
\]
For each fixed $a<n$ the $l$-sum of the left side vanishes through first order as before, and $X-a$ is invertible in the rational jet ring. At $a=n$ only $l=n$ is allowed. There $J=1$, and
\[
 V(X;n,n)=\binom Xn^3\binom{X-n}n
             \equiv (-1)^{n-1}(X-n)/n\pmod{(X-n)^2}.
\]
The extra multiplier $(2n-X)/X$ equals one at $X=n$. This proves \eqref{z3:hidden}, and explains the need for one more coordinate in the logarithmic test.

Let $S_p=\{1,2,3,4,5\}$ except at $p=43$, where five is replaced by six. For a fixed positive integer $m$ put $b=\lfloor\log_p m\rfloor$ and $Z=m+p^bT$. Use $T^2=0$ in the following observation argument, where $T$ is a scalar variable independent of the transfer matrix.
\begin{lemma}\label{z3:frame}
The entries of $W_{p^h m}(p^h Z)$ lie in $\Zp[T]/(T^2)$ for all $h\ge0$. For every $h$ the matrix with rows indexed by $m\in S_p$ consisting of the first five scalar entries of $W_{p^h m}(p^h m)$ has determinant a unit. Appending the sixth scalar entry to these rows and adjoining the row
\[
 [T]\,W_{p^h}(p^h(1+T))^{\mathsf t}
\]
gives an invertible six by six matrix over $\Zp$. In particular the column \eqref{z3:vec}, as $n$ varies through all sufficiently large positive integers, has no nonzero annihilating row of restricted series in $X$ over $\Q_p$.
\end{lemma}
\begin{proof}
In $VJ$ replace the rising binomial by $\binom{X+l-a-1}{l-a}$. For $a/X$ or $l/X$ absorb the quotient in one binomial by $(j/X)\binom Xj=\binom{X-1}{j-1}$ at $j>0$, with zero at $j=0$. The sixth coordinate can also be treated by \eqref{z3:hidden}. For all remaining binomials the lower index is at most $p^h m$ and the upper entry is an integer plus $p^{h+b}T$. Vandermonde and
$\binom{p^{h+b}T}{j}=(-1)^{j-1}p^{h+b}T/j\bmod T^2$
for $j\ge1$ give integrality since $j<p^{h+b+1}$. This includes the shifted fifth coordinate.

At scalar indices $pn$ the first four entries reduce modulo $p$ to their values at $n$. In the first two entries one needs $p\mid a,l$ by Lucas applied to $\binom{pn}a\binom{pn}l$. In the third entry the same two factors remain after absorption. In the fourth the squared factor forces $p\mid a$, then $\binom{pn-a}l$ forces $p\mid l$ on the nonzero support. Terms with $a>pn$ are absent. After division of both indices by $p$, Lucas gives the original summand, including the minus-one shifts in the absorbed factors.

The upper recurrence modulo $p$ implies
$A(pu+j)\equiv A(pu)A(j)$ for $0\le j<p$ by induction, as the backward term at $j=1$ vanishes. Also $A(pu)\equiv A(u)$ by the first entry. Hence the fifth coordinate at $pn$ equals $A(p-1)A(n-1)$ modulo $p$. To evaluate this multiplier use the rising binomial in $V(p-1;a,l)$. It vanishes modulo $p$ whenever $l>a$ by Lucas. On the diagonal $a=l$ the summand reduces to $\binom{2a}{a}$ by $\binom{p-1-a}{a}\equiv(-1)^a\binom{2a}{a}$. The terms above $(p-1)/2$ vanish. Hence
\[
 A(p-1)\equiv\sum_{a=0}^{(p-1)/2}(-4)^a\binom{(p-1)/2}{a}
 \equiv(-3)^{(p-1)/2}\equiv\chi\bmod p
\]
by Euler's criterion and quadratic reciprocity.

At $h=0$ the first six choices of $m$ give the following scalar rows by direct substitution.
\[
 \begin{array}{r|rrrrr}
 m & [1]&[J]&[a/X]&[l/X]&A(m-1)\\\hline
 1&3&2&0&2&1\\
 2&27&20&4&16&3\\
 3&309&227&54&182&27\\
 4&4059&2980&756&2376&309\\
 5&57753&42377&11100&33702&4059\\
 6&866349&635447&169690&504556&57753
 \end{array}
\]
Using rows $1,2,3,4,5$ gives determinant $3096=72\cdot43$. Replacing the last by row six gives $97200$, a unit at $43$. At height $h$ the determinant changes modulo $p$ only by the factor $A(p-1)^h$. This proves the five-row assertion. The last column of the enlarged matrix is zero in the first five rows and equals one in the last by \eqref{z3:hidden}. This gives the claimed inverse over $\Zp$.

For independence, if a nonzero restricted row annihilates all sufficiently large positive-index jets, divide it by the common power of $X$ at zero. This does not affect the identities, since $X$ is invertible in each of those rational jet rings. Write the new row as $b_0+Xb(X)$ with $b_0\ne0$. Its evaluations differ from $b_0$ by $O(p^h)$ in both coefficients of the scaled jets, with a fixed loss depending only on the norm of $b$. Pairing with the five scalar rows and the derivative row and using the bounded inverse forces $b_0$ to vanish. This contradiction proves independence.
\end{proof}

Consequently the polynomial rule of Lemma~\ref{z3:red} annihilates all multiples by ordinary polynomials of $(l-a)J-X(1-J)$ and all displayed differences, even before passage to numerical brackets. The same is true before the final basis change, which is invertible over $\Q_p(X)$. In particular its specialization on the six retained monomials at $X=0$ is legitimate, with $J$ still a formal symbol.

\subsection{The single digit step before reduction}

We give explicit details because a polynomial reduction of an infinite series can otherwise lose an unbounded number of digits. For an indeterminate $B$ define
\[
 H_i=\sum_{u=1}^{p-1}u^{-i},\qquad
 g(B)=\sum_{i\ge1}\frac{(-1)^{i-1}p^iH_i}{i}
               \sum_{j=0}^{B-1} j^i ,
\]
where the innermost sum is the power sum polynomial. For nonnegative integral $B$, $\exp g(B)$ is the product of the factors $1+pj/u$ over those $j,u$. Let
\begin{align*}
 \mathcal L={}&2g(X)+g(X+l-a)-2g(a)-2g(l)\\
 &-g(X-a)-g(X-l)-g(X-a-l)-g(l-a),\\
 M={}&2Xa(X-a)+Xl(X-l)+(X-a)l(X-a-l)+X(l-a)(X+l-a).
\end{align*}

Here $M$ is a cubic polynomial, distinguished from the matrix products $M_n$ by its lack of subscript. For use below write
\[
 L_0(d)=d-v_p(d!),\qquad
 \lambda=\mathfrak l_p=\lim_{h\to\infty}
 \frac1{2p^h}\sum_{\substack{1\le u<p^h\\ p\nmid u}}u^{-2}.
\]

\begin{lemma}[Precision in a factorial block]\label{z3:precision}
The power series $g$ is restricted and odd. The limit defining $\lambda$ exists in $\Zp$. The logarithm $\mathcal L$ starts with $-p^3\lambda M$ in degree three. In total degree $d$, each coefficient of $\mathcal L$ and each coefficient of $\exp\mathcal L$ has valuation at least $L_0(d)$.
\end{lemma}
\begin{proof}
The expansion of $j^i$ in falling factorials has integral coefficients. Summing a falling factorial of degree $k$ gives the falling factorial of degree $k+1$ divided by $k+1$. Hence the $i$-th summand in the definition of $g$ has valuation at least $i-v_p(i)-\lfloor\log_p(i+1)\rfloor$, tending to infinity. The increment
\[
 g(B+1)-g(B)=\log\prod_{u=1}^{p-1}(1+pB/u)
\]
is invariant under $B\mapsto-1-B$ by the substitution $u\mapsto p-u$. Thus $-g(-B)$ has the same increment and the same value at zero. Equality follows on the nonnegative integers and then on the disc.

For an integer $h\ge1$ cancellation of the blocks gives
\[
 g(B+h)-g(B)-g(h)=
 \sum_{\substack{1\le u\le ph\\p\nmid u}}\log(1+pB/u).
\]
Taking the quadratic coefficient yields $\sum_{p\nmid u,\ 1\le u\le ph}u^{-2}=-g''(h)/p^2$, since $g''(0)=0$. Divide by $2ph$ and let $h$ tend to zero through powers of $p$. This proves existence with $[B^3]g=-p^3\lambda/3$. The linear terms cancel in $\mathcal L$, and inserting the cubes gives $3M$ as the signed sum of cubes.

For the valuation bound let $\beta_j$ be the Bernoulli numbers with $\beta_1=-1/2$. For odd $d\ge3$, Faulhaber's formula gives
\[
 [B^d]g=\frac1d\sum_{i\ge d-1}\frac{(-1)^{i-1}p^i H_i}i
                      \binom{i}{d-1}\beta_{i+1-d}.
\]
Use $\binom{i}{d-1}/i=\binom{i-1}{d-2}/(d-1)$ and $v_p(\beta_j)\ge-1$ by von Staudt--Clausen. For $i\ge d$ the resulting bound is $d-v_p(d(d-1))\ge L_0(d)$, since $\beta_1$ is integral. For $i=d-1$ the same conclusion with $L_0(d)$ follows if $v_p(H_{d-1})+v_p((d-2)!)\ge1$. This holds for $d<p$ by summation in $\mathbb F_p^\times$ and for $d\ge p+2$ by the factorial. This also proves the asserted integrality of $\lambda$ by taking $d=3$. In the exceptional degree $d=p$ the estimate for $g$ can lose one digit. However, the signed sum of $p$-th powers of the linear forms in $\mathcal L$ vanishes modulo $p$ by the linear cancellation. This restores the required digit.

Write $\mathcal L_d$ for the homogeneous component. In the expansion of the exponential in degree $N$, a typical product $\prod_d\mathcal L_d^{j_d}/j_d!$ with $\sum d j_d=N$ has the required bound because
\[
 \frac{N!}{\prod_d(d!)^{j_d}j_d!}
\]
is the number of partitions of $N$ distinct objects into $j_d$ unordered blocks of size $d$ for every $d$. In particular the exponential is restricted, as $L_0(N)\ge(p-2)N/(p-1)$.
\end{proof}

For $0\le i,j<p$ define
\begin{align*}
 R_{ij}={}&
 \frac{\prod_{s=0}^{i-1}(p(X-a)-s)
 \prod_{s=0}^{j-1}(p(X-l)-s)
 \prod_{s=0}^{i+j-1}(p(X-a-l)-s)}
 {\prod_{s=1}^{i}(pa+s)^2\prod_{s=1}^{j}(pl+s)^2}
 \mathcal B_{j-i},\\
 \mathcal B_d={}&
 \begin{cases}
 \displaystyle\prod_{s=1}^{d}\frac{p(X+l-a)+s}{p(l-a)+s},&d\ge0,\\[6pt]
 \displaystyle K\prod_{s=1}^{-d-1}
   \frac{p(l-a)-s}{p(X+l-a)-s},&d<0 .
 \end{cases}
\end{align*}
The aligned quotient is $\exp\mathcal L$. The remaining shifts are precisely the displayed finite products. Indeed, first use factorials at integral $X$ sufficiently large, writing each factorial with argument $pB$ as $p^B B!((p-1)!)^B\exp g(B)$. The powers outside $B!$ and the exponential cancel in the ratio. Moving from $pa,pl$ to $pa+i,pl+j$ then gives $R_{ij}$ by ordinary factorial quotients. For fixed $a,l$ these identities extend to the unit disc by cancellation and continuity, or by polynomial identity for the rational factors followed by uniqueness of restricted series. Only variables near $X=n\ge1$ enter when a rational pole is possible. Thus
\begin{equation}\label{z3:step}
 \mathcal Z_{pn}(pX)-\mathcal Z_n(X)
    =[\exp(\mathcal L)\textstyle\sum_{i,j}R_{ij}-1]_n .
\end{equation}
To check the domain, if $a=l$ and $i>j$ the factor $K$ kills the term. When $l=n$ and $j>0$, the numerator contains $p(X-l)$ and $p(X-a-l)$. At $a=0$ this supplies two zeros, while at $a>0$ the second zero comes from $V$. The terms $a=n,i>0,j=0$ have already been excluded by $K$. These are the only added boundary terms.

In the negative case of $\mathcal B_d$ the displayed factor $K=(l-a)/(X+l-a)$ records the passage through a multiple of $p$. The formula also sets the excluded terms with $a=l$, $d<0$ equal to zero before summing. In particular, with $J$ still a formal symbol of degree zero, the homogeneous coefficients of $R_{ij}$ have valuation at least their degree. The same bound $L_0(d)$ as in Lemma~\ref{z3:precision} therefore holds for
\[
 \mathcal P=\exp(\mathcal L)\sum_{0\le i,j<p}R_{ij}
\]
by integrality of the binomial coefficients.

\subsection{Removal of the apparent pole}

The first entry of $X_{pn}(pz)$ is $[\mathcal P]_n$. For the second, \eqref{tr:change} at $pn$ gives the multiplier
\begin{equation}\label{tr:digit5}
 \mathcal P^-=\frac{\exp\mathcal L}{3}
 \sum_{0\le i,j<p}R_{ij}
 \left(1-\frac{4(pa+i)}{pX}-\frac{2(pa+i)^2}{(pX)^3}\right).
\end{equation}
The extension of the domain in \eqref{z3:step} is harmless for this multiplier since $X$ is invertible in the rational jet ring for $n\ge1$.

Apply Lemma~\ref{z3:red} degree by degree to $\mathcal P$. The valuation after reduction in degree $d$ is at least
\[
 L_0(d)-v_p((\max(0,d-1))!)\ge d-\frac{2d}{p-1}\ge d/2,
\]
so the sum is a restricted row. The same conclusion holds for $(pX)^3\mathcal P^-$ over $\Q_p$. Indeed the extra polynomial after clearing denominators has degree at most three and integral coefficients, and replacing $d$ by $d+3$ in the factorial loss still leaves a bound tending linearly to infinity. The reductions compute the brackets in the first-jet rings because evaluation of a restricted series and of its first derivative is continuous there.

Let $b(X)$ denote the reduced row for $X^3\mathcal P^-$. Suppose it is nonzero of vanishing order $k<3$ at zero. The restricted row $b(X)/X^k$ has a nonzero constant term. Paired with $W_{p^h m}(p^h Z)$ as in Lemma~\ref{z3:frame}, it gives
\[
 (p^h Z)^{3-k}\mathcal Z_{p^{h+1}m-1}(p^{h+1}Z-1),
\]
whose scalar and linear coefficients tend to zero by that lemma. Using the same matrix of six rows as in its proof forces the constant term to vanish, a contradiction. Hence the second row also has no pole at zero.

In the next two subsections put $y=X=n+z$, $Z_n=\mathcal Z_n(y)$ and $Z_{n-1}=\mathcal Z_{n-1}(y-1)$. Set $R_n=[a/y]_n$, $S_n=[l/y]_n$ and $H_n=W_{n,6}(y)$. For later use the two scalar columns at $n=p^h,2p^h$ satisfy
\begin{equation}\label{tr:seed}
 (X_{p^h}(0),X_{2p^h}(0))\equiv
 \begin{pmatrix}3&27\\ \chi^h&3\chi^h\end{pmatrix}\pmod p
\end{equation}
by the proof of Lemma~\ref{z3:frame}. The determinant $-18\chi^h$ is a unit. As in the independence proof for $W_n$, no nonzero restricted row annihilates all positive-index scalar columns $X_n(0)$. This proves the uniqueness assertion of Theorem~\ref{tr:main}.

\subsection{An evaluation and two short certificates}

An evaluation on the numerator of $J$ removes one coordinate exactly. For $P+JQ'$ with polynomial arguments define
\[
 \mathcal E(P+JQ')=Q'(y,y,0)
\]
in the order $(y,a,l)$. This is compatible with $(l-a)J=y(1-J)$. It vanishes on both differences above, by the factor $y-a$ in the first and $l^2$ in the second. It vanishes on the representatives of $Z_n,R_n,S_n,Z_{n-1},H_n$, by \eqref{tr:change} and $a-y=0$ at the test point. Its value on $J$ is one. Thus it reads out exactly the second coefficient of the reduced row, after clearing powers of $y$.

For the digit multipliers of the two rows under consideration the only occurrence of $J$ is in $K$ when $i>j$. Each such term has a factor $p(y-a)$ because $i>0$. The remaining factors are polynomials or ordinary series obtained by expanding unit denominators. The aligned logarithm contains no $J$. This proves, term by term before reduction, that the second coordinate vanishes identically in both rows. This step would fail for the multiplier of the upper $[J]$ coordinate.

To see how the other coordinates move, set
\[
 \Phi=\frac{(y-a)(y-l)(y-a-l)}{y^3}J.
\]
This is the weight quotient for $y-1$ over $y$. In sums with polynomial multipliers it sends the bracket at $n$ to the translated bracket at $n-1$ in the first-jet ring when $n\ge2$. The extra line $l=n$ disappears through degree one, as both binomials with lower entry $n$ vanish for $a<n$ and the squared binomial vanishes for $a=n$.

The two identities we need are
\begin{align}
 [a(1-\Phi)]_n&=(2/3-3y/2)Z_{n-1}+(5y/18)Z_n,\label{tr:ra}\\
 [l(1+\Phi)]_n&=(y-2/3)Z_{n-1}+(5y/9)Z_n.\label{tr:rl}
\end{align}
Here is a direct verification. Subtract the indicated right side from each left side inside brackets using $Z_{n-1}=[\Phi]_n$, and multiply by $y^3$. The resulting rational expression is $\mathcal D_a f+\mathcal D_l g$ for the following two pairs, in order.
\begin{align*}
 f_1&=-(12al-12ay-12ly+25y^2)/18,&
 g_1&=(6al-15ay-6ly+11y^2)/9,\\
 f_2&=(6al-6ay-15ly+11y^2)/9,&
 g_2&=-2(3al-3ay-3ly+7y^2)/9.
\end{align*}
These are polynomial identities after multiplication by $y+l-a$.

\subsection{Eliminating the remaining coordinates}

Permute the remaining five entries into a column $Y_n=(X_n^{\mathsf t},R_n,S_n,H_n)^{\mathsf t}$.
Equations \eqref{tr:ra} and \eqref{tr:rl} with $n$ replaced by $n+1$ give
\[
 Y_{n+1}=M(y)Y_n,\qquad
 M(y)=\begin{pmatrix} L(y)&0\\ C(y)&\frac{y}{y+1}\operatorname{diag}(1,-1,-1)\end{pmatrix}.
\]
Indeed the new $R$ is
$\frac y{y+1}R_n+(\frac2{3(y+1)}-\frac32)Z_n+\frac5{18}Z_{n+1}$
and the new $S$ is
$-\frac y{y+1}S_n+(1-\frac2{3(y+1)})Z_n+\frac59 Z_{n+1}$.
The last rule is $H_{n+1}=-yH_n/(y+1)$ by \eqref{z3:hidden}.
Write $X_{pn}(pz)=B(y)Y_n$ in first jets. Advancing the input by one and the output by $p$ gives
\[
 B(y+1)M(y)=L_p(y)B(y).
\]
It is an identity of meromorphic matrices by independence after clearing denominators. Let $Y(y)$ now denote any one of the last three columns of $B$. With $\epsilon=1,-1,-1$ respectively,
\[
 V(y)=Y(y)/y,\qquad V(y+1)=\epsilon L_p(y)V(y).
\]
The only possible pole of $V$ is a simple one at zero. The second column of $L_p(y)$ vanishes there to order at least three and its first column at zero is $X_p(0)\ne0$. Hence the first entry of $V$ is regular at zero. Writing $d$ for its value gives $V(n)=d\epsilon^n X_{pn}(0)$ for every positive integer $n$, first at one and then by induction. The right side is bounded along $n=p^t$, so the possible pole in the second entry is removable as well. If $d\ne0$, the directions of $V(p^{2t})$ and $V(2p^{2t})$ would have distinct reductions, by \eqref{tr:seed} at height $2t+1$. Both limits would have norm $|d|_p$ and equal $V(0)$. This is impossible. Hence $d=0$, and vanishing on the positive integers forces $V=0$.

Thus the first two columns give a restricted matrix $T$ satisfying \eqref{tr:shift} and the required column identities. We first establish the orders at zero over $\Q_p$, postponing the coefficient norms.

\subsection{The initial matrix and reflection}

The fifth coordinate in the original order can arise only from $a^2$ in \eqref{tr:change}. This gives $T_{12}=O(y^3)$. To see the order of $T_{11}-1$, apply to the first multiplier before reduction the functional with values in $\Q_p[y]/(y^3)$ defined by
\[
 \Psi(P+JQ')=
 \left.(1+\tfrac y3(\partial_a+\partial_l))(P+Q')\right|_{a=l=0}.
\]
It kills every polynomial multiple of $(l-a)J-y(1-J)$, and every $\mathcal D_a R$ because $\Psi$ kills $K$ times a polynomial and terms divisible by $a^2$. For $\mathcal D_l R$ the only contributions through degree two in $y$ are $y^2 R(y,0,1)$ and $-y^2 R(y,0,1)$ from $(y-l)(y-a-l)R(y,a,l+1)$. Thus $\Psi$ factors through the reduction. Its values on $1,J,a,l,aJ,a^2$ are those obtained by pairing their rows in the final basis with
\[
 (1,1,1/3,1/3,0,-1/3)^{\mathsf t}
\]
modulo $y^3$, by \eqref{tr:change}. The output on the reduced multiplier is therefore $T_{11}\bmod y^3$.

Homogeneous terms of degree at least three have zero image. The aligned term $R_{00}$ equals one. For positive $i,j$ the three products in the numerator of $R_{ij}$ each supply a linear factor. The only possible further contributions are
\[
 \frac{p^2}{j^2}(y-l)(y-a-l)\quad(i=0,\ j>0),\qquad
 \frac{p^2}{i^2}(y-a)(y-a-l)K\quad(i>0,\ j=0).
\]
Both have zero image. This proves $T_{11}=1+O(y^3)$.

The bottom row of $L_p$ is regular at $-1$, as it omits the last factor $L(py+p-1)$. Multiplying \eqref{tr:shift} by $(y+1)^3$ and substituting $y=-1$ now gives $T_{21}(0)=0$, using the nonzero upper right entry $c$ of the cleared $L$ there. Write $T(0)=\operatorname{diag}(1,\rho)$. Along $n=p^h$, the lower component of the scalar column identity and \eqref{tr:seed} give $\rho\equiv\chi\bmod p$, since that component of the input is a unit. In particular $\rho$ is a unit.
Since
\[
 \det L_p(y)=c^p\left(\frac y{y+1}\right)^3,\qquad
 \det L(y)=c\left(\frac y{y+1}\right)^3,
\]
the restricted function $\det T/a_c$ has period one and equals $\rho$ by iteration and continuity. Direct multiplication gives
\[
 J_cL(-1-y)J_c^{-1}=cL(y)^{-1},\qquad
 J_cL_p(-1-y)J_c^{-1}=c^p L_p(y)^{-1}.
\]
In the second equality the order of the $p$ inverted factors is reversed. Applying these identities to the shift at $-1-y$ shows that
\[
 \widehat T(y)=\rho^{-1}a_c(y)J_cT(-y)J_c^{-1}
\]
satisfies the same shift. At zero it equals $\operatorname{diag}(1,\rho^{-1})$. Hence it sends $X_0(0)$ to itself, and induction gives $\widehat T(n)X_n(0)=X_{pn}(0)$ for every $n\ge1$. Uniqueness yields $\widehat T=T$ and $\rho^2=1$. As $\rho\equiv\chi\bmod p$, this proves \eqref{tr:det} and the form \eqref{tr:form} over $\Q_p$.

\subsection{The two regular critical points}

Use $t=py,\ u=a/y,\ v=l/y,\ \tau=1/y=p/t$. In this section valuations are written $\vp$ when the second coordinate $v$ is present.
Set $K=(v-u)/(1+v-u)$. In the order $(u,v)$ define
\begin{align*}
 M_1&=u^2,& N_1&=(1-u)(1-u-v)K,\\
 M_2&=v^2 K,& N_2&=(1-v)(1-u-v).
\end{align*}
Write $\mathbf X=(u,v)$. The operators of Section~\ref{tr:sec} divided by $y^2$ become
$N_j P(\mathbf X+\tau e_j)-M_j P(\mathbf X)$.
The system $N_j=M_j$ has the following two regular solutions
\[
 x_\pm=((1-v_\pm)/2,v_\pm),\qquad v_\pm=\pm\sqrt3/3 .
\]
All calculations can be made in the integer ring $\mathcal O$ of the unramified extension containing these points, using both embeddings in the split case. The linear forms and weights of the factorial quotient are
\[
\begin{array}{c|rrrrrrrr}
 \lambda_i&1&1+v-u&u&v&1-u&1-v&1-u-v&v-u\\
 d_i&2&1&-2&-2&-1&-1&-1&-1 .
\end{array}
\]
Their weighted sum is zero. All values are units at both points. For example $1-u-v=u$ there, and $v-u=(3v-1)/2$ has norm $-1/2$. The matrix of derivatives of $\log(N_j/M_j)$ at $x_+$ is
\[
 \begin{pmatrix}
 -14-2\sqrt3&-1-\sqrt3\\
 -1-\sqrt3&(-13-7\sqrt3)/2
 \end{pmatrix}
\]
and that at $x_-$ is its conjugate. The determinant $108+60\sqrt3$ has norm $864$, a unit. Direct substitution verifies $N_j/M_j=1$ there.

Write $\lambda_i=a_i+b_i\cdot\mathbf X$. The two products $\prod_i\lambda_i^{d_i b_{ij}}$ are precisely $N_j/M_j$, hence both equal one at the selected points. The additional products
\begin{equation}\label{tri:rho}
 \rho_\pm=\prod_i\lambda_i(x_\pm)^{d_i a_i}
 =\left.\frac{1+v-u}{(1-u)(1-v)(1-u-v)}\right|_{x_\pm}
 =9\pm6\sqrt3
\end{equation}
are units, with $\rho_+\rho_-=-27$.
For an integer $m$ put $(z)_{m,\tau}=\prod_{s=1}^m(z+s\tau)$ if $m\ge0$ and $(z)_{m,\tau}=1/(z+m\tau)_{-m,\tau}$ otherwise. The full factorial ratios are
\[
 \prod_i (\lambda_i)_{b_{ij},\tau}^{d_i}=
 \frac{N_j(\mathbf X)}{M_j(\mathbf X+\tau e_j)} .
\]
In direction one the left side is
\[
 \frac{(1-u)(1-u-v)(v-u)}{(u+\tau)^2(1+v-u)}.
\]
In direction two it is
\[
 \frac{(1-v)(1-u-v)(1+v-u+\tau)}{(v+\tau)^2(v-u+\tau)}.
\]
These are exactly $N_j(\mathbf X)/M_j(\mathbf X+\tau e_j)$. This computation is needed for the two coupled shifts.

\subsection{A local quotient over the integral ring}

We give a separate integral argument valid also at five. At either point $x$ use the complete local series ring $\mathcal A=\mathcal O[[\mathbf X-x,\tau]]$. Define
\[
 R_j=\frac{N_j(\mathbf X)}{M_j(\mathbf X+\tau e_j)},\qquad
 \mathcal V_j f=R_j(\mathbf X) f(\mathbf X+\tau e_j)-f(\mathbf X).
\]
The operators commute by the factorial ratios. In detail, applying two successive shifts to any one factor in the full factorial ratios multiplies the rising products into the rising product for the sum of the two increments, including negative increments. Thus the result is independent of their order. Moreover $\mathcal V_j(M_j P)$ is the original scaled difference.

There is a unique $\mathcal O[[\tau]]$-linear functional $E_x$ on this ring which kills both images and takes $1$ to $1$. Here is a proof giving the needed norm. At $\tau=0$ the two operators are multiplication by $f_j=R_j(\mathbf X,0)-1$. These are local coordinates over $\mathcal O$ by the computed Jacobian. Indeed their formal inverse is obtained recursively by homogeneous degree, using the inverse of the linear part. A series therefore has a decomposition into its constant plus a sum of multiples of $f_1,f_2$. Lift these multiples with the two operators, subtract and divide the remainder by $\tau$. Iteration constructs a decomposition
\[
 P=C(\tau)+\mathcal V_1 P_1+\mathcal V_2 P_2 .
\]
To prove uniqueness of $C$, suppose the right side is zero. Reduce modulo $\tau$. The constant vanishes and the syzygy of the two parameters is $(f_2 h,-f_1 h)$ for some $h$, by comparing coefficients in these coordinates. Subtract $(\mathcal V_2 h,-\mathcal V_1 h)$ from $(P_1,P_2)$. Commutation leaves their sum of images unchanged. Now divide by $\tau$ and repeat. This gives $C=0$ and proves the assertion. The functional is the constant projection of the quotient as a module, with
\[
 E_x(P)\in\mathcal O[[\tau]],\qquad E_x(P)\bmod\tau=P(x,0).
\]
In particular it is bounded by one on integral inputs at each $|\tau|_p<1$.

\subsection{Gluing the scalar digit row}

Let $S(t,\mathbf X)$ denote the first digit multiplier $\mathcal P$ of \eqref{z3:step} with $py=t$, $pa=tu$ and $pl=tv$. Explicitly
\begin{align*}
 S&=\exp\left(\sum_i d_i \widetilde g(t\lambda_i(\mathbf X))\right)U(t,\mathbf X),\\
 U&=\sum_{0\le i,j<p}
 \frac{\prod_{k=0}^{i-1}(t(1-u)-k)
 \prod_{k=0}^{j-1}(t(1-v)-k)
 \prod_{k=0}^{i+j-1}(t(1-u-v)-k)}
 {\prod_{k=1}^{i}(tu+k)^2\prod_{k=1}^j(tv+k)^2}
 \mathcal B_{j-i},\\
 \mathcal B_h&=\begin{cases}
 \prod_{k=1}^h (t(1+v-u)+k)/(t(v-u)+k),&h\ge0,\\
 K\prod_{k=1}^{-h-1}(t(v-u)-k)/(t(1+v-u)-k),&h<0 .
 \end{cases}
\end{align*}
Here $\widetilde g(z)=g(z/p)-g'(0)z/p$ as a formal series, with the linear term removed by balance. The factor $U$ is integral at each point in $\mathcal O[[t,\mathbf X-x]]$, with constant coefficient in $t$ equal to one.

Write $S=\sum_{d\ge0} S_d(\mathbf X)y^d$ before substituting $\tau=1/y$. Then $\vp(S_d)\ge L_0(d)$ in the local coefficient norm by Lemma~\ref{z3:precision} and the bound immediately after \eqref{z3:step}. Indeed $K$ is an integral local series of degree zero in the scale. Consequently
\[
 \sum_{d\ge0} y^d E_x(S_d)(1/y)
\]
converges in Laurent coefficient norm for $1<|y|_p<R_0$, $R_0=p^{(p-2)/(p-1)}$.

On a nonempty inner subannulus these two evaluated series equal
\begin{equation}\label{tri:reconstruct}
 T_{11}(y)+T_{12}(y)
 E_x\left(\tfrac13(1-4u-2\tau u^2)\right)(1/y).
\end{equation}
Indeed apply the polynomial reduction to each homogeneous term. The difference operators are killed by $E_x$, $J$ expands at a unit denominator, and \eqref{tr:change} gives exactly the representative used in \eqref{tri:reconstruct}. Prior to exact projection the other representatives are $J,u,v,v+(u-1)J$ and are also integral near either selected point. Their coefficients sum to zero by the elimination of the four coordinates above. For convergence before applying the projection one may take $1<|y|_p<p^{1/10}$. The original homogeneous norms are at least $L_0(d)$ also on the polynomial coefficients before local expansion, with $K=1-J$ retained. Reduction loses at most $\vp((d-1)!)$ for $d\ge1$ and gives degree at most $2d+1$. The net order on that annulus grows at least as $d/2-(2d+1)/10$. Equality therefore follows by taking finite partial sums and passing to the limit. No convergence of the unreduced telescopers at the outer boundary has been presumed.

At $\tau=0$ the two rows of the reconstruction matrix are $(1,1/\rho_\pm)$, since $(1-4u_\pm)/3=1/\rho_\pm$. Its determinant is a unit, so its inverse has coefficients in $\mathcal O[[\tau]]$. Reconstruct the two entries by this inverse over the entire annulus. Uniqueness of Laurent coefficients on the inner overlap eliminates negative powers and identifies the positive powers with the original Taylor coefficients. A degree $n$ coefficient can arise only from $d\ge n$, which gives $B_p(n)$. The relation \eqref{tr:form}, integrality of $c^{-1}$ and
$\vp([y^n]a_c^{\pm1})\ge L_0(n)$ give the same bound for all entries of $T,T^{-1}$. Here $B_p(j)+B_p(k)\ge B_p(j+k)$ follows by minimizing and using the integral binomial coefficient.

Since $B_p(3)\ge3$ and $B_p(n)$ is nondecreasing and tends to infinity, the top row divided as in \eqref{tr:form} gives integral restricted $A_*,B_*$. The lower estimate for $B_p(n)$ in \eqref{tri:rad} follows from $v_p(j!)\le j/(p-1)$. This completes the proof of Theorem~\ref{tr:main}. \hfill$\square$

\subsection{All offsets and an exact identity for the difference}

For $M_n(z)=L(z+n-1)\cdots L(z)$ with $M_0=I$, iteration gives
\begin{equation}\label{tr:all}
 M_{pn+j}(pz)=M_j(p(n+z))T(n+z)M_n(z)T(z)^{-1}
       \qquad(n\ge0,\ 0\le j<p).
\end{equation}
These are identities in meromorphic matrices, valid beyond the original first jets. They imply $M_m(t)\in\operatorname{Mat}_2(\Zp[[X]])$ for
$t=p^{\lfloor\log_p m\rfloor}X$ and $m\ge1$. Indeed $m<p$ uses unit denominators. The general step divides the argument by $p$ on the right of \eqref{tr:all}, with the remaining short product still having unit denominators. Integral restricted series can be substituted at any of these integral arguments, including their constant terms.

Let $q=p^r$, $P=p^{r-1}$, $N=Pm$, $t=p^{\lfloor\log_p m\rfloor}X$ and $Z=m+t$ with $m,r\ge1$. Put $M=M_N(Pt)$ and
\[
 \rho(W)=\big(A_*(W),B_*(W)\big),\qquad
 \kappa(W)=\binom{-A_*(-W)}{B_*(-W)/c}.
\]
Writing $e=(1,0)^{\mathsf t}$, one obtains the exact identity
\begin{align}
 \frac{U_{qm}(qt)-U_N(Pt)}{q^3}
  &=Z^3\rho(PZ)Me+t^3 e^{\mathsf t}M\kappa(Pt)
       +q^3 Z^3 t^3\rho(PZ)M\kappa(Pt).\label{tr:exact}
\end{align}
This follows by taking the first row of $T(PZ)$ and first column of $T(Pt)^{-1}$.
The determinant equation implies
\begin{equation}\label{tr:odd}
 A_*(y)-A_*(-y)=(py)^3\big(A_*(y)A_*(-y)-B_*(y)B_*(-y)/c\big).
\end{equation}
In particular $A_*'(0)=0$.

More generally the determinant determines every odd coefficient of $A_*$ once its even coefficients and $B_*$ are known. Write $E(y)=(A_*(y)+A_*(-y))/2$ and $O(y)=(A_*(y)-A_*(-y))/2$. Then
\begin{equation}\label{tr:parity}
 1+(py)^3 O(y)=
 \left(1+(py)^6\big(E(y)^2-B_*(y)B_*(-y)/c\big)\right)^{1/2}.
\end{equation}
Indeed \eqref{tr:odd} gives the square of this identity, and the square root with constant term one converges in the integral restricted ring by the binomial expansion. This determines the even powers in $T_{11}$ from its odd powers and the second entry of the same row.

The edge function $B_*$ is nonzero as an analytic function for every $p\ge5$. If it vanished identically, $T$ would be diagonal by reflection. Then \eqref{tr:shift} would force $(L_p)_{22}=0$. In fact
\[
 (L_p(y))_{22}=-c(py)^3(1+py)^{-3} U_{p-2}(1+py).
\]
This follows by first applying $L(py)$ to the second basis vector and then taking the second component after the remaining $p-1$ steps. The factor $U_{p-2}$ is nonzero since $U_{p-2}(1)>0$ by the recurrence over the rationals.

\section{Removing the moving poles in the three remaining quadratic rows}\label{hom:section}

A moment reduction for a balanced sum may have a divisor $y-j$ at every positive integer $j$. Direct evaluation of its infinite reduction at integers is then unjustified. We give a removal argument using two simultaneous observations close to each integer. In the three quadratic applications the residues propagate by two invertible rational recurrences with only polynomial growth, while the construction forces exponential decay.

\subsection{Statement}

In the notation of \eqref{oo:table} take $p\ge5$, $e=2$, $d_*=0$ and
\[
\begin{array}{c|rrr|r}
 &a&b_0&c&\lambda\\ \hline
 \mathrm B&9&3&27&2\\
 \mathrm D&11&3&-1&3\\
 \mathrm F&17&6&72&2
\end{array}
\qquad
 L(y)=\begin{pmatrix}
 (ay(y+1)+b_0)/(1+y)^2 & -cy^2/(1+y)^2\\1&0
 \end{pmatrix}.
\]
Write $X(n)=(A(n),A(n-1))^{\mathsf t}$, $A(-1)=0$, $M_l(y)=L(y+l-1)\cdots L(y)$ and $L_p(y)=M_p(py)$. Let $\chi=\pm1$ be congruent to $A(p-1)$ modulo $p$ as in Theorem~\ref{oo:reduction}. Write $B_p(i)=\min_{j\ge i}(j-\vp(j!))$ and $\tau=\mathbf1_{\{\mathrm D,\ p=5\}}$.

\begin{theorem}\label{hom:main}
There is a unique restricted analytic matrix $T(y)$ over $\Q_p$ with $T(n)X(n)=X(pn)$ for all positive integers. It satisfies
\begin{align*}
 T(0)&=\operatorname{diag}(1,\chi),&
 T(y+1)L(y)&=L_p(y)T(y),\\
 \det T(y)&=\chi a_c(y),&
 T(y)&=\chi a_c(y)J_cT(-y)J_c^{-1},\\
 a_c(y)&=\exp(y\log(c^{p-1})),&
 J_c&=\begin{pmatrix}0&1\\1/c&0\end{pmatrix}.
\end{align*}
In particular $T$ and $T^{-1}$ converge for $|y|_p<p^{(p-2)/(p-1)}$. The first row $R(py)$, where $R(z)=\sum_i R_i z^i$, satisfies
\[
 R_0=(1,0),\qquad R_i=0\quad(0<i<\lambda),\qquad
 v_p(R_i)\ge B_p(i)-i-\tau.
\]
\end{theorem}

\subsection{A moving pole lemma}

We isolate the argument because a reduction that only converges in the Gauss norm of rational functions need not define a restricted power series. The lemma also allows several orders of poles. Write $v_{\rm G}$ for the Gauss valuation of a rational function, using the minimum entry valuation for a matrix.

\begin{lemma}\label{hom:removal}
Suppose $X(n+1)=L(n)X(n)$ and $X(n)$ is integral for $n\ge0$. Suppose $L,L_p$ are regular at all nonnegative integers and invertible at all positive integers. Assume the following conditions.
\begin{enumerate}
\item There exist two fixed positive integers $m_1,m_2$ such that the matrix of columns $X(m_i p^r)$ has inverse of bounded $p$-adic norm for all sufficiently large $r$.
\item For some $C$, the norms of $M_l(1)$, $M_{pl}(p)$ and their inverses are at most $C(l+1)^C$ for all $l\ge0$, using $|p|_p=p^{-1}$.
\item Rational matrices $T_j(y)$, $j\ge0$, have poles only at $0,1,\ldots,j$, with pole order bounded by a fixed $d$. In partial fractions, every coefficient of their polynomial and polar parts has valuation at least $\epsilon j-C$ for a fixed $\epsilon>0$. For sufficiently large integers $n$ there are cutoffs $J_n$ tending to infinity at least linearly in $n$, with $J_n\le n-2$, such that
\[
 X(pn)=\sum_{j\le J_n}T_j(n)X(n)+O(p^{\epsilon' n-C})
\]
for some $\epsilon'>0$.
\end{enumerate}
Then the total polar part at every positive integer is zero. The sum $T=\sum T_j$ in rational Gauss norm is a restricted analytic matrix plus at most a pole at zero. It satisfies $T(y+1)L(y)=L_p(y)T(y)$ as a meromorphic identity and $T(n)X(n)=X(pn)$ for all $n\ge1$.
\end{lemma}

\begin{proof}
Increasing a bound $C$ and decreasing the positive slopes does not affect the hypotheses. For each fixed integer $a\ge0$ form the Laurent expansion at $a$ by summing the expansions term by term. Each fixed Laurent coefficient converges, since at a different pole $b\in[0,j]$ the loss at order $k\ge0$ is at most $(k+d)\log_p(j+a+1)$. The expansion serves as an asymptotic expansion for the indicated partial sums at $a+x$, $x=m_i p^r$, as $r\to\infty$. Here and below the cutoff may also be reduced to a small fixed positive fraction of $a+x$, using a common cutoff at $a+x$ and $a+1+x$. Indeed the removed terms at integer evaluations lose at most $d\log_p(a+1+x)$, since none of their poles is the evaluation point.

For precision about this asymptotic claim, fix an order $k\ge0$. For $j\le p^{r/2}$ and sufficiently large $r$, at $b\ne a$ we have $v_p(x)>v_p(a-b)$. The tail after order $k$ of the expansion of $(a+x-b)^{-l}$, $1\le l\le d$, has valuation at least
\[
 (k+1)v_p(x)-(k+1+d)\log_p(j+a+1).
\]
This follows by the integral binomial expansion. The polynomial terms have no denominator loss. After multiplication by their coefficients the error is $O(p^{(k+1)r-C_k})$ uniformly in $j$, as $\epsilon j$ dominates the displayed logarithm. For $j>p^{r/2}$ the direct evaluations up to the cutoff and the Laurent coefficients of orders $-d$ through $k$ of the infinite tail have exponentially increasing valuations in $r$ even after the pole losses just described. This proves the claim.

At $n=a+x$, the two adjacent identities with the common cutoff and the recurrence give
\[
 \big(T(n+1)L(n)-L_p(n)T(n)\big)M_a(x)X(x)=0
\]
to every fixed asymptotic order, interpreting $T$ through these partial sums. All ordinary rational factors are regular near the indicated points. Write the Laurent matrix of the left-hand operator before $X(x)$ as $H_a(x)$. If its first nonzero coefficient is $H_t$, divide by $x^t$ and use the two choices of $m_i$. Then $H_t X(m_i p^r)\to0$ for both columns. Condition 1 forces $H_t=0$. Thus $H_a$ vanishes formally. Since $M_a(x)$ is invertible over $\Q_p((x))$, the formal intertwining equation holds at every $a$.

At positive integers let $C_a$ be the coefficient of order $-d$ of $T$ at $a$. Comparing this order gives
\[
 C_{a+1}=L_p(a)C_aL(a)^{-1},\qquad
 C_a=M_{p(a-1)}(p)C_1 M_{a-1}(1)^{-1}.
\]
Only terms $j\ge a$ contribute, so $v_p(C_a)\ge\epsilon a-C$. In the maximum entry norm this gives
\[
 \|C_1\|_p
 \le C^2 a^{2C}p^{C-\epsilon a}
 \longrightarrow0 .
\]
The forward formula then kills every $C_a$. At order $-s$ with $1\le s<d$, the only extra summands in the coefficient comparison involve polar coefficients of order strictly greater than $s$ multiplied by positive Taylor coefficients of the step matrices. These have already disappeared at both centers. The same backwards estimate thus applies at each order down to $-1$. This argument uses invertibility only at positive integers and gives no cancellation at zero. Summing all partial fractions in the completed rational Gauss norm is legitimate because the coefficient bounds tend to infinity uniformly and each summand has finitely many terms. The polynomial parts sum to a restricted series. At each center the coefficientwise convergent Laurent calculation agrees with this series plus the polar terms at zero, because the logarithmic losses also allow rearrangement of every fixed Laurent coefficient. To pass from germs to the disc, multiply the difference of the two sides by $y^d(y+1)^d$ and by polynomial denominators of the rational steps. The result belongs to $\Q_p\langle y\rangle$. Its expansion at zero is zero by the formal equation, so every coefficient in the restricted series is zero. Cancelling the nonzero multiplier proves the meromorphic identity.

Finally the evaluations of the resulting $T(n)$ differ from the prescribed partial sums by $O(p^{\epsilon'' n-C'})$ for some $\epsilon''>0$. For the polar terms of the partial sums, use cancellation of their coefficients against $j>J_n$ at each $b\le J_n$, before evaluation. The only remaining loss is $d\log_p n$. Thus the difference $X(pn)-T(n)X(n)$ tends to zero exponentially in $n$. By intertwining it is $M_{p(n-1)}(p)$ times the same difference at one. Applying condition 2 backwards finishes the proof.
\end{proof}

\subsection{The two observations and growth on integer translates}

Use $m_1=1$ throughout, $m_2=3$ for B and $m_2=2$ for D and F. In B the four initial terms $1,3,9,21$ give a zero determinant for the pair $1,2$ and $3\cdot9-21=6$ for the pair $1,3$. The determinants at height zero are $6,-10,-6$, respectively. The digit reduction \eqref{oo:conj} at zero multiplies them by $\chi^r$ modulo $p$. In the single bad case $\mathrm D$ at five, $A(4),A(5),A(9),A(10)$ reduce modulo $25$ to $1,3,3,19$. Thus the determinant at height one is $15$ modulo $25$, and \eqref{os:block} keeps its valuation one at every higher level. Indeed for $a\ge1$, $m=1,2$,
\[
 X(p^{a+1}m)\equiv\operatorname{diag}(1,\chi)X(p^a m)
                   \pmod{p^{a+1}},
\]
by taking the first column at zero. This proves condition 1 and also uniqueness of an analytic row from its values on the columns $X(n)$, by dividing a difference by its lowest power at zero.

For a fixed positive integer $t$ the entries of $M_l(t)$ have norm bounded by a polynomial in $l+1$. Indeed the first column is $(U_l(t),U_{l-1}(t))^{\mathsf t}$ and for $l\ge1$ the second is $-ct^2/(1+t)^2$ times the first column of $M_{l-1}(t+1)$. Since $z^{-2}U_l(z)$ is proper, \eqref{oo:pole} gives
\[
 \frac{U_l(t)}{t^2}=\sum_{j=0}^{l}\left(
 \frac{A(j)A(l-j)}{(t+j)^2}
 +\frac{A(j)D(l-j)-D(j)A(l-j)}{t+j}\right).
\]
The numerators involve integral scalar values and at most one first derivative of norm at most $\max(1,l)$ by \eqref{oo:scale}. Every inverse denominator $1/(t+j)$ has norm at most $t+l$. This gives the bound. The determinant $c^l t^2/(t+l)^2$ gives the inverse bound since $p\nmid c$. This proves condition 2.

\subsection{The moment reductions}

Write $[P]_n=\sum_k w(n,k)P(n,k)$ with weights
\[
\begin{array}{c|l}
 \mathrm B & (-1)^k3^{n-3k}n!/(k!^3(n-3k)!),\quad 0\le3k\le n\\[2pt]
 \mathrm D & \binom nk^2\binom{n+k}k,\quad 0\le k\le n\\[2pt]
 \mathrm F & (-1)^k8^{n-k}\binom nk u(k),\quad
 u(k)=\sum_{i=0}^k\binom ki^3,\quad 0\le k\le n .
\end{array}
\]
Then $[1]_n=A(n)$. For D this follows from a short certificate. Let
\[
 q(y,k)=\frac{(y-k)^2}{y(y+k)},\quad
 F(y,k)=\frac{-k^2+(3-6y)k+11y^2-13y+4}{y(y+k)(y+k+1)} .
\]
Here $q$ is the ratio on lowering the upper argument by one. For $y\ge2$ multiplication gives
\begin{align*}
 & y^2-(11y(y-1)+3)q(y,k)-(y-1)^2q(y,k)q(y-1,k)\\
 &\hspace{18mm}= k^3F(y,k-1)-(y-k)^2(y+k+1)F(y,k).
\end{align*}
The right side has zero bracket by the consecutive weight ratio. The omitted endpoints give zero by the factors of the two quotients. This proves the recurrence with initial values $1,3$. For B and F the generating series are, respectively,
\[
 \frac{1}{1-3z}\sum_{k\ge0}\frac{(3k)!}{k!^3}
  \left(\frac{-z^3}{(1-3z)^3}\right)^k,\qquad
 \frac{1}{1-8z}\sum_{k\ge0}u(k)
  \left(\frac{-z}{1-8z}\right)^k.
\]
To check the recurrence directly, let $\theta=z\,d/dz$ and
$\mathcal L=(1-az+cz^2)\theta^2+(-az+2cz^2)\theta-b_0z+cz^2$.
For $m(z)f(x(z))$ with the two prefactors and inner arguments above, the coefficients of $(\theta_x^2 f,\theta_x f,f)$ in $\mathcal L(mf)$ are, respectively,
\[
 9(1-27x,-27x,-6x),\qquad
 (1-7x-8x^2,-7x-16x^2,-2x-8x^2).
\]
Indeed, writing $l=\theta x/x$, the coefficients before substitution are
$(A_* m l^2,A_*(2l\theta m+m\theta l)+B_* ml,\mathcal Lm)$, where $A_*,B_*$ are the first two coefficients of $\mathcal L$. The two triples annihilate the indicated series by the factorial quotient and the Franel recurrence of row A.

Let $M_j^*(y)$ denote a row such that $[k^j]_n=M_j^*(n)X(n)$ whenever $n>j$. One can take
\[
 M_0^*=(1,0),\qquad
 M_1^*=
 \begin{cases}
 (y/3,-y)&\mathrm B,\\
 (3y/5,y/5)&\mathrm D,\\
 (y,-8y)&\mathrm F.
 \end{cases}
\]
For B and F lower $n$ by one in the weights. In D the consecutive summand quotient gives $[(n-k)^2]_n=[k^3/(n+k)]_n$, so $[k]_n=n^2[1/(n+k)]_n$. The identity $n A(n-1)=[(n-k)^2/(n+k)]_n$ proves the formula for D.

For each $d\ge0$ the bracket of the corresponding polynomial below vanishes, with $y=n$.
\begin{align*}
 \mathrm B:\quad&
 -\tfrac1{27}(y-3k)(y-3k-1)(y-3k-2)(k+1)^d-k^{d+3},\\
 \mathrm D:\quad&
 (y-k)^2(y+k+1)(k+1)^d-k^{d+3},\\
 \mathrm F:\quad&
 -8k^3(k-1)^d-(7k(k+1)+2)(y-k)k^d\\
 &\hspace{26mm}+(y-k)(y-k-1)(k+1)^{d+1}.
\end{align*}
The first two are shifts of one summand, with zero boundary terms. For F multiply the Franel recurrence at $k$ by $(-1)^k8^{n-k}\binom nk(n-k)k^d$ and shift the two outer terms. The factor $n-k$ kills the incoming term from beyond the upper endpoint. The term entering at $k=0$ has zero backward coefficient.

The powers $k^{d+3}$ cancel, leaving leading coefficient $\gamma(d+1-y)$ in degree $d+2$, with $\gamma=1,1,9$, respectively. The coefficient of $k^j$ has $y$-degree at most $d+3-j$. Thus recursive solution gives, for $m\ge1$,
\[
 M_m^*(y)=\frac{N_m(y)}{\prod_{i=1}^{m-1}(y-i)},\qquad
 \deg N_m\le 2m-1,\qquad p^\tau N_m\in\Zp[y]^2 .
\]
Indeed multiplying the recurrence at $d=m-2$ by the previous common denominator adds degree $m-2-(j-1)$ for each $1\le j<m$, and degree $m-2$ for $j=0$. The displayed bound follows in each case. Equality to the moments at the indicated integers follows by induction. The polynomial part of $M_m^*$ therefore has degree at most $m$ with loss at most $\tau$, since the denominator is monic. A residue at $i$ has loss at most
\[
 \tau+v_p((i-1)!(m-1-i)!)\le \tau+v_p((m-2)!)
 \qquad(m\ge2).
\]

\subsection{Digit weights with controlled coefficients}

We seek bivariate series satisfying
\[
 [W_0]_n=A(pn),\qquad [W_1]_n=\sum_l l\, w(pn,l).
\]
A bivariate series has the bound used here if every coefficient of total degree $N$ has valuation at least $B_p(N)$. As shown before Lemma~\ref{pos:factorial}, products and sums preserve this bound, as do translations by integers because $B_p$ is nondecreasing and grows linearly. Each function regular in $py,pk$ with integral expansion has the bound.

Put $Y=py$, $K=pk$. In B and D let $E(y,k)$ be the aligned quotient $w(pn,pk)/w(n,k)$ at $y=n$ continued by the following rule. Each factorial of a linear form $b$ with multiplicity $h_b$ contributes $h_b g(b)$ to its logarithm, where $g$ is the logarithm of the unit factorial with complete constant blocks removed in Lemma~\ref{pos:factorial}. In B add $(y-3k)\log(3^{p-1})$. Then exponentiate. The balance identity $\sum h_b b=0$ proves both equality to the aligned quotient and the required bound, directly by the lemma.

Use $z^{\underline d}=\prod_{a=0}^{d-1}(z-a)$ and $z^{\overline d}=\prod_{a=0}^{d-1}(z+a)$. Then for $l=0,1$ put
\[
 W_l=E(y,k)\sum_{j=0}^{p-1}(K+j)^l
 \begin{cases}
 \displaystyle
 \frac{(-1)^j 3^{-3j}(Y-3K)^{\underline{3j}}}
      {((K+1)^{\overline j})^3} &\mathrm B,\\[5pt]
 \displaystyle
 \frac{((Y-K)^{\underline j})^2(Y+K+1)^{\overline j}}
      {((K+1)^{\overline j})^3} &\mathrm D .
 \end{cases}
\]
The denominators have unit constants. Falling factorials give exact zero whenever the upper support is crossed. Hence the formula follows by writing the high index as $pk+j$.

In F put $v(n,k)=(-1)^k8^{n-k}\binom nk$. Form $E$ by the same rule from $v$ with base factor $(y-k)\log(8^{p-1})$. Use the analytic transfer $T_{\mathrm A}$ of Theorem~\ref{pos:main} and the ordinary steps $M_j^{\mathrm A}$ in that row. Define
\[
 (D_l,H_l)= E\sum_{j=0}^{p-1}(K+j)^l
 \frac{(-1)^j8^{-j}(Y-K)^{\underline j}}{(K+1)^{\overline j}}
  e_1^{\mathsf t}M_j^{\mathrm A}(K)T_{\mathrm A}(k).
\]
Both entries have the bound, since no unit-disc denominator of $M_j^{\mathrm A}(K)$ vanishes and the entries of $T_{\mathrm A}$ satisfy it. In particular, Theorem~\ref{pos:main} supplies the bound on the whole matrix, including its reflected second row. Moreover $H_l$ is divisible as a series by $k^2$ since the first ordinary step has this factor in the second column and the upper right entry of the transfer has it too. Write $H_l=k^2 I_l$ and put
\[
 W_l(y,k)=D_l(y,k)-\tfrac18(y-k)(k+1)I_l(y,k+1).
\]
Indeed the column used in the expansion is $(u(k),u(k-1))^{\mathsf t}$, and $v(n,k+1)(k+1)^2=-v(n,k)(n-k)(k+1)/8$. The endpoint term at $k=n$ vanishes. The series $I_l$ has coefficient bound $B_p(N+2)$ before and after translation. Multiplication by the displayed quadratic preserves the required $B_p(N)$ bound for $W_l$.

\subsection{Cancellation and recovery of the exact transfer}

The degree estimates now supply the decay required by the moving pole lemma. The possible pole at zero still needs a separate calculation.

\begin{proof}[Proof of Theorem~\ref{hom:main}]
Let $C_{l,N}(y)$ be the rational row obtained from the degree-$N$ homogeneous part of $W_l(y,k)$ by replacing $k^j$ with $M_j^*(y)$. Its polynomial part has degree at most $N$ and valuation at least $B_p(N)-\tau$. Its possible poles are simple, at $1,\ldots,N-1$, with residues of valuation at least
\[
 B_p(N)-\tau-v_p(N!)\ \ge\ \frac{p-3}{p-1}N-\tau.
\]
Use $C_{0,N}$ for the first row of $T_N$. Write $M_1^*(y)=y(u_0,v_0)$ with $v_0\ne0$ and use
\[
 \frac{C_{1,N}(y)}{pyv_0}-\frac{u_0}{v_0}C_{0,N}(y)
\]
for its second row. Dividing a polar term by $y$ introduces at most a loss $\log_p(N+1)$ in partial fractions. Thus the exponential bound in Lemma~\ref{hom:removal} holds. For $J_n=\lfloor n/2\rfloor$ and $n$ large enough, reduction of the retained weights is exact at $n$. The discarded weights have valuation at least $B_p(J_n+1)$ when evaluated on integers, and the final division by $pnv_0$ costs at most $1+\log_p n$. The bracket identities give condition 3. Hence all positive poles vanish in the sum and the meromorphic intertwining holds.

The only possible pole at zero is in the second row. For $j>0$ the row $M_j^*(0)$ is zero, by the reductions above since the coefficient of $k^0$ at $y=0$ vanishes in each of the three identities. In the F identity this uses the factor $y-k$ in the last two terms. Consequently the sum of $C_{1,N}(0)$ is $W_1(0,0)(1,0)=0$, by the digit formulas. The zero pole is removable. The same calculation gives first row $(1,0)$ at zero. The intertwining, multiplied by $(1+y)^2$ and evaluated in its second row at $y=-1$, gives $T_{21}(0)=0$, since the second row of $L_p$ is regular there. By \eqref{os:block} one has
$X(p^{r+1})-\operatorname{diag}(1,\chi)X(p^r)\to0$.
The lower entry of $X(p^r)$ is a unit by \eqref{oo:conj}. Since $T_{21}(p^r)\to0$, the transfer equality gives $T_{22}(0)=\chi$.

Taking determinants gives $\det T(y+1)=c^{p-1}\det T(y)$, and iteration from zero determines the claimed restricted series by continuity. Reversal via $J_cL(-1-y)J_c^{-1}=c L(y)^{-1}$ shows the reflected matrix obeys the same intertwining with the same initial value, just as in the proof of Theorem~\ref{pos:main}. It has the same action on every $X(n)$, so uniqueness proves equality.

Since the residues of the first row cancel, its coefficients of degree $i$ come only from polynomial parts of degrees $N\ge i$. This proves the factorial bound in the theorem. Reflection and the explicit determinant give the convergence assertion for all entries and the inverse. By \eqref{main:scalar}, for $y=m p^r$, $m=1,3$ for B and $m=1,2$ for D and F,
\[
 \left(e_1^{\mathsf t}T(y)-(1,0)\right)X(y)\in p^{\lambda(r+1)}\Zp.
\]
If the row in parentheses had initial nonzero term $C_jy^j$ with $j<\lambda$, division by $y^j$ would yield $C_jX(m p^r)\to0$ for both columns. The bounded inverse forces $C_j=0$. This proves all the asserted vanishings.
\end{proof}

\section{The unramified fifths and a third coordinate that disappears}\label{hu:sec}

For $(\eta)$ at $p\ge7$ we obtain a third moment coordinate. Its rational shift multiplier has a pole on a translation orbit disjoint from the singularities of the original equation. This forces the coefficient of the extra coordinate in the transfer to vanish exactly.

\begin{theorem}\label{hu:main}
In row $(\eta)$ at $p\ge7$ use $e=3$, $Q(y)=(2y+1)(11y(y+1)+5)$, $c=125$, $\chi=(p/5)$, and $X(n),L(y),M_l(y),L_p(y),a_c,J_c$ as in the homogeneous construction with these parameters. There exists a unique restricted analytic matrix $T$ over $\Q_p$ such that
\[
 X(pn)=T(n)X(n)\qquad(n\ge1).
\]
It satisfies the same intertwining, determinant, reflection and initial conditions as in Theorem~\ref{hom:main}. A sufficient coefficient estimate is
\[
 \vp([y^i]T)\ge i/3-50.
\]
The first row is $(1,0)+O(y^3)$. The coefficient bound also holds for $T^{-1}$ by the determinant and adjugate formulas.
\end{theorem}

\subsection{Antisymmetric sums}

For $n\ge1$, $0\le k\le n$ use $x=n-2k$, $z=4n-5k$ and
\[
 b_t(n,k)=(-1)^k\binom nk^3\binom{z-1-t}{3n-1},
 \qquad
 H_j(n)=\frac12\sum_{k=0}^n x^j b_0(n,k).
\]
In this section $b_t$ is a weight, and the last binomial is polynomial in its upper argument, including at negative integers. Reflection gives $b_0(n,n-k)=-b_0(n,k)$ by $\binom{-a}l=(-1)^l\binom{a+l-1}l$. The support lies in $k\le n/5$ and its reflection. Thus $H_j=0$ at even $j$, and at odd $j$ the half-sum equals the sum over $k\le n/5$.

We derive the precise normalization of the scalar sum. For $0\le i\le5n+1$, put
\[
 \Gamma_n(i;t)=4\binom{4n}{3n}
 \frac{P_{4n}(4t)}{P_{3n}(3t)P_n(t)}
 \prod_{j=0}^{i-1}\frac{n+t-j}{4n+4t-j},
 \qquad P_b(t)=\prod_{j=1}^b(1+t/j).
\]
The rational expression is evaluated after removal of common factors.
At zero shift the identity of \cite[Theorem~6.3]{PM} gives
\[
 A(n)=\frac15\sum_{k=0}^n(-1)^k\binom nk^3
             \big(\Gamma_n(5k;0)+\Gamma_n(5k+1;0)\big).
\]
At $i\le n$ direct cancellation gives $\Gamma_n(i;0)=4\binom{4n-i}{3n}$. For $n<i\le4n$ there is a zero numerator factor and no vanishing denominator, giving zero. When $i\ge4n+1$ the two vanishing factors have ratio $t/(4t)=1/4$. The remaining factors then give
$\Gamma_n(i;0)=(-1)^{3n}\binom{i-n-1}{3n}$.
In particular, for $k\le n/5$ the two adjacent binomials before multiplication by four add to
\[
 \binom{z}{3n}+\binom{z-1}{3n}
       =\frac{5x}{3n}\binom{z-1}{3n-1}.
\]
At $n-k$ the same pair returns in reverse order with prefactor $(-1)^{3n}$, canceled by the change in $(-1)^k$. The same formula includes the zero boundary binomial for $5k=n$. All intermediate terms vanish. Adding the two contributions and dividing by five gives
\begin{equation}\label{hu:scalar}
 A(n)=5H_1(n)/(3n).
\end{equation}

For the sign take $n=p-1$, write $p=5q+t$ with $1\le t\le4$, and use the low half of the sum. Here $(-1)^k\binom{p-1}{k}^3\equiv1\bmod p$. For $0\le k<q$ the units digit of $4p-5-5k$ is at most $p-5$ while that of $3p-4$ is $p-4$. Thus only $k=q$ survives by Lucas. Its upper argument is $3p-5+t$, so
\[
 A(p-1)\equiv\frac{5-2t}{3}\binom{p-5+t}{p-4}\pmod p.
\]
For $t=1,2,3,4$ this gives $1,-1,-1,1$, respectively. Thus the sign of Theorem~\ref{oo:reduction} equals $(p/5)$.

Put $V(n)=H_3(n)/n^3$ and $Y(n)=(A(n),A(n-1),V(n))^{\mathsf t}$. Then $V(n)$ is integral, since $(n-2k)\binom nk/n=\binom nk-2\binom{n-1}{k-1}$ with the backward term taken as zero at $k=0$. Also
\[
 V(pn)\equiv V(n)\pmod p.
\]
In the low range $k\le pn/5$ the last binomial in $b_0(pn,k)$ has lower digit $p-1$ in its lower argument. The upper digit at the units place is smaller unless $p\mid k$. Thus a nonmultiple of $p$ contributes zero, by Lucas and the integrality just shown. At $k=pl$ the last binomial reduces to its predecessor in $b_0(n,l)$, and each normalized first factor reduces to its predecessor by the binomial difference above. The determinant of the three columns $Y(m)$ for $m=1,2,5$ is
\[
 \det\begin{pmatrix}
 5&35&19255\\1&5&2275\\3&21&11601
 \end{pmatrix}=-480 .
\]
By \eqref{oo:conj} and the congruence for $V$, the corresponding columns at $p^r m$ have determinant congruent to $-480\chi^r$ for every $r$. Hence a meromorphic row on the closed unit disc with finitely many poles which annihilates these three families for all sufficiently large $r$ is zero. Clear the finite denominators, divide the Taylor series by its first nonzero power and apply the bounded inverses as in the preceding section.

\subsection{Two certificates and the shift of the third coordinate}

For $n\ge2$ put $h=n-1$ and $P(h)=243h^5+720h^4+955h^3+675h^2+237h+30$. Then
\begin{align}
 0={}&H_5(n)+\frac{3n^4(8+9n)}{125}A(n)
   +\frac{24n^4(2+9n+9n^2)}{125}A(n-1)\notag\\
   &-\frac{24n+42n^2+8n^3}{25}H_3(n),\label{hu:five}\\
 0={}&-\frac{hP(h)}{45}A(h)+\frac{25h^4(3h+1)(3h+2)}9 A(h-1)
      -\frac{125n^3}{27}H_3(h)\notag\\
    &+\frac{h(3h+1)(3h+2)}9 H_3(n).\label{hu:three}
\end{align}
We give polynomial certificates to avoid any identification of dependent moment coordinates by testing at finitely many seeds.

Use a common summation weight
\[
 C=(-1)^k\binom nk^3\binom{z-5}{3n-5},\quad
 b=\frac{\prod_{j=1}^4(z-j)}{\prod_{j=1}^4(3n-j)},\qquad
 b'=\frac{(n-5k)(n-k)^3}{(3n-4)n^3}.
\]
Then $Cb=b_0(n,k)$ and $Cb'=b_0(h,k)$, the latter with zero extension at $k=n$. To check the two identities replace
\begin{align*}
 (A(n),A(h),H_3(n),H_3(h),H_5(n))
 &\longmapsto
 \left(\frac{5xb}{6n},\frac{5(x-1)b'}{6h},
  \frac{x^3b}{2},\frac{(x-1)^3 b'}{2},\frac{x^5 b}{2}\right).
\end{align*}
First replace $A(h-1)$ by $((2h+1)(11h(h+1)+5)A(h)-n^3 A(n))/(125h^3)$ using the recurrence, before the above substitutions.

After substitution the right side of \eqref{hu:five} is, by polynomial multiplication,
\[
 k^3 z^{\underline5} f(k)+(n-k)^3(n-5k)^{\underline5} f(k+1),\qquad
 f(k)=-\frac{4(10k^2-22kn-10k+13n^2+11n+2)}
 {75(n-1)(3n-4)(3n-2)(3n-1)} .
\]
Multiplication by $C$ and summation give zero by the consecutive weight identity. In particular the identity before summation holds across a zero of $C$ by multiplying out the binomials as falling products. For \eqref{hu:three} the substituted right side is
\[
 b(a_0+a_2 x^2+a_4 x^4)+b'(d_0+d_2(x-1)^2+d_4(x-1)^4)
\]
with
\begin{align*}
 (a_0,a_2,a_4)&=(n-1)(3n-2)(3n-1)
    (n^3/72,-n/36,-5/(216n)),\\
 d_0&=n^2(n-1)(n+1)(3n-1)(3n+1)/72,\\
 d_2&=25n^2(27n^2-5)/324,\qquad d_4=625n^2/648 .
\end{align*}
Both even polynomials sum to zero by antisymmetry. This proves the identities. The rational checks are included in \texttt{hom.py}.

By \eqref{hu:three}, $Y(n+1)=\mathcal L(n)Y(n)$ for $n\ge1$, where $\mathcal L$ has first two rows $(L,0)$ and lower right entry
\begin{equation}\label{hu:mult}
 w(y)=\frac{125 y^2}{3(3y+1)(3y+2)}.
\end{equation}
Indeed divide the formula for $H_3(n+1)$ by $(n+1)^3$.

\subsection{Reduction of the five weights}

Use $y$ in place of $n$ in polynomials. The weight $b_0$ obeys
\begin{equation}\label{hu:red}
 \sum_k b_0(n,k)
 \left(k^3 z^{\overline5} f(k)+(n-k)^3(n-5k)^{\underline5} f(k+1)\right)=0
\end{equation}
for every polynomial $f$, by shifting the first term. With $f=k^d$ the displayed polynomial has $k$-degree $d+7$ with leading coefficient $5^5(d+4)$, by comparison of the highest two degrees. Its total degree is at most $d+8$. Thus all moments in $k$ reduce to degrees at most six. If the original polynomial has total degree $m$, the loss of precision in this step is at most $v_p(m!)$ since each integer $d+4$ along a descending path occurs at most once. The resulting coefficients of $A(n),A(n-1),V(n)$ have degree at most $2m+6$. In fact for $k^l$, $l\le6$, expand $k=(y-x)/2$, then use $H_1=3yA/5$, $H_3=y^3V$, \eqref{hu:five} and the zero even moments. For $l=d+7$ the coefficient of $k^i$ for $i<l$ in \eqref{hu:red} has degree at most $l+1-i$. Adding $2i+6$ gives at most $2l+6$, proving the induction and the same assertion with any explicit powers of $y$. All fixed denominators here are units for $p\ge7$.

For $0\le t\le5$ put
\[
 P_t(y,k)=\prod_{j=t+1}^{5}(z-j)
             \prod_{l=0}^{t-1}(y-5k-l),\qquad z=4y-5k.
\]
At all integers $n\ge2$ the weights $b_t$ are a common weight times $P_t$, namely
\[
 (-1)^k\binom nk^3\binom{z-6}{3n-6}\Big/\prod_{j=1}^5(3n-j).
\]
For a polynomial $S(y,k)$ of degree $m$ we now reduce $S P_t$ to a polynomial multiple of $P_0$ under this common summation, allowing a single fixed polynomial denominator. Let $k_j=(4y-j)/5$, $1\le j\le5$, and set
\[
 D(y)=\prod_{j=1}^5 (y-k_j)^3P_5(y,k_j).
\]
This is a polynomial of degree $40$ with unit leading coefficient. Choose $f(k+1)$ of degree at most four in $k$ by prescribing
\[
 f(k_j+1)=\frac{D(y)\, S(y,k_j) P_t(y,k_j)}
                 {(y-k_j)^3P_5(y,k_j)} .
\]
All these are polynomials over $\Zp$ for integral $S$. Lagrange interpolation uses only unit differences $(i-j)/5$ for $i\ne j$. Its total degree is at most $m+41$. Now
\[
 D S P_t-k^3 P_0 f(k)-(y-k)^3P_5 f(k+1)
\]
is divisible by $P_0$ by evaluation at its five roots. Its quotient has total degree at most $m+44$, since $P_0$ has total degree five and unit leading coefficient in $k$. The two subtracted terms have zero sum by $(k+1)^3 b_0(n,k+1)=-(n-k)^3 b_5(n,k)$. Thus the weighted $S b_t$ reduces to the $b_0$ rule just proved after multiplication by $D$. This operation introduces no precision loss. Importantly, it works at zeros of the individual weights without dividing by them.

\subsection{Exact digits and estimates}

For $0\le j<p$ write $5j=pt+s$, $0\le s<p$, and put $Y=py$, $K=pk$, $z=4y-5k$. The exact identity is
\[
 b_0(pn,pk+j)=b_t(n,k)\,E_j(n,k),
\]
where
\begin{align*}
 E_j(y,k)&=(-1)^j
 \left(\frac{(Y-K)^{\underline j}}{(K+1)^{\overline j}}\right)^3
 \exp\big(3g(y)-3g(k)-3g(y-k)\\
 &\hspace{30mm} +g(z-t)-g(z-3y-t)-g(3y)\big)\,D_j(y,k),\\
 D_j(y,k)&=
 \begin{cases}
 1,&s=0,\\
 \displaystyle p(z-3y-t)
 \frac{\prod_{l=1}^{s-1}(p(z-3y-t)-l)}
 {\prod_{l=1}^{s}(p(z-t)-l)},&s>0.
 \end{cases}
\end{align*}
Here $g$ is the factorial logarithm used above. For proof, the cubed binomial contributes its ordinary digit ratio. In the numerator of the last binomial the factors are $p z-5j-h$ for $1\le h\le3pn-1$. At $s=0$ the factors divisible by $p$ give exactly the previous binomial after cancellation against the corresponding denominator. At $s>0$ the $3n$ multiples give this binomial times the additional factor $p(z-3n-t)$. For the complementary products use the unit factorial $F$ on integers, with $F(0)=1$ and $F(a)/F(a-1)$ equal to $a$ for units and to one otherwise. Then $F(pu)=((p-1)!)^u \exp g(u)$ for all integers $u$ by the one-block difference identity, also for negative $u$. The unit numerator is $F(p(z-t)-1-s)/F(p(z-3n-t)-s)$ and the denominator is $F(3pn)$. Cancelling complete blocks gives exactly the displayed products. The calculation remains valid with a zero factor, since only units and explicit powers of $p$ are cancelled. The terms with $k=n$, $j>0$, have zero binomial factor.

All $E_j$ have the coefficient bound $B_p(N)$ in total degree $N$. Indeed the unshifted factorial logarithm combination with $t=0$ uses balanced forms as above. For the shift by $t$ use the finite product rule
\[
 \exp(g(u)-g(u-t))
 =\prod_{a=1}^t\prod_{l=1}^{p-1}(1+p(u-a)/l).
\]
This is an identity of restricted series by integer evaluation and the right side and its inverse preserve the bound. All other factors have integral expansions in $py,pk$, apart from the explicit integral constant shifts.

For $l=1,3,5$ apply the reduction of the preceding subsection to the degree-$N$ part of
\[
 \tfrac12(Y-2K-2j)^l E_j(y,k)
\]
against $b_t$, then sum over the digits $j$. This constructs a row acting on $Y(n)$ for each of $D(n)H_l(pn)$, for every $n\ge2$. Here $Y(n)$ denotes the column, distinct from the temporary scalar $Y=py$ in the digit calculation. Each degree-$N$ input produces a polynomial row of degree at most $2N+94$ and valuation at least
\[
 B_p(N)-v_p((N+44)!)\ \ge\ \tfrac23 N-\tfrac{44}{6}.
\]
The construction therefore converges as a restricted series.

\subsection{The third column vanishes}

The shift of the auxiliary moment has a pole whose orbit contains no compensating zero. We use this imbalance to show that the two observed coordinates already determine the output.

\begin{proof}[Proof of Theorem~\ref{hu:main}]
Use $A(pn)=5H_1(pn)/(3pn)$ and solve \eqref{hu:five} at $pn$ for $A(pn-1)$. The result is a two-by-three meromorphic matrix $S$ with
\[
 X(pn)=S(n)Y(n)
\]
for all sufficiently large integers $n$. Its entries have a single common denominator
\[
 D(y)y^4(2+9py+9p^2y^2).
\]
The numerator arising from input degree $N$ has degree at most $2N+100$ and valuation at least $2N/3-12$. Indeed the extra power loss is at most four upon division by $(py)^4$, and the term containing $A(pn)$ in the numerator of \eqref{hu:five} already carries $(pn)^4$. These bounds also prove convergence for $|y|_p<p^{1/3}$ away from the displayed denominator.

By the three-column uniqueness argument, comparison of the recurrences gives
\[
 S(y+1)\mathcal L(y)=L_p(y)S(y).
\]
The last column $H$ therefore satisfies $w(y)H(y+1)=L_p(y)H(y)$ with $w$ given by \eqref{hu:mult}. If $H\ne0$, define its order at a point to be the smaller of its two entry orders. On the orbit $-1/3+\Z$ all points belong to the closed unit disc. Both $L_p$ and its inverse are regular at each point of this orbit, since the only integral singularities in the $p$-adic disc are $-1,0$. The order of $H$ changes by minus the order of $w$ at each step. Along this orbit $w$ has just one simple pole and no zeros, since $-2/3$ is on another orbit. The sum of changes is therefore one. But a nonzero meromorphic column with a common polynomial denominator and restricted numerators has order zero outside a finite subset of this disc, by the finite-zero property of restricted series. This is impossible. Thus $H=0$.

The remaining matrix $T$ satisfies $T(y+1)L(y)=L_p(y)T(y)$. Every pole away from $0,-1$ propagates to the next point, and a pole propagates backwards whenever the preceding point is regular and invertible for both step matrices. Thus no pole can lie outside the ordinary integer orbit. A positive integer pole propagates forwards indefinitely and a negative integer pole backwards indefinitely. The only possible pole on the closed disc is now zero. In the identity
\[
 T(y)=L_p(y)^{-1} T(y+1)L(y)
\]
the first row of $L_p(y)^{-1}$ is regular at zero, since the first row of $L(y)^{-1}$ is $(0,1)$ and the other $p-1$ inverted factors are regular there. In the reverse identity
\[
 T(y)=L_p(y-1) T(y-1)L(y-1)^{-1}
\]
the second row of $L_p(y-1)$ is regular at zero, and $L(y-1)^{-1}$ is regular there as well. Both rows of $T$ are thus regular.

To obtain the bound, divide the summed numerator by $y^4D(y)$. Its leading coefficient as a denominator is a unit and every root lies in $\Zp$. Division by $y-a$ with $a\in\Zp$ when the numerator $F$ vanishes at $a$ takes the $i$th coefficient to $\sum_{l>i}[y^l]F\,a^{l-1-i}$. This follows by subtracting $F(a)$ before division. Thus the lower bound $i/3-50$ from the input estimates is preserved at every division, including repeated roots. The remaining factor $2+9py+9p^2y^2$ has inverse coefficients of order at least $i$ in degree $i$, preserving the bound.

The equality of observations now extends backwards to every $n\ge1$ by the invertible steps at positive integers. For $m=1,2$ the column determinant of $X(p^r m)$ is $-10\chi^r\bmod p$ by \eqref{oo:conj}, so the inverses are uniformly bounded. By \eqref{main:scalar},
\[
 \big(e_1^{\mathsf t}T(y)-(1,0)\big)X(y)
       \in p^{3(r+1)}\Zp,\qquad y=p^r,2p^r.
\]
Dividing by the first nonzero power of $y$ in the difference row, if its degree were less than three, would force the leading coefficient to annihilate both columns in the limit. As above, this contradicts boundedness of the inverses. This proves the assertion about the first row, including its value at zero. Multiplying the intertwining by $(1+y)^3$ and taking the second row at $-1$ gives $T_{21}(0)=0$ since the second row of $L_p$ is regular there and $c\ne0$. By \eqref{os:block} the second entry of $X(p^{r+1})$ differs from $\chi$ times that of $X(p^r)$ by a quantity tending to zero, and these entries are units. Thus $T_{22}(0)=\chi$. Determinant, reflection and uniqueness follow exactly as in the proof of Theorem~\ref{hom:main}, with telescoping determinant $c^p y^3/(y+1)^3$ for $L_p$.
\end{proof}

\section{An analytic transfer for the three Cooper rows}\label{mx:sec}

The different orders of the two coordinates suggest a change of basis before interpolation. We give the construction, including the case where polynomial summation produces an unbounded list of apparent poles. Throughout this section $p\ge5$. Our inputs on finite shifted blocks and their stabilization are Theorems~\ref{oo:reduction} and~\ref{os:stable}.

\subsection{The balanced coordinates}

Put $Q(x)=(2x+1)(a x(x+1)+b)$, $R(x)=d x(1-\kappa^2 x^2)$, with data
\[
\begin{array}{c|rrrr|cc}
 &a&b&d&\kappa&\chi&\lambda\\\hline
s_7&13&4&3&3&1&3\\
s_{10}&6&2&4&4&1&3\\
s_{18}&14&6&-12&4&(-3/p)&2
\end{array}
\]
Here $A(0)=1$, $A(-1)=0$, and $(n+1)^3 A(n+1)=Q(n)A(n)-R(n)A(n-1)$. As in Section~\ref{oo:sec}, $L(x)$ has rows $(Q,-R)/(x+1)^3$ and $(1,0)$, $M_j(x)=L(x+j-1)\cdots L(x)$. Define
\begin{align*}
 f(x)&=1-\kappa x,\qquad E(x)=\operatorname{diag}(1,f(x)/x),\\
 X(n)&=(A(n),Z(n))^{\mathsf t},\qquad Z(n)=f(n)A(n-1)/n\qquad(n>0),\\
 K(x)&=E(x+1)L(x)E(x)^{-1}
 =\begin{pmatrix}Q(x)/(x+1)^3&-d x^2(1+\kappa x)/(x+1)^3\\
 f(x+1)/(x+1)&0\end{pmatrix},\\
 K_p(x)&=E(p(x+1))M_p(px)E(px)^{-1}.
\end{align*}

\begin{theorem}\label{mx:main}
There is a unique restricted analytic matrix $T(x)$ over $\Q_p$ satisfying
\[
 T(n)X(n)=X(pn)\qquad(n\ge1).
\]
It converges on a disc of radius greater than one. Its Taylor coefficients have valuation at least $j/40-C_p$ in degree $j$, where one may take $C_p=200$. It satisfies
\begin{align}
 T(x+1)K(x)&=K_p(x)T(x),\qquad T(0)=\operatorname{diag}(1,\chi),\label{mx:inter}\\
 T(x)&=\det T(x)\, J T(-x)J^{-1},\qquad J=\begin{pmatrix}0&-d\\1&0\end{pmatrix}.\label{mx:refl}
\end{align}
Its determinant is a unit of the Tate algebra over $\Q_p$. Its top row is $(1,0)+O(x^\lambda)$.
\end{theorem}

We will use Gauss valuations on $\Q_p(x)$ and its completion. The entries of $K,K_p$ have nonnegative Gauss valuation. Indeed
\[
 K_p(x)=\operatorname{diag}(1,f_1(x+1)/(x+1))
           B_{1,1}(x)\operatorname{diag}(1,x/f_1(x)).
\]
Both diagonal factors have Gauss-unit entries, so the assertion follows from Theorem~\ref{oo:reduction}. In the closed unit disc their only possible pole is $-1$ of order at most three, by the explicit products. In particular the second row of $M_p(px)$ has no denominator vanishing there. For $K_p$ the apparent factor $1/f(px)$ has no pole on this disc. Write
\[
 D(x)=\det K(x)=d x^2(1+\kappa x)f(x+1)/(x+1)^4.
\]
The ratio $D_p/D$ with $D_p=\det K_p$ is an analytic unit with Gauss reduction one. Indeed the product of $D(px+j)$ for $0\le j<p$ has the same three numerator roots in the disc, with the same multiplicities, and the same denominator root. To see this for the fractional roots, division by $p$ permutes the progression offsets $1/\kappa,1-1/\kappa$ after selecting the unique divisible term in each progression. The remaining unit factors each traverse the nonzero residue classes, and the constant powers cancel by Fermat's theorem. This also follows from \eqref{oo:det} by the extra endpoint factor $x/(x+1)$ in both determinants. In particular $K_p^{-1}$ in the disc has poles only at $0,-1/\kappa,1/\kappa-1$ of orders at most $2,1,1$.

\subsection{Two independence tests}

For $n=p^a m$, $1\le m<p$, the column $X(n)$ has integral entries and satisfies
\[
 X(p^a m)\equiv\operatorname{diag}(1,\chi^a)X(m)\pmod p.
\]
Indeed the first column of $\widehat B_{a,m}(0)$ is
$(A(p^am),mZ(p^am))^{\mathsf t}$. Equation~\eqref{os:block} gives both the reduction and the stronger estimate
\begin{equation}\label{mx:stable}
 X(p^{a+1}m)-\operatorname{diag}(1,\chi)X(p^am)
         \in p^{a+1}\Zp^2 .
\end{equation}
Consequently the columns converge along the even subsequence. We verify that those limits at $m=1,2$ are independent. The determinants at height zero are respectively $56,40,36$. At the exceptional tests $s_7,p=7$ and $s_{10},p=5$ use precision two. In $s_7$ also include $H(n)/n$, where
\[
 H(n)=\sum_{h=0}^n h\binom nh^2\binom{2n-h}{n-h}\binom{2n-2h}n .
\]
For $s_7$ the determinant with three rows $(A,Z,H/n)$ at $m=1,2,3$ is $672$. The third coordinate is integral. Terms with $h$ prime to $p$ in $H(p^a m)/(p^am)$ have order at least $a$ by using both copies of $\binom nh=(n/h)\binom{n-1}{h-1}$. The remaining terms reduce to the preceding height modulo $p^2$ for $a\ge2$ and modulo $p$ for $a=1$. Indeed $\binom{pN}{pK}/\binom NK\equiv1\bmod p^2$ by multiplying complete unit blocks and summing the unit reciprocals modulo $p$. Zero binomials remain zero.

The balanced coordinates $A,Z$ stabilize to precision two from height one on for both exceptional tests by \eqref{mx:stable} since $\chi=1$. Direct summation at height one gives respectively the following tables, whose rows correspond to $m=1,2,3$ and $m=1,2$ in increasing order. They are the transposes of the column frames.
\[
 \begin{pmatrix}4&47&21\\48&39&13\\25&19&8\end{pmatrix}\pmod{49},
 \qquad
 \begin{pmatrix}2&22\\18&18\end{pmatrix}\pmod{25}.
\]
Their determinants are nonzero modulo the indicated squares, as is the upper left $2\times2$ determinant $-2100\equiv7\bmod49$ in the first table. Thus the corresponding inverses are uniformly bounded along the even heights. A meromorphic row annihilating these columns at all sufficiently large integers is zero. Indeed clear poles and divide by the common order at zero. Evaluation along these heights forces the constant row to vanish by boundedness of the inverses. This argument includes two-coordinate tests in $s_7$ by adjoining a zero third entry. It proves uniqueness.

\subsection{Digit descent and estimates}

For a balanced factorial ratio in integral homogeneous linear forms $l$ of $x,h$ with multiplicities $e_l$, the aligned multiplier is
$\exp(\sum_l e_l g(l))$ by Lemma~\ref{pos:factorial}. Terms $(l-1)!$ are first rewritten as $l!/l$, keeping track of every resulting factor of $p$ separately. The lemma gives coefficient valuation at least $D-v_p(D!)\ge3D/4$ at total degree $D$. Below we use the weaker $3D/5$ to exhibit uniform constants. Finite products of factors $(i+pl)^{\pm1}$ with $p\nmid i$ also satisfy the bound, by geometric expansion. Additional fixed polynomials or powers of $p^{-1}$ change it by additive constants only.

\subsection{The rank-three calculation for \texorpdfstring{$s_7$}{s7}}

Write $[P]_x$ for summation against
\[
 t(x,h)=\binom xh^2\binom{2x-h}{x-h}\binom{2x-2h}x
        =\frac{(2x-h)!(2x-2h)!}{h!^2(x-h)!^3(x-2h)!}
\]
for positive integer $x$ and $0\le h\le x/2$. This is the reversed scalar representation used in the proof of Lemma~\ref{oo:coopersign}. Put $Y_j=[h^j]_x$, $G_j=[h^j]_{x-1}$. In particular $Y_0=A(x)$ and $Y_1=H(x)$. For every polynomial $P$, one has $[a(h)P(h+1)-b(h)P(h)]_x=0$, where
\[
 a(h)=(x-h)^2(x-2h)(x-2h-1),\quad
 b(h)=2h^2(2x-h+1)(2x-2h+1).
\]
This follows from the consecutive ratio and the two zero boundary factors. At $P=h^j$ the leading term is $4(j+2)h^{j+3}$. Thus reduction to $1,h,h^2$ loses at most $v_p((D-1)!)$ in degree $D\ge3$, since each pivot is used at most once along any descending path. Total degree in $x,h$ increases by at most one per step, so the resulting polynomial has total degree at most $2D+2$.

The necessary changes of basis are
\begin{align}
 28Y_2&=x\big((3-27x^2)G_0+(8x^2-2x)Y_0+(7-35x)Y_1\big),\label{mx:seven}\\
 G_1&=(19x-11)G_0/14-xY_0/7+Y_1/2.\notag
\end{align}
For a reproducible derivation, form the three equations
\[
 [2(2x-1-h)(x-1-2h)h^j]_{x-1}
       =[2h^2(h-1)^j]_x,\qquad j=0,1,2.
\]
They follow by shifting the right index by one, with the factors at the upper boundary accounting for the two parities. Reduce powers at both arguments by the preceding rule, using $x-1$ as parameter on the left. For clarity, the three reduced rows on the left are the coefficients of $1,h,h^2$ in the indicated polynomials after the substitutions
\[
 h^3\ \mapsto\
 -\big((5y^2-13y-2)h^2+(-6y^3+4y^2)h+y^4-y^3\big)/8,
\]
and, before this substitution, $h^4\mapsto h^4-(a(h)(h+1)-b(h)h)/12$ with parameter $y$. The same substitutions apply on the right. Solving for $G_0,G_1,G_2$ gives
$3x(3x-1)(3x+1)G_0=(8x^3-2x^2)Y_0-(35x^2-7x)Y_1-28Y_2$
and the second relation in \eqref{mx:seven}. One may work over $\Q(x)$ since only sufficiently large integer arguments are needed.

For the digit $ph+i$ above $h$, write its fine summand divided by $t(x,h)$ as the aligned multiplier times the quotient of the shifted factorials for the increment $i$. For $i=0$ there is no latter factor. For $0<i<p$ collect the multiples of $p$ separately. Besides unit linear factors and a constant power of $p$, the remaining factor is
\[
 B(h)=\frac{(x-h)^2(x-2h)}{(2x-h)(2x-2h-1)}
\]
times a polynomial. Indeed the two falling numerators of lengths $i,2i$ give $2x-h,2x-2h$ in the denominator and also $2x-2h-1$ when $2i>p$. The reciprocal factorials give $(x-h)^3(x-2h)$ and also $x-2h-1$ in that last case. This last factor sets the summand to zero beyond the fine support, as does $x-2h$ at the other endpoint.

For any polynomial $P(h)$ divide it by $x-1-2h$ with remainder $P((x-1)/2)$. The quotient part uses
\[
 [B(h)(x-1-2h)P(h)]_x=[2h^2 P(h-1)]_x .
\]
The remaining part uses $[B]_x=2((2x-1)G_0-G_1)$ from the factorial ratio at $x-1$. These operations introduce no prime denominator. In particular summing the three fine moments with multipliers $(ph+i)^j$, $j=0,1,2$, gives restricted rows on $(A(x),Z(x),H(x)/x)$. The only apparent denominator $1-3x$ disappears. In \eqref{mx:seven} the coefficient of $G_0$ contains $1-3x$, and in $[B]_x$ its coefficient is $(9x-3)/7$ after eliminating $G_1$. For the output use \eqref{mx:seven} at $px$ to recover $Z(px)$, with possible denominators powers of $x$ and $3px+1$. The factorial reduction loses at most $D/4+O(1)$ at input degree $D$ and has output degree at most $2D+O(1)$ before the fixed rational changes. The last unit denominator has a convergent geometric expansion on a larger disc.

Consequently $X(px)=B_*(x)(X(x)^{\mathsf t},H(x)/x)^{\mathsf t}$ for all sufficiently large integers $x$, with meromorphic coefficients whose only possible pole in the disc is zero. Bounded frame inverses at successive heights and bounded outputs remove this pole. The second line of \eqref{mx:seven} says that the enlarged column advances under a block lower triangular matrix with upper block $K(x)$ and last diagonal entry $2x/(x+1)$. Intertwining follows by advancing the input by one and the output by $p$ and using frame independence after clearing denominators. Thus the last column $W$ of $B_*$ satisfies, for $V(x)=xW(x)$,
\[
 V(x+1)=K_p(x)V(x)/2.
\]
Since $V(0)=0$ and $K_p$ is regular at every nonnegative integer, $V$ vanishes at every such integer and therefore identically. This gives the two-coordinate transfer.

\subsection{Reflection in the summation index for \texorpdfstring{$s_{18}$}{s18}}

Now set
\[
 t(x,h)=(-1)^h\frac{(2h)!(2x-2h)!(2x-3h-1)!}
 {h!^3(x-h)!^3(x-3h)!},\qquad u=x-2h,
 \quad 0\le h\le\lfloor x/3\rfloor .
\]
Here $A(x)=[3u]_x$ by the addition of the two adjacent binomials in the proof of Lemma~\ref{oo:coopersign}. With
\[
 a(h)=-(2h+1)(x-h)^2\prod_{j=0}^2(x-3h-j),\qquad b(h)=a(x-h),
\]
the ratio is $a(h)/b(h+1)$. Put $\Delta P=a(h)P(h+1)-b(h)P(h)$. Thus $[\Delta P]_x=0$ by telescoping. The leading term of $\Delta h^j$ is $54(j+3)h^{j+5}$. Polynomial reduction to degree four in $h$ increases total degree to at most $2D+2$ and loses at most $v_p((D+2)!)$ at input degree $D$. Reflection $h\mapsto x-h$ preserves the difference space, taking $\Delta P$ to $-\Delta(P(x+1-h))$. Therefore the unique reduced representative of an odd class is a combination of $u,u^3$. We will prove oddness in the quotient, without reflecting the actual interval of summation.

Put $D_0=(2x-2h-1)(2x-3h-1)(2x-3h-2)$. Directly
\[
 \frac{t(x-1,h)}{t(x,h)}=\frac{(x-h)^2(x-3h)}{2D_0}.
\]
For sufficiently large $x$ this ratio includes the zero at an omitted endpoint. To reduce the lower scalar use the identity
\begin{align*}
 \frac{3(u-1)(x-h)^2(x-3h)}{2D_0}
 &=\frac{27u^3+3ux^2(8x+3)}{8x(4x-1)(4x+1)}+\Delta P,\\
 P(h+1)&=\frac{3(-6h+8x-3)}{2x(4x-1)(4x+1)D_0}.
\end{align*}
It follows by multiplying by the denominators. Hence
\begin{equation}\label{mx:eighteen}
 27[u^3]_x=-8x^2(4x+1) Z(x)-x^2(8x+3) A(x).
\end{equation}

We give details of the reduction for digit multipliers, since here rational functions of the index occur. In $\Q(x)[h]$, $a(h)$ and $D_0$ are coprime. For a numerator $F$ take $G$ the remainder of $F/a$ modulo $D_0$ and subtract $\Delta P$ with $P(h+1)=G(h)/D_0(h)$ from $F/D_0$. This leaves a polynomial since $D_0(h-1)$ divides $b(h)$. The operation has fixed possible denominators in $x$, dividing a constant times $\operatorname{Res}_h(a,D_0)$, by using a fixed Bezout identity. The resultant is a product of linear factors. For sufficiently large integers $x$ every denominator in the summation interval and at its two boundary terms is nonzero. At total degree $D$ division by $D_0$ has integral coefficients at $p\ge5$ because its leading coefficient is a unit, and the coefficient of $h^i$ has degree at most $3-i$ in $x$. Thus this preliminary reduction increases total degree and valuation loss by fixed constants only, after clearing the fixed denominator.

For clarity, oddness after this operation can be tested in the quotient by \emph{rational} differences. If $\Delta P$ is polynomial and $P\in\Q(x)(h)$, then $P$ is polynomial. Indeed in any orbit of finite poles differing by integers, a first and last pole would require roots of $a$ and $b$ differing by an integer. The two lists
\[
 -1/2,\ x,\ x/3,\ (x-1)/3,\ (x-2)/3
 \quad\hbox{and}\quad
 x+1/2,\ 0,\ 2x/3,\ (2x+1)/3,\ (2x+2)/3
\]
preclude this. The argument also holds with coefficients in the completion of the rational Gauss field in $x$.

For the two fine moments use the multipliers
\[
 F_i(x,h)=\rho(x,h)\left(\prod_{j=0}^{i-1}
 \frac{a_{px}(ph+j)}{b_{px}(ph+j+1)}\right)(px-2ph-2i)^l,
 \qquad l=1,3,\quad 0\le i<p .
\]
Here the subscripts denote the parameter in the polynomials, and $\rho=t(px,ph)/t(x,h)$ denotes the aligned unit-factorial expression, including the factor $1/p$ from the factorial ending in $-1$. We have $\rho(x,x-h)=\rho(x,h)$. Indeed the only nonsymmetric pair in its logarithm is $g(2x-3h)-g(x-3h)$ and $g$ is odd. At each $i>0$ the possible index denominators outside the unit series divide $D_0$. More explicitly put $v=\lfloor2i/p\rfloor$ and $w=\lfloor3i/p\rfloor$. Removing multiples of $p$ from the consecutive product leaves, up to unit factors and constants, the quotient
\[
 \frac{(2h+1)^v(x-h)^2\prod_{j=0}^w(x-3h-j)}
 {(2x-2h-1)^v\prod_{j=1}^w(2x-3h-j)} .
\]
This includes the factors giving zero beyond the fine support.

The aligned term $F_0$ is odd under reflection. For $i>0$ one has
\begin{equation}\label{mx:paired}
 F_i(x,h)=-\frac{a(h)}{b(h+1)} F_{p-i}(x,x-h-1).
\end{equation}
Indeed the full product of $p$ consecutive ratios is $a(h)\rho(x,h+1)/(b(h+1)\rho(x,h))$. The identity holds as a rational-series identity by the factorial formulas, or by clearing denominators and using the density of integer pairs strictly inside the support. Reversal of the last $p-i$ ratios replaces each by the inverse reflected ratio. The final odd power changes sign. Consequently $F_i(x,h)+F_{p-i}(x,x-h)$ equals $\Delta P$ with $P(h+1)=F_i(x,h)/a(h)$.

To justify this argument for infinite series, work over the completed rational Gauss field in $x$. Each multiplier has the form of a series of polynomials in $h$ divided by a fixed polynomial with unit leading coefficient in that field. Truncate by input total degree. Fixed polynomial division is continuous on these series when the divisor is monic with Gauss-integral coefficients. Thus each rational-series expression splits into a series of polynomials and a proper rational fraction. In the preceding difference identity, after subtracting the preliminary reductions for both terms, the difference of the two sides is a polynomial series. The proper fraction of the resulting primitive must vanish by the finite-pole argument above, since its difference is rational and belongs to the Tate algebra in $h$ and all its possible poles are Gauss-integral. Polynomial reduction then annihilates the difference by passage to the limit. Indeed every discarded tail has order at least $3D/5-O(1)$ at input degree $D$, with degree in $h$ at most $D+O(1)$, and the loss in reducing the difference is at most $(D+O(1))/4$. This proves oddness of the reduced class.

We obtain both fine moments as meromorphic rows on $(A,Z)$ by \eqref{mx:eighteen}. Applying that formula at $px$ recovers $Z(px)$. The only possible poles on the unit disc are a fixed finite set of rational points. The rows are overconvergent after multiplication by fixed denominators. As with $s_7$, the two-column independence test gives \eqref{mx:inter} meromorphically and removes any pole at zero.

In fact there is no pole on the disc. Within a pole orbit under translation by one, the last pole must belong to
$\mathcal S=\{-1,0,-1/\kappa,1/\kappa-1\}$ by writing $T(x)=K_p(x)^{-1}T(x+1)K(x)$. The first must lie in $\mathcal S+1$ by the forward equation. The only possibility is a single pole at zero, already excluded. Division by a removable factor $x-a$, $|a|_p\le1$, preserves a positive coefficient slope by the divided-difference formula. The other linear factors have inverses of slope at least one. This completes the construction for $s_{18}$.

\subsection{Fourth powers and a growing family of apparent poles}

For $s_{10}$ use $t(x,h)=\binom xh^4$ as in Lemma~\ref{oo:coopersign}. Work over the completed Gauss field in $x$. For the moment brackets use the polynomial quotient by
\[
 \Delta_x P=(x-h)^4P(h+1)-h^4P(h).
\]
The leading coefficient at $P=h^j$ is $j-4x$ in degree $j+3$, always a Gauss unit. Thus the projection to degree two in $h$ has norm at most one and extends to the Tate algebra in $h$. Reflection preserves the difference space. With $u=h-x/2$, the even part has basis $1,u^2$. The two representatives for the balanced column are
\[
 C_x=\left(1,-\frac{20u^2+x^2}{4x^2}\right)^{\mathsf t}.
\]
Indeed $(1-4x)(x-h)^4$ differs from $-x^3(20u^2+x^2)/4$ by a difference, by expanding $\Delta_x(h-5x/2)$. Also $[(x-h)^4]_x=x^4 A(x-1)$. Thus $[C_x]_x=X(x)$ in actual summation.

For a polynomial in the fine index define the digit descent
\[
 \mathcal D_x F=\sum_{i=0}^{p-1} \rho(x,h)
 \prod_{j=1}^i\left(\frac{p(x-h)-j+1}{ph+j}\right)^4 F(ph+i),
 \qquad \rho=\exp(4g(x)-4g(h)-4g(x-h)).
\]
Fine parameters in $F$ are evaluated at $px$. The image of an even representative is even in the quotient. Indeed the paired relation \eqref{mx:paired} holds with plus sign, $a(h)=(x-h)^4$, $b(h)=h^4$. The difference primitive now lies directly in the Tate algebra as every positive digit supplies $(x-h)^4$. The descent annihilates fine differences. Summing the telescoping fine terms leaves
\[
 \mathcal D_x(\Delta_{px}P)=p^4\Delta_x\big(\rho(x,h)P(ph)\big).
\]
The endpoint identity uses the full product of $p$ digit steps, as in the preceding case. Both identities extend by continuity in $h$. Define $T(x)$ over the Gauss field by reducing $\mathcal D_x C_{px}$ on the two representatives $C_x$.

Here we must establish the intertwining before specializing this Gauss field calculation at any integer. Define the lowering map from parameter $x$ into parameter $x+1$ by multiplication by $w_x(h)=(x+1-h)^4/(x+1)^4$. It sends differences to differences since
$w_x\Delta_x P=\Delta_{x+1}(w_x P)$. It sends even classes to even classes since reflection replaces $w_xP(h)$ by $h^4P(h-1)/(x+1)^4$ for even $P$ at parameter $x$. The two representatives satisfy
\[
 w_x C_x=K(x)^{-1}C_{x+1}
\]
in this quotient. Indeed both sides have rational reductions, and their actual sums at every sufficiently large integer agree by the recurrence. The two-column independence test forces equality of the reduced rows. The lowering map repeated $p$ times at the fine level therefore gives $K_p(x)^{-1}$. It commutes with descent, in the precise sense
\[
 w_x(h)\,\mathcal D_x F
 =\mathcal D_{x+1}\left(
     \prod_{j=0}^{p-1} w_{px+j}\, F\right).
\]
This is the factorial ratio for decreasing the fine upper argument by $p$ at fixed lower index, termwise. Clearing the fixed denominators and using integer pairs with $0<h<x$ proves it as an analytic identity. Apply it to $C_{px}$ and reduce on $C_{x+1}$. The result is $T(x)K(x)^{-1}=K_p(x)^{-1}T(x+1)$, as desired.

For a rational approximation $T_D$ truncate the numerators of the two descended representatives, after multiplication by $x^2$, at total degree $D$, symmetrize in $h,x-h$ and reduce. Its Gauss error has order at least $3D/5-O_p(1)$. The only possible poles away from zero are simple poles at
\[
 a=j/4,\qquad 1\le j\le D,\quad j\ \text{odd}.
\]
Indeed even powers of $u$ of degree at least four reduce using
$\Delta_x(h-(x+1)/2)^j$ with odd $j$, and the successive divisors $j-4x$ occur at most once each on any path. Degree counted jointly in $x,h$ increases by at most one per step before division by $j-4x$. Even on bringing all terms to a common denominator the numerator degree is at most $2D+O(1)$. At zero there is no pole. The reduction of $u^{2l}$ for $l\ge1$ has constant coefficient divisible by $x^2$ in the local ring at zero. Indeed every difference used has value divisible by $x^4$ at $u=0$, and its pivot is nonzero at zero. The coefficient of $u^2$ is multiplied by $x^2$ on passage to $C_x$. Finally the input numerator at $u=0$ is divisible by $x^2$ degree by degree, by the aligned formula and the factor $(x-h)^4$ in every positive digit.

Here is the quantitative removal of all these poles. Write $r_a$ for the matrix of residues, taking it to be zero at missing poles. Form the error
\[
 \mathcal E_D(x)=T_D(x)-K_p(x)^{-1}T_D(x+1)K(x).
\]
By the exact Gauss intertwining this has order at least $3D/5-O_p(1)$. A common denominator in the disc consists of
\[
 \prod_{\substack{-3\le j\le D\\j\ {\rm odd}}}(x-j/4)
\]
and a fixed product of factors at $0,-1,-1/4,-3/4$ with bounded multiplicities, up to units. At each positive $a=j/4$ the residue $e_a$ therefore has order at least
\[
 3D/5-\frac{D}{2(p-1)}-O_p(\log(D+2)).
\]
Indeed after removing the factor $x-a$, evaluation of the arithmetic progression product gives two factorials times units, with the two arguments summing to at most $D/2+2$. Each fixed remaining factor costs at most a constant times $\log_p(D+4)$. This use of Gauss precision is valid after clearing all disc poles, because the resulting restricted numerator can be evaluated anywhere in the disc.

Now
\[
 r_a=e_a+K_p(a)^{-1}r_{a+1}K(a).
\]
Iterate upwards until there is no pole. The loss for a product of $l$ steps is bounded by the valuation of
\[
 \prod_{i=0}^{l-1}(a+i+1)^3(a+i)^2
                     (4a+4i+1)(4a+4i+3),
\]
by the pole and Gauss bounds at the beginning of this section. Each progression contains at most $l/p^j+1$ terms divisible by $p^j$, and after clearing the unit denominator four its positive entries are bounded by $D+8$. Since $l\le D/4+1$, this costs at most $7D/(4(p-1))+O_p(\log(D+2))$. Thus, uniformly in $a$,
\[
 v_p(r_a)\ge
 \left(\frac35-\frac{9}{4(p-1)}\right)D-O_p(\log(D+2))
 \ge\frac{3D}{80}-O_p(\log(D+2)).
\]
Subtracting the partial fractions leaves a polynomial of degree at most $D+O(1)$, since the homogeneous degree increase at each pivot is canceled at infinity by the linear divisor. These polynomials converge to $T$ in Gauss norm. Indeed, let $P_D$ denote the polynomial so obtained and choose an integer $b\ge0$ independent of $D$ with $\deg P_D\le D+b$. Each simple fraction $(x-a)^{-1}$ has rational Gauss norm one. The ultrametric inequality gives
\[
 v_{\rm G}(T-P_D)\ge 3D/80-O_p(\log(D+2)).
\]
Here $v_{\rm G}$ is the additive Gauss valuation. The restricted series form a complete subspace for this norm, so the limit is a restricted series before we evaluate it at any point. For $j>b+1$ take $D=j-b-1$. The coefficient $[x^j]P_D$ is zero, and the estimate above gives $v_p([x^j]T)\ge j/40-C_p$ upon enlarging $C_p$ for the finitely many initial terms. All constants are effective. For example use the stated factorial bound, replace each progression count by $l/(p-1)+1+\log_p(D+8)$ and absorb the logarithmic term into $D/80$ plus its finite maximum excess.

For fixed positive integer $n$, evaluation at $n$ of the subtracted fractions costs at most $\log_p(4n+D)$ since $4n$ is even. Hence the same polynomials converge at $n$ to the original digit sums. Reduction of a polynomial at $n$ is legitimate because none of the odd pivots vanishes, and symmetrization preserves the actual sum. This proves $T(n)X(n)=X(pn)$ as well as overconvergence.

\subsection{Reflection and constants}

For all three constructions, equality at large integer arguments and the intertwining give equality at every positive integer by backwards propagation, since the steps are invertible there. In the two fixed-denominator constructions the estimates above give valuation at least $(3/5-1/4)D-O_p(1)$ for each reduced piece of degree at most $2D+O(1)$ after multiplying by a fixed polynomial. The denominators arising in the preliminary reduction are explicit fixed products of rational linear factors. Removing their interior roots by divided differences, and their exterior roots by geometric series, proves the coefficient bound in Theorem~\ref{mx:main} also in those cases.

The two independent columns at successive large even heights give $T(0)=\operatorname{diag}(1,\chi)$ by \eqref{mx:stable}. More precisely $X(pn)-\operatorname{diag}(1,\chi)X(n)$ tends to zero on those columns, and the inverses stay bounded. Since $D_p/D$ is a unit, $\det T$ has no zero on the disc. A zero would repeat by translation and accumulate in the disc, contradicting the value at zero. This also proves Tate invertibility by the one-variable preparation theorem.

Direct multiplication gives
\[
 J K(-1-x) J^{-1}=\frac{(x+1)^3}{x^3}D(x) K(x)^{-1}.
\]
Reversing $p$ factors proves the same identity for $K_p$ with $D_p$. Substitution in \eqref{mx:inter} and the determinant identity show that $\det T(x)J T(-x)J^{-1}$ obeys the same intertwining and has the same value at zero. For either matrix the equation at zero transports the first column of $K(0)$ to the first column of $K_p(0)$, namely it sends $X(1)$ to $X(p)$. Propagating gives equality on all positive columns, proving \eqref{mx:refl} by uniqueness.

By \eqref{main:scalar} one has $v_p(A(p^{a+1}m)-A(p^a m))\ge\lambda(a+1)$ for $m=1,2$. Thus the top row differs from $(1,0)$ by $O(x^\lambda)$. Indeed if the first nonzero difference row had degree $j<\lambda$, divide by $(p^a m)^j$ at both seeds and pass along even heights, contradicting bounded frame inverses. This completes the proof of Theorem~\ref{mx:main}, subject to verification of the uniform constant below.

\subsection{Uniform constants for coefficient recovery}

Here are explicit margins for the slope in Theorem~\ref{mx:main}. They are intended for complexity bounds. In all three cases one can take $C_p=200$.

For $s_{10}$ the truncation error before residue removal has order at least $3D/5-3$. Indeed clearing $x^2$ leaves at worst $p^{-2}$ in the fine moment, and passage to the two representatives costs at most $v_p(20)\le1$. The degree of the polynomial part of $T_D$ is at most $D$, by the total degree estimate at infinity and cancellation of the extra $x^2$ when changing basis. At positive poles the fixed denominator costs at most $7\log_p(D+8)$ for the powers $3,2,1,1$ from $K$ and $K_p^{-1}$. The seven progressions cost at most $7(D/4+1)/(p-1)+7\log_p(D+8)$ in total. Consequently the order of the error after removing the residues is at least
\[
 3D/80-6-14\log_p(D+8).
\]
Taking $D=j-1$ for $j\ge1$ gives the desired bound, since $14\log_5(D+8)-D/80<100$ by differentiation. At degree zero use $T(0)$.

For the other two rows clear the fixed denominators before estimating the Taylor coefficients. Here $D$ denotes the degree taken from the unit series, excluding the fixed rational factors. In $s_7$ the remaining factors including the output weight have degree at most six before multiplication by $B$, by the displayed digit formula. Reduction of the $B$ term uses division by $x-1-2h$ and then at most two additional powers of $h$. In $s_{18}$ the numerator with common denominator $D_0$ including its output weight has extra degree at most twelve by the digit formula. The inverse of $a$ modulo $D_0$ after multiplication by the resultant can be taken of degree at most two in $h$ with coefficient degrees at most $48$ in $x$, by the adjugate of the nine by nine Sylvester matrix. Taking remainders in $h$ preserves total degree. The resultant is
\[
 2916 x^3(x-2)(x-1)^2(x+1)^3(x+2)^2
      (4x-3)(4x-1)^2(4x+1)^2
\]
by multiplication at the roots of $D_0$. Its content and leading coefficient are units. Thus after the preliminary reduction the degree in $h$ is at most $D+20$ and total degree at most $D+80$. These bounds also cover $s_7$.

At most $D+20$ descending steps are needed, with pivot loss bounded by $v_p((D+22)!)$. In either row the remaining fixed changes of coordinates add at most twenty degrees after clearing denominators. They cost at most ten digits including the aligned factor, since the possible losses are from $1/7$ in \eqref{mx:seven}, $1/p$ in the aligned $s_{18}$ factor and at most $1/p^2$ in recovery of $Z(px)$. The nonaligned factorial shifts cost no further digits, since the numerator has at least as many multiples of $p$ as the denominator in the digit ratios. Consequently the cleared contribution has degree at most $2D+120$ and order at least $3D/5-(D+22)/4-10$. This implies the claimed slope with room to spare. In removing linear factors at interior roots division preserves this bound, and exterior factors $1+\kappa px$ have inverse of slope one. In particular the estimate is uniform in the numerical prime.

\hito{Arithmetic verification.}
The program \texttt{mixed.py} checks the balanced reflection, both $s_7$ eliminations, the $s_{10}$ and $s_{18}$ moment identities, and the resultant in the $s_{18}$ preliminary reduction. It also recomputes the scalar frames and verifies the moment relations and recurrences through $40$ in each row.

\section{The obstruction at five is absolute over the meromorphic field}\label{ob:sec}

A vanishing determinant after reduction would not rule out a rank-one interpolation in characteristic zero. In fact, for $(\eta)$ at five, even a single linear relation between different heights is impossible in the following coefficient field.

Let $E/\Q_5$ be any finite extension and let $\mathscr K=\operatorname{Frac}(E\langle x\rangle)$, with $\sigma g(x)=g(x+1)$. For $q=5^j$ with $j\ge0$ put
\[
 Y_q(n)=\binom{A(qn)}{A(qn-1)},\qquad P_q(x)=M_q(qx).
\]
In this section $c=125$, $e=3$, and $v(5)=1$. The variable in a coefficient is $n$, even for a sequence taken at $qn$.

\begin{theorem}\label{ob:main}
For every finite set of distinct heights $j\ge0$ the two entries of every $Y_{5^j}$, taken together, are linearly independent over $\mathscr K$ as sequence germs at positive integer infinity. In particular no single output coordinate at a new height can be a meromorphic linear combination of both coordinates at any finite collection of other heights.
\end{theorem}

\subsection{An irreducibility test by digit growth}

An invariant line would express the growth of a column along the integers in terms of a single scalar multiplier. Words made entirely of ones give a direct test of that prediction.

\begin{lemma}\label{ob:simple}
There are no nonzero $u\in\mathscr K^2$ and $h\in\mathscr K^\times$ satisfying $P_q(x)u(x)=h(x)u(x+1)$.
\end{lemma}
\begin{proof}
Suppose such a line exists. Clear denominators and divide out common zeros. By one-variable Weierstrass preparation each nonzero entry is a polynomial times a unit in the Tate algebra, so we can take $u$ analytic with no simultaneous zero on the closed geometric disc. This only changes $h$ by a shift quotient. The minimum of the valuations of the two entries at $n$ is uniformly bounded above and below, by compactness of $\Z_5$ and continuity of the maximum of their absolute values.

The rational identities
\[
 J_cP_q(-1-x)J_c^{-1}=c^qP_q(x)^{-1},\quad
 J_c=\begin{pmatrix}0&1\\1/c&0\end{pmatrix},\qquad
 \det P_q=c^q\frac{x^3}{(1+x)^3}
\]
follow from the single-step identities by reversing the product and telescoping the determinant. Thus $J_cu(-x)$ is another possible line, with multiplier $c^q/h(-1-x)$. One of the two choices has $u_1(0)\ne0$. Use that choice. The matrix $P_q(0)$ has first column $Y_q(1)\ne0$ and second column zero, because $L(0)$ has rank one and all subsequent factors are invertible. Hence $h$ is regular and nonzero at zero, and $Y_q(1)$ is a nonzero multiple of $u(1)$.

The factors of $P_q$ have no poles on the closed disc except the one at $-1$ of order at most three in the last factor. Indeed a nonzero integer $i<q$ has $v(i)<v(q)$. Likewise the inverse has no possible pole except zero, by the explicit single-step inverse. At any point use a locally invertible entry of $u(x+1)$ to bound the poles of $h$, and a locally invertible entry of $u(x)$ to bound those of $h^{-1}$. Thus
\[
 h(x)=\frac{h_0(x)}{(1+x)^a},\qquad 0\le a\le3,
\]
where $a$ is an integer and $h_0$ is a Tate unit. Its constant coefficient strictly dominates all others, hence $v(h_0(n))$ is constant, say $\lambda$. Iterating from one gives
\[
 v(Y_q(n))=(n-1)\lambda-a\,v(n!)+O_q(1).
\]
Here and below a vector has the minimum valuation of its entries. By \eqref{main:scalar}, $A(5^{r+j})\equiv A(1)=5\bmod 125$. Integrality of both entries now bounds $v(Y_q(5^r))$ on both sides. Legendre's formula $v(n!)=(n-s_5(n))/4$, with $s_5$ the sum of the base-five digits, forces $\lambda=a/4$. Consequently
\[
 v(Y_q(n))=\frac a4 s_5(n)+O_q(1).
\]

Take $n=(5^r-1)/4$. It has $r$ ones. At five every nonzero digit in this row is a vanishing digit. Indeed $A(1),\ldots,A(4)$ are all zero modulo five by the recurrence. Write the product at an integer $m$ in blocks for the digits of $m$ in increasing order of position, with the higher digits supplying the shift in each block. For every nonzero digit at position $i\ge1$, the matrix $B_{i,d}(5y)$ is zero modulo five by Theorem~\ref{oo:reduction}. A nonzero digit in position zero gives a zero first row modulo five, since $M_d(0)$ has zero second column. Zero digits give identities. Consequently $v(A(m))$ counts at least all nonzero digits. Thus $v(A(qn))\ge r$. The digits of $qn-1$ consist of $j$ trailing fours, a zero and $r-1$ ones for $r\ge2$, so $v(A(qn-1))\ge j+r-1$. This contradicts $r-1\le3r/4+O_q(1)$ for large $r$.
\end{proof}

\subsection{Separating different heights}

The determinant records the dilation even after a meromorphic change of basis. Together with simplicity this separates the observations coming from distinct heights.

\begin{proof}[Proof of Theorem~\ref{ob:main}]
Use the row space $\mathscr K^{1\times2}$ with invertible semilinear map $w\mapsto\sigma(w)P_q$. It is simple. An invariant row line would give an invariant column line by taking its kernel, contrary to Lemma~\ref{ob:simple}. Distinct $q,q'$ give nonisomorphic row spaces with these maps. An isomorphism given by right multiplication by $B$ would require $P_q B=\sigma(B)P_{q'}$. Translation and its inverse preserve the Gauss valuation, including on fractions, whereas the determinant identity would require $3q=3q'$.

A nonzero Tate function has finitely many zeros on the disc. Evaluation at positive integers therefore embeds $\mathscr K$ into sequences modulo eventual equality, and the shift on these germs is invertible. The map $w\mapsto(w(n)Y_q(n))_n$ is equivariant since $Y_q(n+1)=P_q(n)Y_q(n)$. It is nonzero by propagation from $Y_q(1)$, hence injective. Its simple images form a direct sum. Indeed if a new simple image meets a previous direct sum nontrivially, it is contained therein and one projection gives a nonzero map to a previous simple image, necessarily an isomorphism. This proves the claim.
\end{proof}

\begin{corollary}[Classification for the fifteen rows]\label{ob:dichotomy}
For $p\ge5$ the two-coordinate analytic transfer exists and is invertible on the closed unit disc for every row of \eqref{oo:table} except $(\eta)$ at five, using balanced coordinates in the three Cooper rows. In the exceptional case even an arbitrary finite number of earlier heights fails to give a meromorphic linear prediction.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{pos:main}, \ref{tr:main}, \ref{hom:main}, \ref{hu:main}, \ref{mx:main} and \ref{ob:main}. The change of coordinates for the Cooper rows is rational and invertible at every positive integer.
\end{proof}

\begin{corollary}[Affine relations on arbitrary residue discs]\label{ob:local}
The independence in Theorem~\ref{ob:main} persists after adjoining the constant sequence one and restricting to any progression $n=a+5^k m$, $0\le a<5^k$, over the meromorphic field in $m$. Thus even using separate meromorphic coefficients on the residue classes of a finite partition gives no affine prediction.
\end{corollary}
\begin{proof}
The constant sequence generates a simple image of dimension one, so the same direct sum argument applies. On a progression the recurrence gives
\[
 Y_q(a+5^k m)=M_{qa}(q5^k m)Y_{q5^k}(m).
\]
The prefactor has nonzero rational determinant and is invertible over the coefficient field. Absorb each such factor into the corresponding row in a putative relation. The shifted heights $j+k$ remain distinct. Theorem~\ref{ob:main} with the constant summand forces every new row and hence every original row to vanish. The argument also applies on any smaller open disc meeting $\Z_5$ by restricting to a closed residue disc and applying the identity principle.
\end{proof}

\section{Algebraic independence for arbitrary dilations}\label{fre:sec}

We strengthen the obstruction by passing to the completion for the Gauss valuation. The distinction between the coefficient field and its completion is essential. In the completion two invariant directions exist. Over the original field even the unordered pair cannot descend.

\begin{theorem}\label{fre:main}
In row $(\eta)$ at five, fix distinct positive integers $d_1,\ldots,d_t$ and arbitrary integer shifts $b_1,\ldots,b_t$. For every finite $E/\Q_5$ the $2t$ sequences
\[
 A(d_i n+b_i),\qquad A(d_i n+b_i-1)\qquad (1\le i\le t)
\]
are algebraically independent over $\mathscr K=\operatorname{Frac}(E\langle x\rangle)$ as sequence germs. The conclusion holds on each residue disc with meromorphic coefficients in its own coordinate.
\end{theorem}

We give the details without assuming a Galois correspondence for difference equations. A difference space over a field with automorphism $\sigma$ means a finite dimensional vector space with a bijective $\sigma$-semilinear map. All invariant subspaces below are linear over the indicated field. Stability under the map implies stability under its inverse by dimension.

\subsection{The two slopes}

Write $P_d(x)=M_d(dx)$, $Y_d(n)=(A(dn),A(dn-1))^{\mathsf t}$ for any positive $d$. On $V_d=\mathscr K^2$ use the column action
\[
       \Phi_d v=P_d(x)^{-1}\sigma(v),\qquad \sigma(x)=x+1 .
\]
The row action is its dual, $w\mapsto \sigma(w)P_d$. Let $\mathscr H$ denote the completion of $\mathscr K$ in the Gauss valuation. Translation preserves this valuation and extends to an automorphism of $\mathscr H$. A line over $\mathscr H$ on which the action in a basis is $a\sigma$ has slope $v(a)$. A change of basis does not change the slope. A nonzero map of lines respecting the actions therefore forces equal slopes.

\begin{lemma}\label{fre:split}
Over $\mathscr H$, $V_d$ is the direct sum of lines of slopes $0$ and $-3d$.
\end{lemma}
\begin{proof}
First let $d=q=5^j$. The entries of $P_q=\left(\begin{smallmatrix}a&b\\c'&d'\end{smallmatrix}\right)$ are integral for the Gauss valuation, $a$ is a unit, and $b,d'$ have positive valuation. For $j>0$ use the reduction of the full step in Theorem~\ref{oo:reduction}, noting that $U_1(x)$ is nonzero as a rational function modulo five. For $j=0$ these facts follow directly from $L(x)$. Write $\mathcal O_{\mathscr H}$ for the valuation ring. The function
\[
 z\ \longmapsto\ \sigma^{-1}\left(\frac{c'+d'z}{a+bz}\right)
\]
maps this complete ring to itself and contracts distances by $|125^q|_5$ since $\det P_q=125^q x^3/(1+x)^3$ and both denominators in a difference are units. At its fixed point, $P_q(1,z)^{\mathsf t}=(a+bz)(1,\sigma z)^{\mathsf t}$. Thus $\Phi_q$ has a line of slope zero.

In a basis adapted to this line the action is
$\left(\begin{smallmatrix}\alpha&\beta\\0&\gamma\end{smallmatrix}\right)\sigma$
with $v(\alpha)=0$ and $v(\gamma)=-3q$. For a complementary invariant vector $(w,1)^{\mathsf t}$ the equation is
$w=(\alpha/\gamma)\sigma(w)+\beta/\gamma$.
Again the right hand side is a contraction, now on the complete field. This proves the splitting.

For $d=mq$ with $5\nmid m$, put $x=my$. Substitution identifies the disc fields and their completions isometrically and transports $\sigma^m$ to the unit shift in $y$. The product of the $m$ consecutive matrices beginning at $my$ is $M_{qm}(qmy)=P_d(y)$. Thus $\Phi_d$ is the transported $m$-th iterate of $\Phi_q$, multiplying both slopes by $m$.
\end{proof}

\subsection{Simplicity of the adjoint actions}

Let $\mathfrak g_d$ be the trace-zero endomorphisms of $V_d$ with the action $C\mapsto\Phi_d C\Phi_d^{-1}$. This is a three-dimensional difference space. The trace pairing $\operatorname{tr}(CD)$ is nondegenerate and is carried to its translate under the action.

\begin{lemma}\label{fre:adj}
The $\mathfrak g_d$ are simple over $\mathscr K$ and pairwise nonisomorphic for distinct positive $d$.
\end{lemma}
\begin{proof}
First consider $q=5^j$. An invariant plane would give an invariant line by the trace pairing. If a line is generated by $C\ne0$, then $\Phi_q C\Phi_q^{-1}=hC$ for some $h\in\mathscr K^\times$. When $\det C=0$, the one-dimensional kernel is invariant in $V_q$, contrary to Lemma~\ref{ob:simple}. Otherwise $\sigma(\det C)=h^2\det C$. At every geometric point of the closed unit disc the order of $\det C$ thus has the same parity as at its translate by one. Only finitely many orders can be nonzero by Weierstrass preparation. Each translation orbit is infinite, so all orders are even. Factoring numerator and denominator into monic polynomials and Tate units shows $-\det C$ is a square after a finite extension of the constant field. Indeed the polynomials in the reduced quotient have only even multiplicities, while a unit is a constant times $1+u$ with $|u|_{\rm G}<1$ and $1+u$ has a binomial square root.

The two distinct eigenlines of $C$ are now defined over the extended disc field and are permuted by $\Phi_q$. They cannot be exchanged. In the splitting of Lemma~\ref{fre:split}, the only invariant lines for $\Phi_q^2$ are the two coordinate lines, since the slopes for the square are distinct. Each is already preserved by $\Phi_q$. Consequently there is an invariant line over the extended disc field, again contradicting Lemma~\ref{ob:simple}, which holds over every finite constant extension.

For general $d=mq$ the completed adjoint splits into three lines of slopes $-3d,0,3d$ by Lemma~\ref{fre:split}. In particular the different adjoints are nonisomorphic, since an isomorphism would have to preserve these slopes. For simplicity, first work in the original coordinate for $q$. A subspace invariant under the $m$-th iterate of its adjoint becomes over $\mathscr H$ a sum of a subset of the three lines, as the slopes remain distinct for that iterate. Indeed a subspace of a direct sum of simple difference spaces is semisimple. To see this choose a maximal set of summands whose direct sum is disjoint from the subspace. Every remaining summand is simple and therefore contained in the sum of this complement and the subspace. Projection along the complement exhibits the subspace as a sum of simple images. When the summands are pairwise nonisomorphic each image occupies just its own summand. Hence our subspace is stable under the first iterate as well. Stability descends to $\mathscr K$ since it is an inclusion tested after a field extension. Simplicity for $q$ and substitution $x=my$ complete the proof.
\end{proof}

\subsection{Mixed monomials and coincident slopes}

Different monomials can have the same total slope. To distinguish their multidegrees we use the separate trace-zero actions on the variable pairs.

\begin{lemma}\label{fre:tensor}
Take a finite list of rank-two difference spaces over a characteristic-zero valued difference field with isometric automorphism. Suppose their trace-zero adjoints are simple and pairwise nonisomorphic, and that over the completion each original space splits into two lines with distinct rational slopes. In a direct sum of spaces
\[
        \mathcal P_{\mathbf m}
          =\bigotimes_{i=1}^t\operatorname{Sym}^{m_i}(V_i^\vee)
\]
indexed by finitely many distinct vectors $\mathbf m\in\Z_{\ge0}^t$, every invariant subspace is the direct sum of some of the displayed summands.
\end{lemma}
\begin{proof}
Call the full sum $\mathcal P$, the subspace $W$, and the induced semilinear action $\Phi$. On polynomials on $\bigoplus_i V_i$ let $\rho$ denote the differentiated contragredient action of $\bigoplus_i\mathfrak{gl}(V_i)$. In coordinates it sends $C$ to the derivation $f(v)\mapsto-df_v(Cv)$. On the summands of $\mathcal P$ it satisfies
\[
 \Phi\rho(C)\Phi^{-1}=\rho((\Phi_i C_i\Phi_i^{-1})_i),
\]
as is checked on linear functions and then by the product rule. Consider the Lie algebra
\[
 \mathfrak h=\{C:\rho(C)W\subset W\}.
\]
This is a difference subspace. Its formation commutes with completion since it is the kernel of the linear map to $\operatorname{Hom}(W,\mathcal P/W)$.

Over the completion use the splitting bases. The monomials form a direct sum of difference lines, with slope equal to the sum of their individual dual slopes with multiplicity. By the semisimplicity argument in Lemma~\ref{fre:adj}, $W$ after extension is a sum of subspaces within single slope spaces. Indeed every simple image has nonzero coordinate projections only onto isomorphic lines. This allows arbitrary coincidences between sums of slopes. The tuple of diagonal endomorphisms with entries the two original slopes in each factor acts by $\rho$ on each monomial by its slope. These rational numbers are taken as scalars in the base field. Thus the tuple lies in the completed $\mathfrak h$.

Its projection to each trace-zero factor, by subtracting half the trace, is nonzero. Therefore the projection of $\mathfrak h$ onto the sum of all trace-zero adjoints is surjective by simplicity and pairwise nonisomorphism. We used the full endomorphism spaces first because the scalar parts of the tuple may act differently in different multidegrees. Commutators now eliminate these parts. As every trace-zero two-by-two matrix is a sum of commutators of trace-zero matrices, taking commutators of lifts shows
\[
                    \bigoplus_i\mathfrak{sl}(V_i)\subset\mathfrak h.
\]

For clarity, the last representation-theoretic step is elementary. In any pair of polynomial variables $u,v$ the operators $E=u\partial_v$, $F=v\partial_u$, $H=u\partial_u-v\partial_v$ preserve $W$. The operator $H^2+2H+4FE$ acts on degree $m$ by $m(m+2)$, by checking $u^a v^{m-a}$. These scalars distinguish the nonnegative degrees in characteristic zero. Polynomial interpolation separately in each such operator therefore projects onto each multidegree while preserving $W$. Within one multidegree interpolation in the $H$ operators separates monomials. From any one monomial, repeated applications of the $E$ and $F$ in individual pairs generate all the others with nonzero multipliers. Thus the intersection with each summand is either zero or the full summand.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{fre:main}]
First take all $b_i=0$. For any finite choice of multidegrees the kernel of evaluating these polynomials at $(Y_{d_i}(n))_i$ in sequence germs is invariant. In fact evaluation of the translated polynomial is the translate of the evaluation, by $Y_d(n+1)=P_d(n)Y_d(n)$. Lemmas~\ref{fre:split}--\ref{fre:tensor} show that a nonzero kernel contains a full summand. For any multidegree the monomials cannot all vanish eventually because each $Y_d(n)$ is nonzero for every $n\ge1$, by invertible propagation from $(A(1),1)^{\mathsf t}$. There are only finitely many monomials to consider, so their thresholds for eventual vanishing can be replaced by a common one. This proves injectivity.

For a shift $b\ge0$ the new pair is $M_b(dn)Y_d(n)$. For $b<0$ it is $M_{-b}(dn+b)^{-1}Y_d(n)$ for sufficiently large $n$. Each rational transformation is invertible over $\mathscr K$, and substitution is an automorphism of the polynomial ring. On $n=a+5^k m$ the dilations become $5^kd_i$, still distinct, and the shifts become $b_i+d_ia$. Applying the result in the variable $m$ proves the assertion.
\end{proof}

In particular any identity between finitely many translates at one fixed dilation reduces by the recurrence to a polynomial identity in the two adjacent entries. Across distinct dilations the same reduction generates all polynomial identities. The result concerns identities on an entire tail in a residue disc. It does not address infinitely many isolated zeros of a given polynomial expression.

\section{Polynomial cost recovery from short recurrence products}\label{alg:sec}

We reconstruct a transfer from the recurrence with bit cost polynomial in the numerical prime $p$ and the requested precision. The two ingredients are an exact second column obtained from a fixed Taylor order, and the annihilation of low-degree polynomials by forward differences. The algorithm recovers the \emph{entire} transfer matrix.

\subsection{The hypotheses and the two columns}

Use the matrices $M_n(x)$ of Section~\ref{oo:sec}. In a homogeneous row with $p\nmid c$ put $E=I$ and $k=e$. In the three mixed rows put $E(x)=\operatorname{diag}(1,(1-\kappa x)/x)$ and $k=2$, as in Section~\ref{mx:sec}. Throughout $p\ge5$. The integer $k$ in this section is a vanishing order, independent of the tower height. Write
\[
 \mathcal K_n(x)=E(x+n)M_n(x)E(x)^{-1}.
\]
Thus in the mixed notation $\mathcal K_p(px)=K_p(x)$. The needed hypotheses on a transfer $T(x)=\sum_{i\ge0} T_i x^i$ are
\begin{align}
 \mathcal K_{pn}(px)T(x)&=T(n+x)\mathcal K_n(x)\quad(n\ge1),
       &T(0)&=\operatorname{diag}(1,\chi),\label{alg:identity}\\
 v_p(T_i)&\ge \lambda_* i-C_*,&\lambda_*&>0,\quad C_*\ge0 ,
 \label{alg:bound}
\end{align}
where the matrix valuation is the minimum entry valuation and the bounds are given effectively. The identity follows by telescoping the one-step intertwining equation. We require $T_{12}(x)=O(x^k)$, also a consequence of \eqref{alg:identity} as seen below. Put $\mathfrak b=[x^k]T_{12}(x)$.

\begin{theorem}[Effective reconstruction]\label{alg:main}
Given \eqref{alg:identity}--\eqref{alg:bound}, a precision $h\ge1$ and the row, one can recover a polynomial representing $T$ coefficientwise modulo $p^h$. No period is required as an additional input. With rational bounds in \eqref{alg:bound} the bit cost is polynomial in $p,h,\lceil1/\lambda_*\rceil,1+\lceil C_*\rceil$ and the bit lengths of the two bounds. In particular the cost is polynomial in $p,h$ for the transfer bounds of Theorems~\ref{pos:main}, \ref{tr:main},~\ref{hom:main}, \ref{hu:main} and \ref{mx:main}.
\end{theorem}

The homogeneous application covers the eight rows in Sections~\ref{pos:sec} and~\ref{tr:sec} and $\mathrm B,\mathrm D,\mathrm F$. For $(\eta)$ at $p\ge7$ the additional input is Theorem~\ref{hu:main}, with the unmodified homogeneous coordinates and $\lambda_*=1/3$, $C_*=50$. The algorithm by itself does not construct a transfer or establish its slope. It makes no assertion for the singular case $p\mid c$. In the mixed application the balanced change of basis and the value of $\mathfrak b$ must be taken in the same normalization.

\begin{proof}
For every positive integer $n$, expand the columns as
\[
 \mathcal K_n(x)=
 \big(X_n+O(x),\quad x^k Y_n+O(x^{k+1})\big),
 \qquad H_n=(X_n,Y_n).
\]
These are rational data. The first column at zero is the vector of scalar values in the relevant coordinates. For the vanishing order in the second column use the first recurrence step. In the homogeneous case its upper right entry is $-c x^e/(1+x)^e$. In the mixed case the right factor $E(x)^{-1}$ changes the upper right entry to $-d x^2(1+\kappa x)/(1+x)^3$. The remaining factors are regular at zero. In particular the second column of the right side in \eqref{alg:identity} vanishes to order at least $k$. On the left the first component of $X_p$ is $A(p)$ and the vector $X_p$ is nonzero, so the second column there forces $T_{12}(x)=O(x^k)$. For nonvanishing and invertibility more generally the coefficient of $x^k$ in the determinant gives
\[
 \det H_n=
 \begin{cases}
 c^n/n^e &\text{in homogeneous coordinates},\\[2mm]
 \displaystyle\frac{d(1-\kappa n)}{n(n!)^3}
              \prod_{r=1}^{n-1}R(r)&\text{in mixed coordinates}.
 \end{cases}
\]
Indeed $\det M_n(x)=\prod_{r=0}^{n-1}R(r+x)/(r+1+x)^e$, with $e=3$ in the second case. Both formulas are nonzero in $\Q$, even when the mixed determinant has nonzero $p$-adic valuation.

Taking the first column at zero and the degree-$k$ term of the second column now gives
\begin{equation}\label{alg:frame}
 T(n)H_n=H_{pn}\begin{pmatrix}1&\mathfrak b\\0&p^k\chi\end{pmatrix}.
\end{equation}
No derivatives of $T(n+x)$ enter the second equation because the column multiplying it has no terms below degree $k$. Thus $T(n)=R_n+\mathfrak b\,G_n$, where
\[
 R_n=H_{pn}\operatorname{diag}(1,p^k\chi)H_n^{-1},
 \qquad G_n=\frac{X_{pn}\big(-(X_n)_2,(X_n)_1\big)}{\det H_n}.
\]
Both matrices are computed exactly, with no inversion modulo $p$. In particular for a homogeneous row
\begin{equation}\label{alg:G}
 T_{12}(n)=(R_n)_{12}+\mathfrak b\,G(n),\qquad
 G(n)=(G_n)_{12}= n^e c^{-n}A(pn)A(n).
\end{equation}

\hito{Precision needed in the samples.}
Choose
\[
 D=\max\left(0,\left\lceil\frac{h+C_*}{\lambda_*}\right\rceil\right),
 \quad L=h+v_p(D!),\quad
 l=\max\big(\{0\}\cup\{-v_p(G_n):1\le n\le D+1\}\big).
\]
It suffices to compute $\mathfrak b$ modulo $p^H$ for $H=L+l$. Equation \eqref{alg:frame} then gives all samples at $1,\ldots,D+1$ to absolute precision $L$. Polynomial interpolation at these nodes loses at most $v_p(D!)$ in power coefficients. Indeed the Lagrange denominator at the node $j$ is, up to sign, $(j-1)!(D+1-j)!$, dividing $D!$. Equivalently use the Newton basis $\binom{x-1}{i}$ with forward differences at one.

The extra digits in $L$ are needed for errors in independently rounded samples. The omitted analytic tail itself costs no additional digits. For a monomial $x^r$, $r>D$, the interpolant is its remainder on division by the monic polynomial $\prod_{j=1}^{D+1}(x-j)$, so all its power coefficients are integers. Since $v_p(T_r)\ge h$ for $r>D$ and these valuations tend to infinity, the series of interpolated tails converges in $p^h\Zp[x]_{\le D}$ by linearity and completeness. This proves the asserted coefficientwise precision, including degrees above $D$.

\hito{An explicit bound on the extra precision.}
In fact $l=0$ in homogeneous coordinates and
\[
 l\le 2\left\lfloor\log_p\big(\kappa(D+1)+1\big)\right\rfloor
\]
in the balanced coordinates. The columns $X_n,X_{pn}$ are integral by Section~\ref{oo:sec}, after the indicated rescaling of the lower coordinate. Thus $-v_p(G_n)\le v_p(\det H_n)$. The homogeneous determinant has nonpositive order. In the mixed case write
\[
 \det H_n=\frac{d^n f(n)}{n^4}\prod_{r=1}^{n-1}
     \frac{(1-\kappa r)(1+\kappa r)}{r^2}.
\]
For each $q=p^a$, $a\ge1$, count solutions to $1-\kappa r\equiv0\bmod q$ up to $n$ and to $1+\kappa r\equiv0\bmod q$ up to $n-1$. Each count is at most $\lfloor(n-1)/q\rfloor+1$. Subtracting the two factorial counts leaves at most two. No power $q>\kappa n+1$ contributes and the extra denominator $n^4$ can only lower the result.

\hito{Recovering the homogeneous constant by finite differences.}
Let $\Delta f(n)=f(n+1)-f(n)$. For every positive integer $N$ and positive integer $j$ the coefficient bound gives
\begin{equation}\label{alg:diff}
 v_p(\Delta^N T_{12}(j))\ge\lambda_* N-C_* .
\end{equation}
Indeed monomials of degree less than $N$ are annihilated, and all remaining monomials have integral differences. We construct a sufficiently large $N$ at which $\Delta^N G(j)$ has order at most one.

Take $j=1$ except in $(\gamma)$ at five where $j=2$. Thus $G(j)$ is a unit, by the first digit and the scalar Lucas congruence. For $a\in\{1,2,3\}$ and $t\ge1$, reduction of $(z-1)^{a p^t}$ modulo $p$ gives
\begin{align*}
 \Delta^{a p^t}G(j)
 &\equiv\sum_{i=0}^a(-1)^{a-i}\binom ai G(j+i p^t)\\
 &\equiv G(j)\,\Delta^a F(0)\pmod p,
 \qquad F(i)=A(i)^2 c^{-i}.
\end{align*}
Here $A(j+i p^t)\equiv A(j)A(i)$ by Lucas, $A(pn)\equiv A(n)$, and $c^{p^t}\equiv c$. Choose the \emph{first} $a\ge1$ in this list for which $F(a)\ne1\bmod p$. Then $\Delta^a F(0)\equiv F(a)-1\ne0$ since all earlier values are one. To check existence directly, the recurrence gives the following gcds of $A(a)^2-c^a$, $1\le a\le3$.
\[
\begin{array}{c|rrrrrr|rrrrrr}
 &\mathrm A&\mathrm B&\mathrm C&\mathrm D&\mathrm E&\mathrm F&
 (\gamma)&(\alpha)&(\delta)&(\varepsilon)&(\eta)&(\zeta)\\\hline
 \gcd&12&18&144&10&16&36&24&48&72&192&100&36
\end{array}
\]
The only failure with $p\nmid c$ is $\mathrm D$ at five.

In this case put $N=5^t$, $t\ge2$, $j=1$. For $0<i<5^t$ the valuation of $\binom{5^t}i$ is $t-v_5(i)$, by writing it as $(5^t/i)\binom{5^t-1}{i-1}$ and using Lucas. The only interior terms contributing modulo $25$ have $i=l'5^{t-1}$, $1\le l'\le4$. For each such term $G(1+i)\equiv G(1)\bmod5$, since the four values $A(l')=3,19,147,1251$ have squares congruent to $(-1)^{l'}$. Replacing all interior values by $G(1)$ therefore costs zero modulo $25$. On the other hand the two-digit formula of Section~\ref{oo:sec}, at the low digit one gives
\[
 A(1+5^t)\equiv A(1)A(5^{t-1})\equiv9\pmod{25},
\]
and the same holds after multiplying that index by five by the scalar vertical congruence. In \eqref{alg:G} the power $n^2$ is one modulo $25$ at $1+5^t$, while $c^{-5^t}=-1$. It follows that
\[
 \frac{G(1+5^t)}{G(1)}\equiv-9\pmod{25},\qquad
 \Delta^{5^t}G(1)\equiv-10G(1)\pmod{25}.
\]
The latter has valuation exactly one. This argument even works without using the stronger assertion $\mathfrak b=0$ already available for this row.

Take the least allowed $t$ with $N=a p^t$ satisfying $\lambda_* N-C_*\ge H+1$, using $a=1$ for the exceptional row. Equations \eqref{alg:G} and \eqref{alg:diff} give the exact rational approximation
\[
 {\displaystyle
 \mathfrak b\equiv-\frac{\Delta^N R_{12}(j)}
                        {\Delta^N G(j)}\pmod{p^H}.}
\]
Here $R_{12}(n)=(R_n)_{12}$. Even the worst denominator consumes only the one extra digit reserved above.

\hito{Recovery in the balanced rows from valuation records.}
Here $(G_n)_{12}$ gives $G(n)=A(pn)A(n)/\det H_n$. This argument requires no period evaluation. It applies to any family with this determinant, $\kappa=3$ or $4$, $p\nmid d\kappa A(1)$, the Lucas congruence and one digit $a$ satisfying
\begin{equation}\label{alg:good}
       \lfloor p/\kappa\rfloor<a\le p-2,\qquad p\nmid A(a).
\end{equation}
We verify this criterion below. Write $m=a(p+p^2+\cdots+p^s)$, $n=1+m$, $s\ge1$. Lucas gives $p\nmid A(n)A(pn)$. We have
\[
 \det H_n=\frac{d^n(1-\kappa n)(1+\kappa m)}{n^4}
        \prod_{l=0}^{m-1}\frac{-(1+\kappa l)(\kappa-1+\kappa l)}{(l+1)^2}.
\]
For $q=p^i$, $i\ge1$, each full block of $q$ indices contributes equally many numerator and denominator multiples of $q$. In the final block of length $m\bmod q$ there is no denominator multiple. The earlier numerator root in $0,\ldots,q-1$ is $\lfloor q/\kappa\rfloor$ since $q\equiv\pm1\bmod\kappa$. For $2\le i\le s+1$ the length is at least $ap^{i-1}>q/\kappa$. Thus $v_p(G(n))\le -s$ since $p\nmid n$.

Let $N_0=\max(2,\lceil(H+C_*+1)/\lambda_*\rceil+1)$ and $s=1+2\lfloor\log_p(\kappa N_0+1)\rfloor$. By the determinant bound $v_p(G(j))>-s$ for $j\le N_0$. Search for the first $n_*$ with $v_p(G(n_*))\le-s$. This exists before or at $1+a\sum_{i=1}^s p^i<p^{s+1}\le p^2(\kappa N_0+1)^2$. In $\Delta^{n_*-1}G(1)$ the final term has coefficient one and strictly smaller valuation than every other term. Consequently
\[
 \mathfrak b\equiv-\frac{\Delta^{n_*-1}R_{12}(1)}
                           {\Delta^{n_*-1}G(1)}\pmod{p^H}
\]
by \eqref{alg:diff}. A negative valuation of the denominator improves the precision.

\hito{Existence of the digit.}
In this paragraph alone write $p=\kappa h+\epsilon'$ with $\epsilon'=\pm1$ and $B=p-h$. Take $a=B-1$. One has $B-1>\lfloor p/\kappa\rfloor$ for all $p\ge5$ by these formulas. Put $l_j(Y)=A(j)/p+D(j)Y\bmod p$ for digits with $p\mid A(j)$. We give the details of the endpoint test.
The two nonzero roots of $R$ modulo $p$ are $h,B$. We show that $A(B),\ldots,A(p-1)$ vanish modulo $p$ and that for $0\le j<h$,
\begin{equation}\label{fi:mirror}
 l_{p-1-j}(Y)=\chi(1-\kappa(1+Y))\frac{(j!)^3 A(j)}{\prod_{i=1}^jR(i)}
 \quad\text{in }\mathbb F_p[Y].
\end{equation}
Use the edge congruence \eqref{oo:short} with $i=1$. It gives
\[
 A(p-1)\equiv p\chi(1-\kappa)\pmod{p^2}
\]
and hence $\vp(A(p-1))=1$. The recurrence ending at $p$ implies $R(p-1)A(p-2)\equiv0\bmod p$. If $h>1$ the factor is a unit, and the recurrence propagates the vanishing backwards as long as $R$ at the current index is a unit. This reaches $B$ using $R(B+1)$. For $h=1$ the desired interval already consists of the last digit.

Let $W_j=l_{p-1-j}(Y)$ for $0\le j<h$. The shifted recurrence at $p-1-j$ and shift $pY$ can be divided by $p$ and reduced modulo $p$ for $0\le j<h-1$. At $j=0$ the forward term vanishes since $(p+pY)^3U_p(pY)$ is divisible by $p^3$ on the natural scale. The reversed relation is
\[
 R(j+1)W_{j+1}=Q(j)W_j-j^3W_{j-1},
\]
where the last term is taken as zero at $j=0$. Here we used $Q(-1-j)=-Q(j)$ and $R(-1-j)=-R(1+j)$. Multiplying $A(j)$ by $(j!)^3/\prod_{i=1}^jR(i)$ produces precisely this recurrence. The initial value $W_0$ from \eqref{oo:short} proves \eqref{fi:mirror}.

Suppose $A(h)\equiv0\bmod p$. The vector at $h$ is nonzero because the recurrence is invertible up to that index, so $A(h-1)\not\equiv0$. Since $R(h)\equiv0$, the same recurrence forces $A(j)\equiv0$ for all $j\ge h$ up to $p-1$. Take the special shift $z=-p/\kappa$, so $R(h+z)=0$ exactly. The shifted values $U_j(z)$ are divisible by $p$ for $h\le j\le B$ because their denominators are units at this shift. The reduced values $U_j(z)/p$ on this interval therefore follow the original recurrence from index $h$, and at index $h$ the backward term disappears even after division.

The continuant on indices $h,\ldots,B-1$ has odd length $B-h=p-2h$. Its diagonals are $Q(j)$ and its link products at internal links are $j^3R(j)$. Reversal modulo $p$ negates each diagonal and preserves each link product since the reflected indices are $p-1-j$ on diagonals and $p-j$ on links. Therefore the continuant is zero. Indeed in the expansion over disjoint links the number of unused vertices is always odd. Equivalently reversal negates the value while preserving the expansion. The recurrence from $h$ now gives $U_B(z)/p\equiv0$, since all cleared factors $(h+1)^3,\ldots,B^3$ are units. But \eqref{fi:mirror} at $j=h-1$ gives
\[
 U_B(-p/\kappa)/p\equiv l_B(-1/\kappa)
 =\chi(2-\kappa)\frac{((h-1)!)^3 A(h-1)}{\prod_{i=1}^{h-1}R(i)}\ne0 .
\]
This contradiction proves $A(h)\not\equiv0\bmod p$. The vector immediately after the step at $h$ now has nonzero second coordinate. All intervening steps through $B-1$ are invertible, so the pair at $B$ is nonzero. As $A(B)\equiv0$, we obtain $A(B-1)\not\equiv0$ as well.
This proves \eqref{alg:good} in the three rows.

\hito{Bit bounds.}
The matrices $H_n$ are computed by multiplying rational polynomial matrices truncated through order $k\le3$ with their common denominator. For instance before the endpoint changes one can use the single denominator $\prod_{j=1}^n(j+x)^e$ from $M_n(x)$. The endpoint changes add only a fixed number of rational factors of bounded degree, regular at zero in the product since $n>0$. The truncated integer numerators and denominators have $O((n+1)\log(n+2))$ bits. Indeed each factor has a fixed number of entries and retained coefficients of size polynomial in $n+1$, so multiplication increases the logarithmic height by $O(\log(n+2))$ per step. Taylor division to fixed order and the two by two inverse use only a bounded number of further rational operations. Thus each sample $R_n,G_n$ has bit length $O((pn+1)\log(pn+2))$. This also bounds the negative valuations used for $l$ at $n\le D+1$, and shows that $H$ is polynomially bounded in the stated parameters.

In the homogeneous branch the chosen $N$ is at most
\[
 3p^2+p(H+C_*+1)/\lambda_* .
\]
The largest index of the recurrence needed here is at most $p(j+N)$ in addition to $p(D+1)$ for interpolation. Binomial coefficients of order $N$ have $O(N+1)$ bits, and even the product of all rational denominators in the difference has bit size bounded by the sum of their bit lengths. In the mixed branch the first record $n_*$ occurs by $p^2(\kappa N_0+1)^2$, so the same bounds apply with this polynomial sample length. Finally the interpolation denominators divide $D!$. These estimates prove the asserted bit complexity for the supplied bounds.

For the homogeneous rows treated in Theorems~\ref{pos:main}, \ref{tr:main} and~\ref{hom:main}, one may use $\lambda_*=3/4$ and $C_*=1$, since $j-v_p(j!)\ge3j/4$. Reflection gives the same slope in the second row, as the exponential of $x\log(c^{p-1})$ has this coefficient bound without constant loss. In the mixed rows use $\lambda_*=1/40$. We spell out the uniformity in $p$ of the additive allowance in Theorem~\ref{mx:main}. In the fixed-denominator reductions the degrees and the number of nonunit linear factors extracted from any digit quotient are bounded independently of $p$, since each argument changes by at most a fixed multiple of $p$ across one digit. The remaining unit factors obey the same coefficient slope regardless of their number. The fixed rational changes of basis and the fixed resultants have bounded valuation losses, with possible explicit powers of $p$ of bounded exponent. Their coefficients have bounded degrees in $p$, so a nonzero polynomial value has valuation at most its degree plus an absolute constant by its ordinary magnitude. The sums over digits do not worsen a lower bound on valuation. In the moving-pole reduction the additional progression errors are bounded by a fixed multiple of $1+\log_p(D'+8)$ at input degree $D'$ by the progression counts of Section~\ref{mx:sec}. Each such logarithm may be replaced by $\log_5(D'+8)$ before absorbing the total logarithmic loss into $D'/80$ plus its finite maximum excess. Thus the effective allowance can be chosen bounded independently of $p$ for these three fixed recipes. This completes the proof.
\end{proof}

\begin{remark}
Recovering $R_i=p^{-i}e_1^{\mathsf t}T_i$ in the homogeneous convention through degree $J$ to precision $h$ uses the theorem with precision $h+J$. The mixed convention in Section~\ref{mx:sec} already uses the unscaled coefficients. All bounds concern polynomial cost in $p$ as a number, and give no polylogarithmic estimate in $p$. The same recovered transfer is used at every height. For instance, with $C_0^*=1+\lceil C_*\rceil$ and $y$ any integral element, the approximating series at $p^b y$ agrees with $T(0)$ modulo $p^h$ once $b\ge h+C_0^*$, since each positive degree $i$ then has order at least $(b+\lambda_*)i-C_*$. In particular no sample index needs to increase with the height for the recovery of the transfer coefficients themselves. Evaluating a separate seed-dependent matrix is a distinct task.
\end{remark}

\section{An analytic family for all shifted coefficients}\label{pos:height}
We return to the logarithmic companion. Replacing the index by $p^r n$
also rescales the shift, so differentiating a formula for unshifted
values alone would miss a factor of $p^r$. We keep the two endpoints
of the shifted product until the change of scale has been made.
This gives one interpolation from which the constant and linear
coefficients can both be read.

The change of height is a contraction in the argument of the transfer.
We first give a criterion in arbitrary rank for replacing an analytic
matrix along this contraction by its value at the origin. The criterion
includes spectra with different valuations and specifies exactly which
finite set of equations can obstruct the reduction.

\subsection{Reduction to a constant matrix}

Let $F$ be a finite extension of $\Q_p$, with $|p|_p=p^{-1}$. For
a matrix $T(x)=\sum_{i\ge0}T_i x^i$ over $F$ put $D=T_0\in
\operatorname{GL}_N(F)$. Write $\lambda_1,\ldots,\lambda_N$ for
the eigenvalues of $D$ in a splitting field and set
\[
 \omega=\max_{a}v_p(\lambda_a)-\min_b v_p(\lambda_b),
 \qquad m=\lfloor\omega\rfloor .
\]
In this section $D$ denotes the constant matrix. We continue to write
$D(n)$ for the logarithmic correction.

\begin{theorem}[Finite equations for analytic reduction]\label{pos:gauge}
Assume $T,T^{-1}$ converge on a disc centered at zero. There exists
an invertible analytic matrix $G$ with analytic inverse on the same
disc such that
\begin{equation}\label{pos:constant}
  G(0)=I,\qquad G(px)T(x)=D G(x)
\end{equation}
if and only if, with $G_0=I$, the following simultaneous linear system
in $G_1,\ldots,G_m$ is consistent over $F$:
\begin{equation}\label{pos:jet}
  D G_i-p^iG_iD=\sum_{j=0}^{i-1}p^jG_jT_{i-j},
           \qquad 1\le i\le m .
\end{equation}
Each solution extends uniquely. For $P(x)=\sum_{i=0}^m G_i x^i$ the
extension is
\begin{equation}\label{pos:lim}
 G(x)=\lim_{r\to\infty}
  D^{-r}P(p^r x)T(p^{r-1}x)\cdots T(px)T(x).
\end{equation}
The error in the Gauss norm on each closed subdisc centered at zero
is $O(p^{-r(m+1-\omega)})$. If $\lambda_a/\lambda_b\ne p^i$
for every pair and every $i\ge1$, existence and uniqueness are automatic.
\end{theorem}

\begin{proof}
Coefficient comparison gives \eqref{pos:jet} at every positive degree.
Over a splitting field triangularize $D$. On matrix units $E_{ab}$ the
operator $H\mapsto DH-p^i HD$ has diagonal entries
$\lambda_a-p^i\lambda_b$ and other terms with a smaller first index
or a larger second index. Order the units by increasing first index and
decreasing second index. This proves triangularity and invertibility
unless a displayed diagonal entry vanishes. Such a vanishing would
imply $i\le\omega$. This proves necessity and formal uniqueness with
a prescribed initial polynomial $P$.

For analytic existence fix a radius $R>0$ for which both series
converge in the Gauss norm $\|\cdot\|_R$, taking the maximum over
entries. We will use
\begin{equation}\label{pos:spread}
 \|D^{-r}\|\,\|D^r\|\le C p^{r\omega}\qquad (r\ge0).
\end{equation}
Indeed, after a fixed change of basis over a splitting field,
the powers of a Jordan block $\lambda I+N_0$ have terms
$\lambda^{\pm r}\binom{\pm r}j\lambda^{-j}N_0^j$ with $0\le j<N$.
The binomial coefficients are integers, so apart from fixed constants
only $|\lambda^{\pm r}|_p$ enters the bound.

Put $H_0(x)=I$, $H_r(x)=T(p^{r-1}x)\cdots T(x)$ for $r\ge1$, and
$G^{(r)}(x)=D^{-r}P(p^r x)H_r(x)$. The polynomial need not be
invertible on the entire disc. For all sufficiently large $r$,
$\|P(p^r x)-I\|_R<1$, so $P(p^r x)^{-1}$ exists with norm at most
one. Set $B(x)=P(px)T(x)-DP(x)$. The equations through degree $m$
give $B=O(x^{m+1})$ and
$\|B(p^r x)\|_R\le p^{-r(m+1)}\|B\|_R$. Direct multiplication gives
\[
 G^{(r+1)}=(I+C_r)G^{(r)},\qquad
 C_r=D^{-(r+1)} B(p^r x)P(p^r x)^{-1}D^r .
\]
By \eqref{pos:spread}, $\|C_r\|_R=O(p^{-r(m+1-\omega)})$. Eventually
$I+C_r$ and its inverse have norm at most one and differ from $I$
by at most $\|C_r\|_R$. Thus $G^{(r)}$ and its inverse are eventually
bounded, and their successive differences satisfy the same decaying
estimate up to a fixed factor. Completeness and the ultrametric
triangle inequality give convergence, inverse limits and the asserted
error bound. The limits agree on common subdiscs.

Iterating $P(px)T(x)\equiv DP(x)\bmod x^{m+1}$ gives
$G^{(r)}\equiv P\bmod x^{m+1}$ for every $r$. Passing to the limit in
$G^{(r)}(px)T(x)=D G^{(r+1)}(x)$ proves \eqref{pos:constant}.
This also proves the last assertion by the triangularity already shown.
\end{proof}

For example, take $D=\operatorname{diag}(p,1)$ and $T(x)=D+xE_{12}$.
Both $T$ and its inverse are polynomial. At $i=1$ the $(1,2)$ entry
of the left side of \eqref{pos:jet} is zero, while the right side has
entry one. The finite equations are essential even in rank two.

\subsection{One power series for each height class}

Write $\mathcal K_n(x)=E(x+n)M_n(x)E(x)^{-1}$. We use only
\begin{equation}\label{pos:iterate}
 \mathcal K_{pn}(px)=T(x+n)\mathcal K_n(x)T(x)^{-1},
 \qquad D=T(0)=\operatorname{diag}(1,\chi),\quad \chi=\pm1 .
\end{equation}
The first identity follows by telescoping the corresponding one-step
identity. In particular the argument applies to both choices of $E$
in all rows and primes with an analytic transfer as above.

Let $h$ be the order of $D$, so $h=1$ or $2$. Fix $n\ge1$ and set
$\nu=v_p(n)$, $s=\lfloor\log_p n\rfloor$, $x=p^s X$. Work over the
Banach algebra $\mathcal B=\Zp[[X]][1/p]$ of formal series with
bounded coefficients, with the supremum norm. This permits a single
error bound for every coefficient of $X$.

\begin{corollary}[Simultaneous analytic interpolation]\label{pos:family}
Suppose $T,T^{-1}$ converge for $|x|_p<p^b$ with $b>0$.
Let $G$ be as in Theorem~\ref{pos:gauge} and put
\[
 W_n(X)=G(x+n)\mathcal K_n(x)G(x)^{-1}.
\]
For $0\le a<h$ the matrix
\begin{equation}\label{pos:familyformula}
 \mathcal F_{n,a}(z,X)=G(z(x+n))^{-1}
                 D^a W_n(X)D^{-a}G(zx)
\end{equation}
is a power series in $z$ over $\mathcal B$ converging for
$|z|_p<p^{b+\nu}$. For all $r\ge0$ with $r\equiv a\pmod h$,
\[
  \mathcal F_{n,a}(p^r,X)=\mathcal K_{p^r n}(p^r x).
\]
In particular the entry $(1,1)$ interpolates the shifted
solution $U_{p^r n}(p^{r+s}X)$. Its coefficients at $X^0$
and $X^1$ give $A(p^r n)$ and $p^{r+s}D(p^r n)$ respectively.
At $z=0$ this entry equals $(W_n)_{11}$ for every class.
\end{corollary}

\begin{proof}
Since the eigenvalues are units, $m=0$ in Theorem~\ref{pos:gauge}.
In $M_n(x)$ the denominators are products of powers of $x+j$ with
$1\le j\le n$. Because $v_p(j)\le s$, the geometric expansion of
$(x+j)^{-1}$ at $x=p^sX$ has bounded coefficients. The same applies
to the additional denominators $x+n$ and $1-\kappa x$ from $E$.
Thus $\mathcal K_n(x)$ belongs to $\operatorname{Mat}_2(\mathcal B)$.
Both $x$ and $x+n$ have norm at most $p^{-\nu}$, which gives the
stated convergence after the two substitutions.

Equation \eqref{pos:constant} gives $H_r(y)=G(p^r y)^{-1}D^r G(y)$
in the notation of the proof above. Iterating \eqref{pos:iterate}
yields $H_r(x+n)\mathcal K_n(x)H_r(x)^{-1}$. Substitution proves
the formula. Both diagonal changes of coordinates defining
$\mathcal K_n$ preserve the first entry of the first column.
At $z=0$, $G(0)=I$ and diagonal conjugation preserves this entry too.
\end{proof}

In the seven rows of Theorem~\ref{pos:main} there is a useful integral
estimate. Every coefficient of degree $i$ in $G,G^{-1}$ has valuation
at least $B_p(i)$. Indeed $P=I$ in \eqref{pos:lim}. For the finite
products and their inverses the claim follows from the bound for
$T,T^{-1}$, the integrality of all powers of $D$, and subadditivity
of $B_p$. It passes to the limit. Thus, with $v_{\mathcal B}$ the
infimum of coefficient valuations and the minimum over entries, one has
\begin{equation}\label{pos:familybound}
 v_{\mathcal B}([z^i]\mathcal F_{n,a})\ge
 v_{\mathcal B}(W_n)+\nu i+B_p(i).
\end{equation}
The two endpoint degrees add to $i$, and each factor of $x+n$ or $x$
contributes at least $\nu$.

\subsection{Recovering the limit from several heights}

The interpolation parameter tends to zero along each height class. Its values at several consecutive points of that class give a higher precision approximation to the limit.

\begin{corollary}\label{pos:extrapolate}
Write $\mathcal F=\sum_{i\ge0}F_i z^i$ for any matrix of
Corollary~\ref{pos:family}. Fix $r\ge0$ in its height class and $L\ge1$.
Set $z_j=p^{r+hj}$ and
\[
    w_j=\prod_{\substack{0\le k<L\\k\ne j}}\frac{-z_k}{z_j-z_k},
        \qquad 0\le j<L .
\]
The weights are integral, and
\[
 v_{\mathcal B}\left(\mathcal F(0)-\sum_{j=0}^{L-1}w_j\mathcal F(z_j)\right)
 \ge Lr+h\binom L2+\inf_{i\ge L}v_{\mathcal B}(F_i).
\]
For the seven rows the last infimum can be replaced on the right by
$v_{\mathcal B}(W_n)+\nu L+B_p(L)$.
\end{corollary}
\begin{proof}
Since $v_p(z_j-z_k)=r+h\min(j,k)$ for $j\ne k$, one gets
$v_p(w_j)=h\binom{L-j}2$. Lagrange interpolation at zero is exact
for all polynomials of degree less than $L$. For $i\ge L$ divide
$z^i$ by the monic polynomial $\prod_{j=0}^{L-1}(z-z_j)$ over $\Zp$.
The remainder interpolates the values of $z^i$ at the nodes.
The error at zero is therefore divisible by $\prod_j z_j$.
Summation using convergence in $\mathcal B$ gives the estimate, and
\eqref{pos:familybound} gives its final form.
\end{proof}

\section{The fifths in the sporadic sequence}\label{eta:section}

For the row $(\eta)$ the first correction can be read from a sum over an interval of length one fifth of a complete block. The two interior cuts distinguish the character that survives in the transfer.

\subsection{A character of conductor five}

The factor for $(\eta)$ comes from an interval of reciprocal cubes.
Throughout this section $p\ge7$. The letter $T$ now denotes a formal variable. Write $\xi(j)=(j/5)$, extended by zero on multiples of five. For these primes put
\begin{equation}\label{eta:kappa}
 K_p=\xi(p)\big(F_3(2/5)-F_3(1/5)\big)
     =\frac{125}{2}\xi(p)L_p(3,\xi\omega_p^{-2}).
\end{equation}
Here $F_3$ is the continuous extension to $\Zp$ of $n\mapsto\sum_{1\le u<n,\ p\nmid u}u^{-3}$, whose existence is justified in Section~\ref{eta:local}, and $\omega_p$ denotes the Teichm\"uller character. We will prove both the special-value normalization and the following finite evaluation, where the star excludes multiples of $p$,
\begin{equation}\label{eta:finite}
 K_p\equiv \xi(p)^{1-r}
      \sum_{p^r/5<u<2p^r/5}^{*} u^{-3}\pmod{p^r}.
\end{equation}

Let $U_n(z)$ be the solution with $U_{-1}=0,U_0=1$ of
\[
 (n+1+z)^3 U_{n+1}(z)=(2x+1)(11x(x+1)+5)U_n(z)-125x^3 U_{n-1}(z),
 \qquad x=n+z .
\]
Use $A(n)=U_n(0)$, $D(n)=[z]U_n(z)$ and $J_2(n)=[z^2]U_n(z)$. Set
\[
 L=\lfloor\log_p(3m)\rfloor,\quad t=p^L T,\quad Z=m+t,\quad
 q=p^r,\quad P=p^{r-1},\quad N=Pm,\quad X=PZ .
\]
Here $m\ge1$, $r\ge1$. All coefficientwise claims about actual recurrence solutions in this section take place modulo $T^3$.

\begin{theorem}[The three initial coefficients for $(\eta)$]\label{eta:main}
For $p\ge7$,
\begin{equation}\label{eta:mainlaw}
 {\quad
 U_{pN}(qt)-U_N(Pt)
 \equiv q^3 K_p Z^3 U_{N-1}(Pt)
 \pmod{p^{4r},\,T^3} .\quad}
\end{equation}
The edge satisfies
\[
 U_{pN-1}(qt)\equiv\xi(p) U_{N-1}(Pt)\pmod{p^r,\,T^3}.
\]
Consequently the normalized difference at height $r+1$ is congruent to $\xi(p)$ times the normalized difference at height $r$ modulo $(p^r,T^3)$, where at each height we divide by the cube of the corresponding power of $p$. For $m=1$ and $e=v_p(K_p)<\infty$, all three coefficients on the left of \eqref{eta:mainlaw} have valuation exactly $3r+e$ if $r>e$.
\end{theorem}

\subsection{The rational factorial expression}

We use the identification in \cite[Theorem~6.3, the second recurrence jet for $(\eta)$]{PM}. We recall the full normalization, since a factor of five in it will affect the bad prime. For $n\ge0$, $x=n+z$ and $0\le i\le5n+1$, put
\begin{align*}
 G_n(i;z)&=\frac{4}{\binom{4z}{3z}}\binom{4x-i}{3x},
 & B_n(k;z)&=(-1)^k\binom{x}{k}^{3},\\
 S_n(z)&=\frac15\sum_{k=0}^n B_n(k;z)
 \big(G_n(5k;z)+G_n(5k+1;z)\big).
\end{align*}
Binomial coefficients in dependent arguments are first read as gamma quotients, then simplified as rational germs in $z$. In particular
\begin{equation}\label{eta:G}
 G_n(i;z)=4\binom{4n}{3n}
 \frac{P_{4n}(4z)}{P_{3n}(3z)P_n(z)}
 \prod_{j=0}^{i-1}\frac{x-j}{4x-j},
 \qquad P_b(v)=\prod_{j=1}^{b}(1+v/j).
\end{equation}
Products with a removable singularity are simplified before evaluation. The external identity is $S_n(z)=U_n(z)+O(z^3)$, including $S_0=1$. We only invoke the identity to pass from the rational expression to the actual recurrence. The all-degree argument below concerns $S_n$.

We give the integrality details. At height $a\ge0$ set $n_a=p^am$, $z_a=p^at$, $x_a=p^a Z$. In local formulas with that height implicit we write $G(i),B(k)$, and
\[
 A_*(l)=\prod_{i=1}^{l}(1-x_a/i)^3,\quad
 W_a(l,b)=A_*(l)G(5l+b+1),\quad
 0\le l<n_a,\quad 0\le b\le4 .
\]
We also use $A_*(n_a)$ when needed. All these expressions are integral in $\Zp[[T]]$. Indeed $B$ is integral by Vandermonde as detailed in Section~\ref{eta:local}, and the factors of $A_*$ are integral since $v_p(i)\le a+L$. Write $c=4n_a-i$, $b'=3n_a$. At $c\ge b'$ the expression for $G$ is
\[4\binom c{b'}P_c(4z_a)/(P_{b'}(3z_a)P_{c-b'}(z_a)).\]
At $c=-u-1$ it is
\[(-1)^{b'}\binom{b'+u}{b'}P_{b'+u}(-z_a)/(P_{b'}(3z_a)P_u(-4z_a)).\]
All denominator products have integral inverses with constant one. In each numerator of length $w$ the binomial coefficient cancels every excess denominator. For each $j>a+L$ both $b'$ and $w-b'$ are less than $p^j$, and the valuation of the binomial contains the term $\lfloor w/p^j\rfloor$. Adding these terms covers precisely $\sum_{i=1}^w\max(0,v_p(i)-a-L)$. Finally, for $0\le c<b'$ put $v=b'-c-1$. The expression is
\[
 4(-1)^v z_a\frac{c!\,v!}{b'!}
       \frac{P_c(4z_a)P_v(-z_a)}{P_{b'}(3z_a)}.
\]
Since $b'=c+v+1$, the contribution of each power of $p$ to the factorial loss is at most one, and only the first $a+L$ powers can contribute. This proves integrality, including the middle range of vanishing scalar terms. For the edge $S_{n_a-1}(z_a)$ the same proof uses the same scale. It gives integrality after multiplication by five in all cases.

\subsection{An exact formula for the aligned indices}

Write $h=r-1$, $z=Pt$, and use $G,B$ at height $h$. Let $g$ and $\gamma_b$ be the odd series and coefficients of \eqref{cub:gamma}. For $k=0,\ldots,N$ put
\begin{align*}
 J_k={}&g(4X)-g(3X)-g(X)-g(4z)+g(3z)+g(z)\\
 &+3\big(g(X)-g(X-k)-g(k)\big)\\
 &+g(X)-g(X-5k)-g(4X)+g(4X-5k),\\
 M_k={}&Z^3-t^3-6 Z^2 k/P+6 Z k^2/P^2 .
\end{align*}
The two fine summands at index $pk$ are each their respective coarse summands at $k$ times $\exp J_k$. To see the first line, split the three factorial products of the binomial at $4pX,3pX,pX$ into multiples and units. In a quotient with the same slopes at $pz$ the unit blocks give $g(4X)-g(4z)$ for the numerator and the analogous terms with minus signs in the denominator. This follows first for $z$ a nonnegative integer by the block product, then for the series by taking $z\to0$ along positive powers of $p$. All constant block factorials cancel. For ordinary binomials the same splitting gives $g(X)-g(X-k)-g(k)$. The last line comes from the unit factors of the product in \eqref{eta:G}. Both $5pk$ and $5pk+1$ include the same unit indices. The factors at multiples of $p$, including zero when present, are retained exactly in the coarse expression. This argument uses multiplication by a unit series, so it also applies at a zero of $G$.

The cubic part is especially simple. Dropping the common coefficient $\gamma_3$, it is
\[
 36(X^3-z^3)+9Xk(X-k)+15Xk(X-5k)-60Xk(4X-5k)
   =36P^3M_k .
\]
Since $\gamma_3=-p^3\mathfrak l_p/3$, its normalized contribution is $-12\mathfrak l_p M_k$. Denote $b=\min(h,v_p(k))$, using $v_p(0)=+\infty$. We have
\begin{align}
 J_k&\in p^{3+h+2b}\Zp[[T]],\qquad B(k)\in p^{3(h-b)}\Zp[T],\label{eta:ord}\\
 J_k+12q^3\mathfrak l_p M_k&\in p^{4+h+4b}\Zp[[T]].\label{eta:ord5}
\end{align}
For the second inclusion of \eqref{eta:ord} use $\binom Xk=X\binom{X-1}{k-1}/k$ at $k>0$. In each homogeneous bracket of $J_k$, the terms involving $k$ have a factor $X$ by oddness. The other terms have valuation at least their degree times $h$. Degrees at least seven have coefficient in $p^5\Zp$. At degree five use \eqref{cub:gamma} and, at $p=5$, divisibility of every bracket by five as a polynomial, by the Frobenius identity in characteristic five. This proves both estimates.

In $\exp J_k-1-J_k$ the order is at least $2(3+h+2b)$ by the factorial bound. After multiplying by $B(k)$ and dividing by $q^3$, the order is at least $3+2h+b$. The error from \eqref{eta:ord5} has order at least $1+h+b$. Consequently the aligned part of
\[
 \mathcal D=\frac{5(S_{pN}(p z)-S_N(z))}{q^3}
\]
is congruent modulo $p^r$ to
\begin{equation}\label{eta:align}
 -12\mathfrak l_p\sum_{k=0}^N B(k)(G(5k)+G(5k+1))M_k .
\end{equation}
Individual normalized summands are integral. The extra factor $5$ in $\mathcal D$ is deliberate.

\subsection{Descent on five intervals for \texorpdfstring{$p\ge7$}{p at least seven}}

We use the notation $\Delta b_j=b_{j+1}-b_j$ for functions of the cut index. For $v\ge1$, $Q=p^v$, let
\[
 D_{v,j}(l)=\sum_{\substack{1\le u<Q,\ p\nmid u\\\lfloor5u/Q\rfloor=j}}
         (Ql+u)^{-3}\qquad(0\le j\le4).
\]
For $a\in\Z$ define $H_a=F_3(\bar a/5)$ where $\bar a$ is the representative in $\{0,\ldots,4\}$, and $H_0=0$. Then
\begin{equation}\label{eta:kernel}
 D_{v,j}(l)\equiv H_{(j+1)Q}-H_{jQ}\pmod {p^v}.
\end{equation}
Indeed the full sum vanishes modulo $p^v$ by reflection. This is also the precision of the continuous primitive $F_3$ on an entire residue class modulo $p^v$: translate a block of length $p^v$ and pair the opposite units. At a cut $0<j<5$ we may therefore replace $\lfloor jQ/5\rfloor+1$ by $1-\overline{jQ}/5$ in the primitive. For odd exponent three the relation is $F_3(1-x)=F_3(x)$, by taking a first difference and evaluating at zero. Translation of the summands by $Ql$ has no effect at this precision. This proves \eqref{eta:kernel}, including both outer cuts. Subtracting the first two cuts proves \eqref{eta:finite}.

For completeness the special-value identity in \eqref{eta:kappa} follows by using $n_v=(p-1)p^v-2$ in the classical Kubota--Leopoldt formula \cite{KL} with the normalization of \eqref{ar:int}, now for the primitive even character and even interpolation indices. Now the characters $\xi$ and $\xi\omega_p^{-2}$ are even. Subtract $B_{n_v}(0)$ from each Bernoulli polynomial before dividing by $n_v$. The subtraction disappears in the character sum since $\sum_{a=1}^5\xi(a)=0$. The ordinary difference formula and uniform convergence on integer arguments, as detailed in Section~\ref{eta:local}, give $F_3(x)$ in the limit. Since $p\ge7$, we have $5^{n_v-1}=5^{-3}(5^{p-1})^{p^v}\to 5^{-3}$ in $\Zp$, while $\xi(p)p^{n_v-1}\to0$. Reflection gives
$\sum_a\xi(a)F_3(a/5)=2(H_1-H_2)$, proving the normalization.

For $i=pl+u$, $0\le u<p$, and $0\le j\le4$, stripping the multiples of $p$ in \eqref{eta:G} gives
\begin{equation}\label{eta:parent}
 W_a(i,j)\equiv W_{a-1}(l,\lfloor(5u+j)/p\rfloor)\pmod {p^a}
 \qquad(a\ge1).
\end{equation}
The product in $G$ runs through $5i+j$ inclusive. The unit factors are $1$ modulo $p^a$, and the same is true in $A_*$. The front factor in \eqref{eta:G} has ratio $1$ modulo $p^{3a}$ by the first line of $J_k$. 

At a fine unit $k=pl+u$ with $1\le u<p$ we have the exact identity
\[
 B_{pN}(k;pz)=-\frac{q^3 Z^3}{k^3}\prod_{a=1}^{k-1}(1-qZ/a)^3.
\]
Since $5u$ is not divisible by $p$, both fine $G$ factors descend to the same lower factor. Therefore the unit part of $\mathcal D$ is
\begin{equation}\label{eta:unit}
 -2Z^3 \sum_{l<N}\sum_{j=0}^4 W_h(l,j)D_{1,j}(l)\pmod{p^r},
\end{equation}
where all sums over $l<n_a$ start at zero. We may replace $D_{1,j}$ by $H_{(j+1)p}-H_{jp}$ at the full precision $p^r$, even though \eqref{eta:kernel} alone gives just one digit. Here is the justification.

For a family of functions $f_j$ put
\[
 (\mathcal T f)_b(l)=\sum_{\substack{0\le u<p,\ 0\le j\le4\\
                 \lfloor(5u+j)/p\rfloor=b}} f_j(pl+u).
\]
Substitution of a lower digit $w$ with $\lfloor5w/p^v\rfloor=j$ gives
$\lfloor5(p^v u+w)/p^{v+1}\rfloor=\lfloor(5u+j)/p\rfloor$. It follows that $\mathcal T D_v=D_{v+1}$. Also
\[
 \sum_{\lfloor(5u+j)/p\rfloor=b}(H_{(j+1)p^v}-H_{jp^v})
   =H_{(b+1)p^{v+1}}-H_{bp^{v+1}},
\]
because $5u+j$ runs through the interval $bp,\ldots,(b+1)p-1$ exactly once and $H$ is periodic. Thus the difference of the two kernels has successive traces divisible by $p^v$ at step $v$. At that step the height of $W$ is $a=r-v$. By \eqref{eta:parent} the replacement of $W_a$ by its parent costs at least $p^{a+v}=p^r$ in the sum against the difference. At height zero the kernel difference itself has valuation at least $r$. This proves the replacement in \eqref{eta:unit}.

\subsection{Cancellation of the principal character and reduction to the edge}

We first compute the mean of $H_1,H_2$. Multiplication by five permutes the unit residues modulo $Q=p^v$. Write $b(u)=\lfloor5u/Q\rfloor$. Expanding $(5u-Qb(u))^{-2}$ to first order gives
\[
 24\sum_{u<Q}^{*}u^{-2}
  \equiv\frac{2Q}{5}\sum_{u<Q}^{*}b(u)u^{-3}\pmod{Q^2}.
\]
By \eqref{cub:L} the quotient on the left after division by $Q$ tends to $48\mathfrak l_p$. By \eqref{eta:kernel} the sum on the right tends to $-2(H_1+H_2)$ by summation by parts. Indeed the four nonzero endpoints are permuted by $Q$ and the outer endpoints vanish. Hence
\[
 H_1+H_2=-60\mathfrak l_p,\qquad
 H_{jp}=-30\mathfrak l_p\,\mathbf1_{5\nmid j}-\tfrac12 K_p\xi(j).
\]
Define $V_h(l)=W_h(l,0)$ and $B_*=B(N)G(5N+1)$. We claim
\begin{align}
 &\sum_{k=0}^N B(k)(G(5k)+G(5k+1))M_k \notag\\
 &\quad =5Z^3\sum_{l<N}(W_h(l,0)-W_h(l,4))
                  -5t^3(S_N(z)-B_*).\label{eta:moment}
\end{align}
Indeed $X^3 A_*(k)=(X-k)^3 B(k)$ and $X^3 A_*(k-1)=-k^3 B(k)$ for $k\ge1$, with the first equality also true at $k=0$. The contribution at $k$ to the difference of the two sums, after multiplication by $X^3$, is
\[
 B(k)\big((X-k)^3G(5k+1)+k^3G(5k)\big).
\]
There is no $k^3$ term at zero. At $k=N$ we must subtract $(X-N)^3B_*$. Now use $G(5k+1)/G(5k)=(X-5k)/(4X-5k)$ as a rational identity and expand
\[
 (X-k)^3(X-5k)+k^3(4X-5k)=X(X-2k)(X^2-6Xk+6k^2).
\]
The numerator for $G(5k)+G(5k+1)$ with the same denominator is $5(X-2k)$. Division by $P^3$ and inclusion of the term $-t^3$ give \eqref{eta:moment}. No specialization at a zero denominator is required.

The indicator part of \eqref{eta:unit} is $60\mathfrak l_p Z^3\sum_l(W_h(l,0)-W_h(l,4))$. This cancels exactly the corresponding part of \eqref{eta:align}. For the other character the five differences are
\[
 (\xi(j+1)-\xi(j))_{j=0}^4=(1,-2,0,2,-1).
\]
Their generating polynomial is $(1-y)^3(1+y)$. Applying Pascal's identity three times to $G(5l+1+j)$ lowers both binomial arguments by three and leaves the sum of two consecutive upper arguments. The result is
\[
 \sum_{j=0}^4(\xi(j+1)-\xi(j)) G_N(5l+1+j;z)
     =G_{N-1}(5l;z)+G_{N-1}(5l+1;z).
\]
Since $A_*(l)=(-1)^l\binom{X-1}{l}^3$, summing against it yields $5S_{N-1}(z)$. Thus, in every degree of the rational germ,
\begin{equation}\label{eta:all}
 \frac{S_{pN}(p z)-S_N(z)}{q^3}
 \equiv K_p Z^3 S_{N-1}(z)
       +12\mathfrak l_p t^3(S_N(z)-B_*)\pmod{p^r}.
\end{equation}
The last term is required in the all-degree formula. For example, its coefficient of $t^3$ before scaling is $12\mathfrak l_p(A(N)-\binom{4N}{3N})$ since $B_*|_{z=0}=\binom{4N}{3N}$.

Applying \eqref{eta:parent} to the five character differences gives
$5S_{pN-1}(pz)\equiv 5\xi(p)S_{N-1}(z)\bmod p^r$ by telescoping $\xi$ on each interval of length $p$. Dividing by five, truncating \eqref{eta:all} and applying the recurrence identification proves both statements of Theorem~\ref{eta:main} on the first three coefficients. At $m=1$ the initial edge is $S_0=1$ and $Z^3\equiv 1+3T+3T^2\bmod T^3$. All three coefficients are units at $p\ge7$. Iterating the edge law modulo $p$ and using $r>e$ proves the exact valuations. In particular the normalized differences have convergent subsequences, and multiplication by $\xi(p)^{1-r}$ makes them converge along the full sequence of heights.

\subsection{Testing the weight and the prime}

Here is an independent way to probe the factor in \eqref{eta:mainlaw}. Assume $p\ge7$. Use $s=3+(p-1)x$, initially for nonnegative integral $x$, and form
\begin{equation}\label{eta:weight}
 \mathcal K(x)=\lim_{v\to\infty}\xi(p)^{1-v}
       \sum_{p^v/5<u<2p^v/5}^{*}
       u^{-3}\exp\big(-x\log(u^{p-1})\big).
\end{equation}
The limit is coefficientwise with error in $p^v\Zp\langle x\rangle$ at step $v$. In fact for $u$ a unit, the coefficient of $x^j$ is
$u^{-3}(-\log(u^{p-1}))^j/j!$. Its valuation is at least $j-v_p(j!)$. These functions of $u$ are odd, since $p-1$ is even. If $u'\equiv u\bmod p^v$, the two logarithms differ by a multiple of $p^v$ and all the remaining $j-1$ logarithmic factors have order at least one. Since $j-1-v_p(j!)\ge0$ for $j\ge1$, the two coefficients are congruent modulo $p^v$. The same holds at $j=0$ by taking inverses. Thus the complete-block sum vanishes modulo $p^v$ by reflection, and the proof of \eqref{eta:kernel} applies to each coefficient. More explicitly, upon increasing $v$ the two endpoints after reduction are permuted up to reflection by multiplication by $p$ modulo five. Their difference is multiplied by $\xi(p)$. The signs in \eqref{eta:weight} cancel this multiplier. The uniform growth in $j$ gives the asserted restricted series. In particular $\mathcal K(0)=K_p$. For nonnegative integral $x$ the same Bernoulli argument as before gives
$\mathcal K(x)=5^s\xi(p)L_p(s,\xi\omega_p^{-2})/2$.

Two digits need only $O(p)$ terms. Set $b_i=\lfloor ip/5\rfloor$ for $i=1,2$ and
\begin{equation}\label{eta:two}
 R_i(s)=\sum_{k=1}^{b_i} k^{-s}
       \left(1+\frac{sip}{5k}\right).
 \qquad \mathcal K(x)\equiv R_2(s)-R_1(s)\pmod {p^2}.
\end{equation}
To prove this, evaluate the primitive $F_s$ at $b_i+1-ip/5$. For $w\in p\Zp$, $F_s(w)\equiv0\bmod p^2$ in this weight branch. For $w$ an integral multiple of $p$, each complete block modulo $p^2$ has this property by reflection on a block of length $p$ and the vanishing of the sum of inverse $(s+1)$st powers modulo $p$. Indeed $s$ is odd and $p-1$ does not divide $4$. The linear translation term of a complete block vanishes for the same reason. Density gives the assertion for $w\in p\Zp$. Starting at $w=-ip/5$ and applying the first difference $b_i+1$ times now gives \eqref{eta:two}. At the two endpoints we again use reflection and the sign induced by $p$ modulo five.

\begin{theorem}[The exceptional prime test for $(\eta)$]\label{eta:primes}
For $7\le p\le10^7$ the condition $K_p\in p\Zp$ holds precisely at the three primes in the table. At each of them $v_p(K_p)=1$. For $m=1$ each of the three scaled recurrence coefficients in Theorem~\ref{eta:main} has exact order $3r+1$ for $r\ge2$. For all other primes in this range each has exact order $3r$ for $r\ge1$.

At each of the three primes there is a unique $\tau\in\Zp$ such that $\mathcal K(\tau)=0$, and
\[
 v_p(\mathcal K(x))=1+v_p(x-\tau)\qquad (x\in\Zp).
\]
The entries below are residues modulo $p$, with $d=(\mathcal K(1)-\mathcal K(0))/p$.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $K_p/p$ & $d$ & $\tau$ & $3+(p-1)\tau$\\\midrule
17&6&13&10&10\\
73&7&55&45&31\\
55829&2033&21381&10092&45740\\\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
The finite part is a computation. For each prime it suffices by \eqref{eta:finite} to compute the middle fifth sum modulo $p$. Here is complete pseudocode for an integer implementation. Enumerate primes with the sieve of Eratosthenes. For each prime initialize $(a,b)=(0,1)$. For $j=b_1+1,\ldots,b_2$ set $c=j^3\bmod p$ and replace
\[
 (a,b)\longleftarrow(ac+b,bc)\bmod p .
\]
By induction $b$ is a unit and $a/b$ equals the partial sum. A hit means $a=0$. The implementation \texttt{eta\_scan.cpp} uses 32 disjoint accumulators with this update and merges them by $(a,b),(a',b')\mapsto(ab'+a'b,bb')$. It first reduces $j^2$ and then multiplies by $j$, reducing once more. Each reduction uses the nearest integer to the product of the current value and the rounded reciprocal of $p$, with the remainder found by a fused multiply-add. For the rounding bound, even allowing remainders of size $p$, every input is an integer of magnitude at most $p^2+p<2^{53}$. The quotient error from the two roundings is at most $(p+1)(2^{-52}+2^{-105})<10^{-7}$. Thus each signed remainder has size less than $p$ and is computed exactly. Integer arithmetic is used for the final incomplete group, the merge, and a separate serial comparison for all hits, small primes below $10^4$ and every 997th prime index in each run.

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Range & Primes & Summands & Serial checks\\\midrule
$[7,10^6]$ & 78495 & 7510080415 & 1304\\
$(10^6,10^7]$ & 586081 & 633154918447 & 588\\\bottomrule
\end{tabular}
\end{center}
For each hit substitute $s=3,p+2$ into \eqref{eta:two}. The file \texttt{eta\_weight.py} uses integer inverses modulo $p^2$ and also checks the two-digit formula directly at 72 small inputs. This gives the first two residue columns above. The valuation statements now follow from Theorem~\ref{eta:main}.

The degree-$j$ coefficient of \eqref{eta:weight} for $j\ge2$ has order at least two. Therefore $\mathcal K(x)/p$ is integral and reduces to $K_p/p+d x$ with $d$ a unit. The unique solution modulo $p$ is $-K_p/(pd)$ and each next digit is unique by the linear term of Taylor expansion. More explicitly, at a root $a\bmod p^h$ of $\mathcal K/p$ add $p^h$ times the residue of $-\mathcal K(a)/(p^{h+1}d)$. Completeness gives the root $\tau$. The divided difference of $\mathcal K/p$ between any two points is $d$ modulo $p$, by factoring each monomial difference. This proves the valuation identity also at the root with the convention $v_p(0)=+\infty$.
\end{proof}

For instance $\tau\equiv265\bmod17^2$ and $\tau\equiv2381\bmod73^2$. The weights $4243$ and $171435$ give order at least three in the two respective functions. This construction varies the weight of the arithmetic factor. The row $(\eta)$ uses weight three. At that weight the gain is exactly one at each listed prime beyond the first height, with no claim that the finite list remains exhaustive beyond $10^7$.

\subsection{Recovering arbitrarily many weight digits with one prime block}

For a requested precision $h\ge1$ and integral $x\ge0$ put $s=3+(p-1)x$, $w_i=-i/5$, $b_i=\lfloor ip/5\rfloor$, $i=1,2$. For $j\ge0$ write $S_j(w)$ for the polynomial extending $\sum_{a=0}^{w-1}a^j$ to $w\in\Zp$. This polynomial is integer-valued on $\Zp$ by continuity, including when a coefficient has a denominator divisible by $p$. With $T_v(p)=\sum_{k=1}^{p-1}k^{-v}$ define
\[
 E_i(s,h)=
 \sum_{k=1}^{b_i}(k+pw_i)^{-s}
 +\sum_{j=0}^{h-1}\binom{s+j-1}j(-p)^j T_{s+j}(p) S_j(w_i).
\]
Then
\begin{equation}\label{eta:lift}
 \mathcal K(x)\equiv E_2(s,h)-E_1(s,h)\pmod{p^h}.
\end{equation}
Indeed $F_s(pw)$ for integral $w\ge0$ is the sum of the full blocks $k+pa$ with $1\le k<p$, $0\le a<w$. Expand each inverse power through degree $h-1$. The remainder is divisible by $p^h$ even after adding all blocks. Both sides of this congruence are continuous in $w$, so it holds at $w_i$. Taking another $b_i+1$ steps adds precisely the first sum above since the initial argument $pw_i$ is a nonunit. The reflection argument of \eqref{eta:two} proves \eqref{eta:lift}.

The routine \texttt{eta\_lifts.py} computes the power sums by induction using
\[
 (j+1)S_j(w)=w^{j+1}-\sum_{k=0}^{j-1}\binom{j+1}k S_k(w).
\]
This identity follows by summing $(a+1)^{j+1}-a^{j+1}$. The division is made in $\Q$ before reduction. To compare against the direct definition we tested 45 combinations at $p=7,11,13,17,19$, $h=1,2,3$, $x=0,1,23$. Applying the one-digit root correction six times then produced the following representatives. The last column is taken modulo $p^6$.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$p$&$\tau\bmod p^2$&$\tau\bmod p^3$&$\tau\bmod p^6$\\\midrule
17&265&4022&19130331\\
73&2381&231528&73378563153\\
55829&143713938&4260914902385&4080267367873041873084060762\\
\bottomrule
\end{tabular}
\end{center}
At $17$ the correction from precision three to four vanishes. In fact $\mathcal K(4022)$ has valuation exactly five since its residue after division by $17^5$ is $15$ modulo $17$. The corresponding ordinary weight is $64355$. At each of the final representatives the computation verifies vanishing modulo $p^7$. These are finite checks of the lift, independent of the proof of existence of a compatible sequence at all precisions.

\subsection{One arithmetic weight for several primes}

Write $\mathcal K_p$ for the function of \eqref{eta:weight} to display the prime. When the arithmetic weight $s$ is required to be a single integer, independent choices of the local variables $x$ are not automatically compatible.

\begin{theorem}[Simultaneous weight lifting]\label{eta:joint}
Let $S$ be a finite nonempty set of distinct primes at each of which
\[
 v_p(\mathcal K_p(x))=1+v_p(x-\tau_p)\qquad(x\in\Zp).
\]
This holds, for example, for any nonempty subset of the three primes in Theorem~\ref{eta:primes}. Restrict to weights $s\ge3$ on the branch $s\equiv3\bmod(p-1)$ for every $p\in S$. Put
\[
 M=\operatorname{lcm}_{p\in S}(p-1),\qquad c_p=M/(p-1),
 \qquad b_p=v_p(c_p),\qquad s=3+My .
\]
For prescribed integers $h_p\ge1$, simultaneous inequalities
\[
 v_p\left(\mathcal K_p\left((s-3)/(p-1)\right)\right)\ge h_p
 \qquad(p\in S)
\]
are possible exactly when
\begin{equation}\label{eta:compat}
 v_p(\tau_p)\ge\min(b_p,h_p-1)\qquad(p\in S).
\end{equation}
When possible, the admissible weights form a single class modulo
$M\prod_{p\in S}p^{\max(0,h_p-1-b_p)}$ in the specified range. Arbitrarily large gains at all primes simultaneously are possible exactly when $v_p(\tau_p)\ge b_p$ for every $p\in S$.
\end{theorem}
\begin{proof}
A common weight has the indicated form by the definition of the least common multiple. The local variable is $x_p=c_p y$, so the condition is
$c_p y\equiv\tau_p\bmod p^{h_p-1}$. When $b_p\ge h_p-1$ the left side vanishes at that precision. The right side must vanish and then $y$ is unrestricted at $p$. Otherwise $p^{b_p}$ must divide $\tau_p$ and, after division, one obtains exactly one class
\[
 y\equiv(\tau_p/p^{b_p})(c_p/p^{b_p})^{-1}\pmod{p^{h_p-1-b_p}} .
\]
These conditions at distinct primes combine by the Chinese remainder theorem. Substitution of $s=3+My$ multiplies the modulus by $M$. A class has arbitrarily large nonnegative representatives. Letting the requested precisions grow proves the last assertion.
\end{proof}

\begin{corollary}\label{eta:pairs}
On these branches the pairs $\{17,73\}$ and $\{73,55829\}$ admit simultaneous gains to arbitrary prescribed depth. The pair $\{17,55829\}$ and the full triple do not admit a simultaneous gain to order two.
\end{corollary}
\begin{proof}
Each $\tau_p$ is a unit by Theorem~\ref{eta:primes}. Thus the compatibility condition for order two at all primes is exactly that no prime in $S$ divides another prime minus one. Indeed $p\nmid p-1$, so $b_p>0$ if and only if $p$ divides $M$. Here $55828=17\cdot3284$, whereas $17\nmid72$ and $73\nmid55828$. In particular requiring the branch at $55829$ forces $x_{17}\equiv0\bmod17$, whereas an additional digit at $17$ requires $x_{17}\equiv10\bmod17$. For each of the compatible pairs the same criterion works for every precision.
\end{proof}

For $h_p=2$ at both primes the actual weight progressions are
\[
\begin{array}{c|r|r|r}
 S&M&s\text{ (least representative at least three)}&\text{period}\\\hline
 \{17,73\}&144&176691&178704\\
 \{73,55829\}&1004904&4021263037659&4095503335368
\end{array}
\]
For the first pair the two local indices are $11043$ and $2454$, with residues $10$ and $45$ at the respective primes. For the second they are $55850875523$ and $72029502$, with residues $45$ and $10092$. The program \texttt{edge\_check.py} verifies the progressions and evaluates the constants by the finite sums. The restriction to the weight-three branch is essential throughout.

\section{A leading term at every Taylor order in the fifths case}\label{edge:sec}

We now combine two different types of information. The scalar calculation on two rays identifies a characteristic-zero Taylor coefficient of the transfer. We then return to an arbitrary product with both endpoints shifted. This second step is needed because replacing the rational germ $S_n$ by $U_n$ above was justified only through degree two.

\begin{theorem}\label{edge:all}
In row $(\eta)$, let $p\ge7$, $c=125$, $\chi=\xi(p)$ and $K_p$ be as in \eqref{eta:kappa}. For the transfer of Theorem~\ref{hu:main},
\begin{equation}\label{edge:pair}
 e_1^{\mathsf t}T(y)=(1,0)+(py)^3(0,K_p)+O(y^4).
\end{equation}
For $m\ge1$, put $s=\lfloor\log_p m\rfloor$, $t=p^sY$, $P=p^{r-1}$, $q=p^r$ and $B=M_{Pm}(Pt)$. Then for $r\ge54$ the following congruence holds coefficientwise in $Y$:
\begin{align}
 &U_{qm}(qt)-U_{Pm}(Pt)\notag\\
 &\qquad\equiv q^3K_p\big((t+m)^3 B_{21}+t^3 B_{12}/c\big)
                                  \pmod{p^{4r-53}}.\label{edge:both}
\end{align}
Suppose $\nu=v_p(K_p)<\infty$, $p\nmid m$, and $r\ge54+\nu$. Write $m=\sum_{i=0}^s d_i p^i$. The minimum coefficient valuation on the left is at least $3r+\nu$. It is exactly $3r+\nu$ in each of the following cases, which exhaust equality:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $s=0$.
\item $s\ge1$ and $A(d_0-1)\prod_{i=1}^{s-1}A(d_i)$ is a unit.
\end{enumerate}
For the constant coefficient, equality holds exactly when
$A(d_0-1)\prod_{i=1}^s A(d_i)$ is a unit. The conclusions for the minima use the precision of \eqref{edge:both}. They need no restriction on $s$ relative to $r$.
\end{theorem}

\begin{proof}
Write $R(py)=e_1^{\mathsf t}T(y)$ in this proof. Its first three coefficients are $(1,0),0,0$ by Theorem~\ref{hu:main}. Put $R_3=[z^3]R(z)$. Take $m=1,2$ separately. The transfer at $Pm$ and the constant term in \eqref{eta:mainlaw}, divided by $q^3m^3$, imply
\[
 (R_3-(0,K_p))\binom{A(Pm)}{A(Pm-1)}\longrightarrow0
                      \quad (r\longrightarrow\infty).
\]
Indeed the terms after degree three are $O(p^{r-C})$ with $C$ independent of $r$ for fixed $p,m$, by the coefficient estimate on $T$. The two columns have determinant congruent to $\chi^{r-1}(5\cdot5-35)=-10\chi^{r-1}$ modulo $p$ by \eqref{oo:conj}. Their inverses as a frame therefore have entries in $\mathbb Z_p$. Multiplying the two convergent errors by this inverse proves the exact identity \eqref{edge:pair}.

To control the second endpoint, let $J=\operatorname{diag}(1,-1/c)$. The reflection and determinant equations imply $T(y)^{-1}e_1=J R(-py)^{\mathsf t}$ by the formula for the inverse of a two-by-two matrix. Iterating the intertwining equation, the first entry of the new matrix is consequently
\[
 U_{qm}(qt)=R(q(t+m)) B J R(-qt)^{\mathsf t}.
\]
The identity first holds near the origin as an equality of germs in $Y$ since the finite product has no pole at this center. All terms of $B$ are integral by the digit product \eqref{oo:product} and Theorem~\ref{oo:reduction}. For $a=t$ or $t+m$, any term of degree $i\ge4$ in $R(\pm qa)$ has order at least
\[
 i(r-1)+i/3-50\ge4r-53 .
\]
The same estimate holds for the infinite sum as the individual orders tend to infinity. The mixed product of the two cubic terms has order at least $6r$ since $K_p$ is integral. The negative sign from $(-qt)^3$ cancels the one from $J$. Expanding proves \eqref{edge:both}.

We record explicitly why $U_j(Y)$ is a nonzero rational function modulo $p$ for $0\le j<p$ in this row. Put $D_j(Y)=\prod_{l=1}^j(Y+l)^3$ and $F_j=D_j U_j$, so
\[
 F_{j+1}=Q(Y+j)F_j-c(Y+j)^6F_{j-1},\quad F_0=1,\ F_1=Q(Y).
\]
At $p=11$ the degree of $Q$ drops to one. For length $2a$ the unique highest degree in the expansion into single sites and disjoint pairs comes from $a$ pairs. For length $2a+1$ the maximal terms have one singleton and $a$ pairs. There are $a+1$ such terms, with the same nonzero leading coefficient, and $a+1<p$. For other primes here divide by $\prod_{i<j,\ i\ge0}Q(Y+i)$. The quotient satisfies the recurrence with singleton coefficient one and pair multiplier
\[
 w(Y+j)=\frac{-125(Y+j)^6}{Q(Y+j-1)Q(Y+j)}.
\]
This is nonconstant since $Q(-1)Q(0)=-25$. At infinity its expansion is $w_0+\rho Y^{-l}+O(Y^{-l-1})$, $w_0=-125/22^2$, with $l>0$ and $\rho\ne0$ independent of $j$. Hence the quotient equals $h_j(w_0)+\rho h'_j(w_0)Y^{-l}+O(Y^{-l-1})$, by induction from $h_0=h_1=1$, $h_{j+1}=h_j+w h_{j-1}$. The two roots $\alpha,\beta$ of $X^2-X-w$ are distinct at $w_0$ since $22^2-500=-16$. Both are nonzero there. In
\[
 h_j(w)=(\alpha^{j+1}-\beta^{j+1})/(\alpha-\beta)
\]
the numerator is nonzero for $j=p-1$ by Frobenius. For $j<p-1$ any zero is simple since $(\alpha/\beta)'=1/((\alpha-\beta)\beta^2)$ and $p\nmid j+1$. This proves the required nonvanishing.

If $s\ge1$, reduction of the term in parentheses in \eqref{edge:both} gives
\[
 d_0^3\chi^{r-1} A(d_0-1)
       \left(\prod_{i=1}^{s-1}A(d_i)\right)U_{d_s}(Y).
\]
Modulo $p$, each positive lower digit contributes a block evaluated at zero with zero second column. A zero digit contributes the identity in this homogeneous row. Since $d_0$ is positive, these identities leave the displayed product unchanged, and the first column of the top block retains its variable. The second endpoint is multiplied by $t^3$, which vanishes on reduction. This proves the criterion when $s\ge1$.

At $s=0$ put $d=m$. Modulo $p$, up to the unit $\chi^{r-1}$ the parenthesis equals
\[
 (Y+d)^3 U_{d-1}(Y)-\frac{Y^6}{(Y+1)^3}U_{d-1}(Y+1).
\]
Here the first step of $M_d$ gives its upper right entry and \eqref{oo:conj} supplies the signs. If the expression were identically zero, clearing the denominators would give
\[
 (Y+d)^6F_{d-1}(Y)=Y^6F_{d-1}(Y+1).
\]
At zero this forces vanishing of multiplicity at least six. At $Y=-1,-2,\ldots,1-d$ it propagates that multiplicity, since $d<p$. A nonzero polynomial of degree at most $3(d-1)$ cannot have these $d$ distinct zeros of multiplicity at least six. This proves the one-digit statement. Evaluation at zero in the two cases gives the scalar criterion. Finally $4r-53>3r+\nu$ in the stated range, proving exactness.
\end{proof}

\begin{corollary}\label{edge:count}
Under the height and prime assumptions of Theorem~\ref{edge:all}, write $g=\#\{0\le d<p:A(d)\not\equiv0\bmod p\}$. Among unit seeds of length $s+1$ with $s\ge1$, precisely
\[
 (p-1)(g-1)g^{s-1}
 \quad\text{and}\quad
 (g-1)^2g^{s-1}
\]
attain the minimum $3r+\nu$ for the whole series and for its constant term, respectively. At length one the counts are $p-1$ and $g-1$.
\end{corollary}
\begin{proof}
The initial digit $d_0-1$ ranges over $0,\ldots,p-2$. Excluding $p-1$ removes one good digit since $A(p-1)\equiv\chi$. The top digit ranges over the nonzero digits, excluding the good digit zero. Only its scalar test costs this further restriction. The intermediate positions are independent and each has $g$ choices.
\end{proof}
The same result for seeds divisible by $p$ follows by transferring their trailing zeros to the height. Indeed writing $m=p^b u$ replaces $r,s$ by $r+b,s-b$ in the two scaled products. The threshold above is sufficient and is not asserted to be sharp. In the three initial orders Theorem~\ref{eta:main} can be much sharper.
\section{Scope of the classification}
The answer to the opening question has two parts. Whenever the
transfer exists, its first row separates the response of a recurrence
from the state supplied by a seed. The translated product then gives,
with $s=\lfloor\log_p n\rfloor$, the two coefficients
$A(p^r n)$ and $p^{r+s}D(p^r n)$ of Corollary~\ref{pos:family}.
This is the point at which the original digit problem leads to two
arithmetic questions. Which periods occur in the common matrix, and
which seeds make their contributions disappear? The triangular
calculation in \cite{II} addresses the first question. The counting
argument in \cite{III} addresses the second and also applies where
the meromorphic obstruction prevents this separation.

The classification fixes both the recurrence and the permitted coefficients. An analytic change of frame with analytic inverse preserves existence by conjugating the equation at its two endpoints. A rational change with a zero or pole on the closed disc needs a separate argument, as the Cooper examples illustrate. Algebraic independence in Theorem~\ref{fre:main} is a statement about sequences. It does not assert transcendence of any individual integer value. Nor does it transfer to the completion of the coefficient field by scalar extension, since that completion is exactly where the slope lines become visible.

For further examples, a useful first test is to compare the digit bound for scalar entries along words of repeated digits with the factorial bound forced by an invariant line. Failure of a two-dimensional interpolation at the primes two and three would require its own analysis of poles, losses and possible changes of frame. Neither prime is included here.
\appendix
\section{Local arithmetic for the fifths calculation}\label{eta:local}

The calculation with fifths uses both sums on residue classes and logarithms of factorial quotients. We give the continuity and coefficient estimates that justify taking their limits.

\subsection{Continuous sums and the interpolation convention}
For a positive integer $s$ define
\[
 F_s(n)=\sum_{0\le j<n,\ p\nmid j} j^{-s}\quad(n\in\Z_{\ge0}).
\]
A complete block of length $p^v$ has order at least $v-1$. This follows by induction from integrality at $v=1$ since the sum over the lifts $j+tp^{v-1}$, $0\le t<p$, is $pj^{-s}$ modulo $p^v$ at $v\ge2$. The first-order term uses $\sum t=p(p-1)/2$ and $2(v-1)\ge v$. Thus $F_s$ extends continuously to $\Zp$. For odd $s$ reflection on a full block gives order at least $v$.
For a positive even integer $n$ with $\xi\omega_p^{-2-n}=\xi$ we use
\begin{equation}\label{ar:int}
 L_p(1-n,\xi\omega_p^{-2})=
 -\big(1-\xi(p)p^{n-1}\big)5^{n-1}\sum_{a=1}^5\xi(a)B_n(a/5)/n .
\end{equation}
At $n_v=(p-1)p^v-2$ the difference
$(B_{n_v}(x)-B_{n_v}(0))/n_v$ tends uniformly on $\Zp$ to $F_3(x)$. For nonnegative integer $x$ the difference equals $\sum_{j<x} j^{n_v-1}$ by telescoping the Bernoulli polynomials, with $j$ starting at zero. On the units each summand converges uniformly to $j^{-3}$ by Euler's theorem modulo each fixed power of $p$. On nonunits it tends uniformly to zero. The error of the entire sum is bounded by the maximum error of a summand, independently of $x$. Density proves uniform convergence on $\Zp$.
\subsection{Factorial blocks, coefficient bounds and the constant}

Define $\delta=\mathbf1_{p=5}$ and $\mathfrak l_p=\lim_{v\to\infty}F_2(p^v)/(2p^v)$. Let $H_d(n)=\sum_{1\le u\le n,\,p\nmid u}u^{-d}$ for $n\ge0$, and write
$H=H_1$, $F_d(Q)=H_d(Q-1)$ for positive $Q$. In a polynomial or
restricted power series ring over $\Zp$, divisibility by $p^e$ means
divisibility of every coefficient. A restricted power series is one whose
coefficients tend to zero with total degree. It can be evaluated at
elements of norm at most one. We use $O(p^e)$ for an element of the
corresponding ideal, and use the same notation for $p$-adic numbers.

Let $S_i(B)$ be the polynomial $\sum_{j=0}^{B-1}j^i$ and form
\[
 g(B)=\sum_{i\ge1}\frac{(-1)^{i-1}p^i F_i(p)}{i} S_i(B).
\]
For integral $B\ge0$ this is the logarithm of
$\prod_{j=0}^{B-1}\prod_{u=1}^{p-1}(1+pj/u)$. The one-block product at
$-j-1$ equals the product at $j$, by $u\mapsto p-u$ and
$(-1)^{p-1}=1$. Thus $g(-B)=-g(B)$, first by the finite difference
equation for integers and then as a power series. Indeed the restricted
series involved converge, and a nonzero series on the unit disc cannot
vanish at the sequence $p^v$ tending to zero, by its first nonzero term.

Here are useful details on convergence. Expand $j^i$ in falling factorials
with integer coefficients, and sum
$\sum_{j=0}^{B-1}j^{\underline k}=B^{\underline{k+1}}/(k+1)$.
Consequently the loss in $S_i$ is at most $\lfloor\log_p(i+1)\rfloor$.
The term of index $i$ has order at least
\[
 i-\vp(i)-\lfloor\log_p(i+1)\rfloor+\vp(F_i(p)).
\]
This tends to infinity. For $i=1,2$ use $F_2(p)\in p\Zp$ by rescaling
the units and $2F_1(p)\equiv-pF_2(p)\pmod{p^2}$ by reflection. For
$i=3,4$ the displayed bound is at least three, and for $i=4$ and
$p\ge7$ it is at least five since $F_4(p)\equiv0\bmod p$. For $i=5$
at $p=5$, the pairing $u,p-u$ gives
$2F_5(p)\equiv-5p F_6(p)\pmod {p^2}$. For $i=5$ at larger primes the
bound is at least five without the harmonic factor. The same is true for
$i=6,7,8$ by direct inspection. For $i\ge9$ use
$\vp(i)\le i/5$ and $\lfloor\log_p(i+1)\rfloor\le(i+1)/5$.
We have proved
\begin{equation}\label{cub:gamma}
 g(B)=\sum_{k\ {\rm odd}}\gamma_k B^k,\qquad
 \gamma_3\in p^3\Zp,\quad
 \gamma_5\in p^{5-2\delta}\Zp,\quad
 \gamma_k\in p^5\Zp\quad(k\ge7).
\end{equation}

For an integer $l\ge0$ and variable $B$ the unit factors in the interval
$(pl,p(l+B)]$, compared to the first $pB$ factors, give
\begin{equation}\label{cub:diffeq}
 g(B+l)-g(B)-g(l)=\sum_{\substack{1\le u\le pl\\p\nmid u}}
                  \log(1+pB/u).
\end{equation}
Indeed for integral $B$ the two sides are logarithms of the same quotient
of unit factorials after canceling $(p-1)!$ in every complete block.
The series identity follows by evaluation on positive integers. Taking
the quadratic coefficient in $B$ gives
\[
 F_2(pl)=-g''(l)/p^2.
\]
For $Q=p^v$ put $l=Q/p$. The term of degree three in $g$ contributes
$-6\gamma_3/p^3$ to $F_2(Q)/Q$. The degree five term contributes
$-20(\gamma_5/p^3)l^2$ of order at least $2v-\delta$. Every term of
degree $k\ge7$ contributes at order at least $2+4(v-1)$. Thus
\begin{equation}\label{cub:L}
 \mathfrak l_p=-3\gamma_3/p^3,\qquad
 F_2(Q)/Q\equiv2\mathfrak l_p\pmod{p^{2v-\delta}}.
\end{equation}

We also need the following full-block estimates, uniform in
$x\in\Zp$ and coefficientwise as restricted series in $x$. A star on a
sum omits indices divisible by $p$.
\begin{align}
 \sum_{1\le u<Q}^{*}(Qx+u)^{-4}&\in p^{v-\delta}\Zp\langle x\rangle,\nonumber\\
 \sum_{1\le u<Q}^{*}(Qx+u)^{-3}&\in p^{2v-\delta}\Zp\langle x\rangle,\label{cub:full}\\
 \Phi_v(x):=\frac1Q\sum_{1\le u<Q}^{*}(Qx+u)^{-2}
    &\equiv2\mathfrak l_p\pmod{p^{2v-\delta}}.\nonumber
\end{align}
For $F_4(Q)$ rescale by a unit of fourth power different from $1$ modulo
$p$ when $p\ge7$. At $5$, passing from length $Q$ to $pQ$ gives $p$
copies modulo $Q$, which yields the order $v-1$ by induction. Reflection
gives $2F_3(Q)\equiv-3Q F_4(Q)\pmod{Q^2}$. Expanding the first two series
in \eqref{cub:full} now proves their bounds. For the last series the
first terms after the constant are $-2xF_3(Q)+3Qx^2F_4(Q)$ and the
remaining ones have a factor $Q^2$. This proves \eqref{cub:full}. The
same expansion gives the symmetry $\Phi_v(-1-x)=\Phi_v(x)$ by the
change $u\mapsto Q-u$.

\subsection{Binomial integrality}
When $0\le k\le n=p^am$ and $z=p^{a+L}T$, the binomial $\binom{n+z}{k}$ is integral. Indeed convolve $\binom{n}{k-j}$ with $\binom{z}{j}$ by Vandermonde. For $j\ge1$ use
\[
 \binom zj=(-1)^{j-1}\frac zj\prod_{i=1}^{j-1}(1-z/i).
\]
Since $j\le n<p^{a+L+1}$ each displayed factor is integral.
\section*{Code and reproducibility}
The computational supplement \cite{aperyCode} is identified by
DOI \nolinkurl{10.5281/zenodo.25640293}. All paths below are relative
to the extracted archive. We used Python 3.12 with assertions enabled.
The top-level manifest records the SHA-256 digest of each distributed
file. The archived output is in \nolinkurl{logs/} and in the individual
calculation directories. The commands below use a working copy.

\paragraph{Reconstructing the precision table.}
Run \texttt{python}~\nolinkurl{revision/smith.py} with python-flint to
rebuild both blocks of the matrix of Theorem~\ref{os:full} for
each of the eight signed cubic rows. The program takes only the
recurrence parameters and the proposed invariant factors as input.
It computes all $162\,784$ minors of positive size, groups their
gcds by size and compares consecutive ratios with the table.
The second calculation, \texttt{python}~\nolinkurl{revision/digital_jets.py},
works directly with truncated numerator and denominator polynomials.
It keeps the factorial valuation before dividing, then recovers
degrees zero through seven modulo $p^8$ for $p=5,7,11,13$,
$1\le d\le\min(5,p-1)$ and heights zero through two. The two
successive differences give $4\,560$ coefficient comparisons. The
last four lines isolate the ramified row at five with higher precision.

\paragraph{Testing the descent.}
From the directory \nolinkurl{software/I_III/Verification/}, the command
\texttt{python verify.py --only positive hom mixed} tests three
groups of identities. Select \nolinkurl{triangular_verify}
with the same option to check the projection.
The driver checks file digests and compares fresh output with
the corresponding transcripts in \nolinkurl{tests/}. The finite tests
do not imply removal of a pole. That conclusion uses the norm and
continuation arguments in the proofs.

\section*{Provenance}
ChatGPT and Codex assisted with mathematical development, exposition,
programming and checks. This manuscript is available for review.
Independent human verification remains outstanding.

\clearpage
\section*{Guide to the results}
A digit calculation gives finite information. Analyticity requires a separate construction in each family. The obstruction at five concerns the existence of the matrix itself.

The first table locates the principal arguments for the introductory statements. The second groups all numbered theorems, propositions, lemmas and corollaries in the development by the question they address. Each number links to the statement. The order within a group follows the text.

\begin{center}\small
\begin{tabular}{@{}p{.34\linewidth}p{.60\linewidth}@{}}
\toprule
Introduction & Main arguments\\\midrule
Theorem A & \ref{pos:main}, \ref{tr:main}, \ref{hom:main}, \ref{hu:main}, \ref{mx:main}\\[3pt]
Theorem B & \ref{ob:main}, \ref{fre:main}, \ref{fre:tensor}\\[3pt]
Theorem C & \ref{pos:gauge}, \ref{pos:family}\\[3pt]
\bottomrule
\end{tabular}

\medskip
\begin{tabular}{@{}p{.51\linewidth}p{.43\linewidth}@{}}
\toprule
Part of the argument & Results\\\midrule
Digit signs and the two coordinates & \ref{oo:reduction}, \ref{oo:coopersign}, \ref{oo:digits}\\[3pt]
Stabilization and finite observation windows & \ref{os:stable}, \ref{os:polynomial}, \ref{os:long}, \ref{os:full}, \ref{os:all}, \ref{os:window}, \ref{os:auto}\\[3pt]
Projection and factorial estimates & \ref{pos:main}, \ref{pos:remove}, \ref{pos:factorial}, \ref{pos:edge}\\[3pt]
Translation of the triangular sum & \ref{tr:main}, \ref{tr:binom}, \ref{z3:red}, \ref{z3:frame}, \ref{z3:precision}\\[3pt]
Moving poles and changes of lattice & \ref{hom:main}, \ref{hom:removal}, \ref{hu:main}, \ref{mx:main}\\[3pt]
The obstruction at the prime five & \ref{ob:main}, \ref{ob:simple}, \ref{ob:dichotomy}, \ref{ob:local}\\[3pt]
Separation of different heights & \ref{fre:main}, \ref{fre:split}, \ref{fre:adj}, \ref{fre:tensor}, \ref{alg:main}\\[3pt]
Analytic reduction and extrapolation & \ref{pos:gauge}, \ref{pos:family}, \ref{pos:extrapolate}\\[3pt]
Arithmetic of the fifths & \ref{eta:main}, \ref{eta:primes}, \ref{eta:joint}, \ref{eta:pairs}\\[3pt]
Endpoint coefficients and counts & \ref{edge:all}, \ref{edge:count}\\[3pt]
\bottomrule
\end{tabular}
\end{center}


\begin{thebibliography}{99}
\raggedright
\bibitem{Ges} I.~Gessel, \emph{Some congruences for Ap\'ery numbers}, J. Number Theory \textbf{14} (1982), 362--368. \href{https://doi.org/10.1016/0022-314X(82)90071-3}{DOI}.

\bibitem{Straub} A.~Straub, \emph{Gessel--Lucas congruences for sporadic sequences}, Monatsh. Math. \textbf{203} (2024), 883--898. \doi{10.1007/s00605-023-01894-3}. See the \href{https://arminstraub.com/pub/gessel-lucas}{author's correction} on the digit range.

\bibitem{Gor} O.~Gorodetsky, \emph{New representations for all sporadic Apéry-like sequences, with applications to congruences}, Exp. Math. \textbf{32} (2023), 641--656. \doi{10.1080/10586458.2021.1982080}.

\bibitem{RY} E.~Rowland and R.~Yassawi, \emph{Automatic congruences for diagonals of rational functions}, \href{https://arxiv.org/abs/1310.8635}{arXiv:1310.8635}.

\bibitem{Beu} F.~Beukers, \emph{$p$-linear schemes for sequences modulo $p^r$}, Indag. Math. \textbf{35} (2024), 698--707. \href{https://arxiv.org/abs/2211.15240}{arXiv:2211.15240}.

\bibitem{BV} F. Beukers and M. Vlasenko. \emph{Dwork crystals I}. \href{https://arxiv.org/abs/1903.11155}{arXiv:1903.11155}.

\bibitem{PM} S.~Pineda Montoya, \emph{Higher Gessel--Lucas congruences and logarithmic columns for the fifteen sporadic Ap\'ery-like sequences}, \href{https://arxiv.org/abs/2612.16252}{arXiv:2612.16252}.

\bibitem{MS} A.~Malik and A.~Straub, \emph{Divisibility properties of sporadic Ap\'ery-like numbers}, \href{https://arxiv.org/abs/1508.00297}{arXiv:1508.00297}.

\bibitem{OSS} R.~Osburn, B.~Sahu and A.~Straub, \emph{Supercongruences for sporadic sequences}, Proc. Edinb. Math. Soc. \textbf{59} (2016), 503--518. \doi{10.1017/S0013091515000255}.

\bibitem{AO} B.~Alinquant and R.~Osburn, \emph{On sporadic sequences}, Monatsh. Math. \textbf{205} (2024), 217--234. \doi{10.1007/s00605-024-01994-8}.

\bibitem{BG} R.~Blanco G\'omez, \emph{$p$-adic analyticity of sporadic Ap\'ery-like sequences along the towers $mp^r$}, \href{https://aixiv.online/abs/2611.01460}{aiXiv:2611.01460}.

\bibitem{BG7} R.~Blanco G\'omez, \emph{Integral Frobenius structures and supercongruences for seven sporadic Ap\'ery-like sequences}, \href{https://aixiv.online/abs/2611.01458}{aiXiv:2611.01458}. \href{https://doi.org/10.5281/zenodo.24071393}{Zenodo 24071393}.

\bibitem{BGT} R.~Blanco G\'omez, \emph{A Frobenius structure in two summation variables and integral $p$-adic interpolation of the Almkvist--Zudilin numbers $(\zeta)$}, \href{https://aixiv.online/abs/2611.01457}{aiXiv:2611.01457}.

\bibitem{III} S.~Pineda Montoya, \emph{Digital valuation laws and ramified limits of Apéry-like sequences}, forthcoming.

\bibitem{VII} S.~Pineda Montoya, \emph{Iwasawa recovery from a single weight class of an Ap\'ery transfer}, forthcoming.

\bibitem{VIII} S.~Pineda Montoya, \emph{All orders of the triangular Ap\'ery transfer and its two quintic periods}, forthcoming.

\bibitem{IX} S.~Pineda Montoya, \emph{Periods and transfer matrices for fourteen sporadic Ap\'ery-like sequences}, forthcoming.

\bibitem{BGbal} R.~Blanco G\'omez, \emph{Balanced digits and the $p$-adic analyticity of Zagier's sporadic sequence E along the towers $mp^r$}, \href{https://doi.org/10.5281/zenodo.23973558}{Zenodo 23973558}.

\bibitem{KL} T. Kubota and H.-W. Leopoldt. \emph{Eine $p$-adische Theorie der Zetawerte. I. Einführung der $p$-adischen Dirichletschen $L$-Funktionen}. J. Reine Angew. Math. 214/215 (1964), 328--339.

\bibitem{II} S.~Pineda Montoya, \emph{Fourth-order periods and exceptional Iwasawa branches in Apéry-like towers}, forthcoming.

\bibitem{aperyCode} S.~Pineda Montoya,
\emph{Code, data and verification certificates for Apéry transfers, Iwasawa branches and cyclotomic periods}, version R5, Zenodo,
\href{https://doi.org/10.5281/zenodo.25640293}{doi:\nolinkurl{10.5281/zenodo.25640293}}.
\end{thebibliography}
\end{document}